\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[left=1in,right=1in,top=.94in,bottom=.94in]{geometry}
\usepackage{booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage{tcolorbox}
\usepackage[square,numbers]{natbib}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\hypersetup{pdftitle={Settling Ordinal Maximin Shares for Goods and Chores},pdfsubject={Ordinal approximation of the maximin share for indivisible goods and chores}}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtcolorbox[auto counter,crefname={open question}{open questions},Crefname={Open Question}{Open Questions}]{openquestion}[1][]{
  title={Open Question~\thetcbcounter},
  colback=MidnightBlue!2!white,colframe=MidnightBlue!55!black,
  colbacktitle=MidnightBlue!7!white,coltitle=black,fonttitle=\bfseries,
  boxrule=.45pt,titlerule=.3pt,arc=1.5pt,
  left=9pt,right=9pt,top=5pt,bottom=5pt,toptitle=3pt,bottomtitle=3pt,
  before skip=9pt,after skip=9pt,#1
}
\renewcommand{\le}{\leqslant}
\renewcommand{\ge}{\geqslant}

\newcommand{\E}{\mathbb{E}}
\newcommand{\MMS}{\mathrm{MMS}}
\makeatletter
\let\@date\@empty
\renewcommand{\@maketitle}{\begin{center}\vspace*{.4em}{\LARGE\@title\par}\end{center}\vspace{.5em}}
\makeatother
\title{Settling Ordinal Maximin Shares for Goods and Chores}
\author{}

\begin{document}
\maketitle

\begin{abstract}
When allocating indivisible goods, a 1-out-of-$d$ maximin share (MMS) allocation gives each agent at least her ordinal maximin share, the largest value she can guarantee by partitioning the goods into $d$ bundles and receiving a least valuable one \citep{Bud11,BNT21}. For additive valuations, whether a 1-out-of-$(n+1)$ MMS allocation always exists has been a well-known open question in fair division \citep{PW14}. We show that such an allocation need not exist, even with two agent types, negatively resolving the open question. More generally, let $d(n)$ be the smallest $d$ such that every instance with $n$ agents admits a 1-out-of-$d$ MMS allocation. We show that $d(n)=n+\Theta(\log n)$. For indivisible chores with additive costs, the largest $d$ that always suffices is $n-\Theta(\log n)$, and $d=n-1$ need not suffice even with two agent types. For rational inputs, strongly polynomial-time algorithms achieve $n+O(\log n)$ for goods and $n-O(\log n)$ for chores.
\end{abstract}
\begin{quote}\small\raggedright\noindent
\textbf{Disclosure:} These results were generated by \mbox{GPT-6.3 Astra} with human supervision from Hadi Hosseini and Nisarg Shah. This manuscript is almost entirely AI generated. We will upload a human readable version in some time.
\end{quote}

\section{Introduction}\label{sec:intro}

Let $G$ be a finite set of indivisible goods to be allocated among agents $1,\ldots,n$. Each agent $i$ has a nonnegative additive valuation $v_i$, so $v_i(S)=\sum_{g\in S}v_i(g)$ for $S\subseteq G$. An \emph{allocation} partitions $G$ into $n$ possibly empty bundles, one for each agent. For a positive integer $d$, the \emph{1-out-of-$d$ maximin share} of agent $i$ is
\[
\MMS_i(d)=\max_{(S_1,\ldots,S_d)}\min_{j\in[d]}v_i(S_j),
\]
where the maximum is over partitions of $G$ into $d$ possibly empty bundles; this is the case $\ell=1$ of the $\ell$-out-of-$d$ maximin share of \citet{BNT21}. A \emph{1-out-of-$d$ maximin share allocation} gives every agent $i$ a bundle worth at least $\MMS_i(d)$ to her. Merging two bundles of a partition shows that $\MMS_i(d)$ is nonincreasing in $d$, so the guarantee weakens as $d$ increases. Let $d(n)$ be the smallest $d$ such that every instance with $n$ agents admits a 1-out-of-$d$ maximin share allocation.

Maximin share allocations, which correspond to $d=n$, need not exist for any $n\ge3$ \citep{PW14,KPW18}. \citet{Bud11} introduced the benchmark with $d=n+1$. Each agent's benchmark is then computed with $n+1$ bundles, while the allocation partitions all goods into $n$ bundles and may use bundles from none of the agents' partitions. \citet{PW14} asked whether 1-out-of-$(n+1)$ maximin share allocations always exist and reported an algorithm for three agents; the answer is also affirmative for four agents \citep{Sch26}. For $n\ge2$, the known bounds are $d(n)\le2n-2$ \citep{AS22}, $d(n)\le\lceil3n/2\rceil$ \citep{HS21}, $d(n)\le\lfloor 3n/2\rfloor$ \citep{HSS22}, $d(n)\le4\lceil n/3\rceil$ \citep{AGST24}, $d(n)\le n+O(\sqrt{n\log n})$ \citep{EG26}, and $d(n)\le n+O(\log^2 n)$ \citep{FG26}. All logarithms are to base two unless indicated otherwise.

\begin{theorem}\label{thm:lower}
For some $n$, there are $n$ agents with only two distinct additive valuations who admit no 1-out-of-$(n+1)$ maximin share allocation. Moreover, for some constant $\alpha>0$ and every sufficiently large $n$, there are $n$ agents who admit no 1-out-of-$(n+\lfloor\alpha\log n\rfloor)$ maximin share allocation.
\end{theorem}

\begin{theorem}\label{thm:upper}
There is a constant $C>0$ such that, for every $n\ge2$, any $n$ agents with nonnegative additive valuations over any finite set of indivisible goods admit a 1-out-of-$(n+\lceil C\log n\rceil)$ maximin share allocation. Moreover, for rational valuations, such an allocation can be computed deterministically in strongly polynomial time.
\end{theorem}

Together, \Cref{thm:lower,thm:upper} show that $d(n)=n+\Theta(\log n)$. The algorithm takes as input only the $nm$ values $v_i(g)$, where $m=|G|$. In particular, it does not require the agents' maximin shares or partitions attaining them.

The quantity we estimate is the additive difference $d(n)-n$. This ordinal approximation of the maximin share \citep{HSS22,HSS22c} differs from a multiplicative approximation of $\MMS_i(n)$, and the distinction matters. For example, if an agent values each of $n$ goods at one, her share drops from one to zero when the denominator increases by one. If instead there are $2n$ such goods, her share stays at one for every denominator from $n+1$ through $2n$.

\paragraph{Indivisible chores.}
Suppose instead that we must allocate a finite set of $m$ indivisible chores and that each agent $i$ has a nonnegative additive cost function $c_i$. Her 1-out-of-$d$ maximin share is now the smallest cost she can guarantee if she partitions the chores into $d$ possibly empty bundles and receives a most costly one:
\[
 C_i(d)=\min_{(S_1,\ldots,S_d)}\max_{j\in[d]}c_i(S_j).
\]
A 1-out-of-$d$ maximin share allocation assigns every chore and gives each agent $i$ a bundle of cost at most $C_i(d)$. Since splitting a bundle cannot increase the maximum cost, $C_i(d)$ is nonincreasing in $d$, so the guarantee becomes stronger as $d$ increases. Let $d_{\mathrm{ch}}(n)$ be the largest $d\le n$ for which every such instance admits a 1-out-of-$d$ maximin share allocation.

Maximin share allocations of chores, which correspond to $d=n$, need not exist, even for three agents \citep{ARSW17}. \citet{HSS22c} proved that $d_{\mathrm{ch}}(n)\ge\lfloor3n/4\rfloor$ and gave a strongly polynomial-time algorithm for $d=\lfloor2n/3\rfloor$. \citet{GHS25} improved the existence bound to $\lfloor9n/11\rfloor$. More recently, \citet{LWZ26} proved a bound of $n-O((n\log n)^{2/3})$. They also guarantee ex-ante proportionality: their allocation is drawn from a lottery in which each agent's expected cost is at most $1/n$ of her cost for all the chores. We study the best guarantee for a single allocation, without this additional requirement.

\begin{theorem}\label{thm:chores-lower}
For some $n$, there are $n$ agents with only two distinct additive cost functions who admit no 1-out-of-$(n-1)$ maximin share allocation. Moreover, for some constant $\alpha>0$ and every sufficiently large $n$, there are $n$ agents who admit no 1-out-of-$(n-\lfloor\alpha\log n\rfloor)$ maximin share allocation.
\end{theorem}

\begin{theorem}\label{thm:chores-upper}
There is a constant $C>0$ such that, for every $n\ge2$, any $n$ agents with nonnegative additive costs over any finite set of indivisible chores admit a 1-out-of-$d$ maximin share allocation for $d=\max\{1,n-\lceil C\log n\rceil\}$. Moreover, for rational costs, such an allocation can be computed deterministically in strongly polynomial time.
\end{theorem}

Together, \Cref{thm:chores-lower,thm:chores-upper} show that $d_{\mathrm{ch}}(n)=n-\Theta(\log n)$. \Cref{app:explicit} proves the first parts of \Cref{thm:lower,thm:chores-lower}, using a construction different from the one for the second parts. As for goods, the algorithm takes as input only the costs of the individual chores.

\subsection{Techniques and related work}

\paragraph{The logarithmic lower bound.}
We divide the agents as evenly as possible among several valuation types. Our construction forces a small group of recipients to be representative of the population: we order the types in three ways, and in each order, the number of recipients in the group whose types lie in a given prefix cannot exceed its expectation under uniform sampling by much. The discrepancy bound of \citet{NN11} for three permutations (see also \citet{NNN12}) makes these requirements incompatible. \citet{EPR12} and \citet{NNN12} used this bound to show limitations of rounding methods for bin packing. In our setting, the requirements apply to every allocation, even one that uses none of the bundles in the agents' partitions.

To enforce these constraints, we make small goods in three categories, one for each order. Most recipients must take one small good of each category. A good taken in this way cannot have a rank earlier than its recipient's rank in the corresponding order. Almost all other small goods must be taken in large groups, each of which also uses a large good whose rank is no later than that of any small good in the group. Thus counting the recipients in a prefix bounds how many large goods in that prefix can be left over. At the other end of the construction each member of the representative group receives three large goods, one for each order. A sequence of stages doubles the demand in each prefix, so that even a substantial error in the population count has little effect on the bound on the number of these triples.

Related devices appear in recent lower bounds for the multiplicative approximation of the maximin share with denominator $n$. For every sufficiently large $n$, \citet{FG26c} construct an $n$-agent instance in which every allocation gives some agent at most a $1-\Omega(1/\log n)$ fraction of her maximin share. Their construction uses filler goods, residue and counting arguments that force the three main items in each bundle of a maximin share partition for the common base valuation to be either three average items or two small items and one large item, and a recurrence in which a bundle at one level combines one good of that level with two of the next. \citet{EG26b} proved the analogous result with deficit $\Omega(1/\log^2 n)$, using common base values, small type-dependent corrections, and dummy goods that every agent values equally. Our construction also uses common base values, small type-dependent corrections, goods that every agent values at one, and a doubling recurrence between stages. The additional difficulty is that it must tolerate up to $c$ missing bundles while enforcing three simultaneous families of prefix constraints.

\paragraph{The upper bound.}
The bound of \citet{EG26} follows from a result for agents with unequal entitlements, whose proof starts from a lottery for each agent over bundles worth at least her target, with upper bounds on the probability of each good; such lotteries characterize the AnyPrice share of \citet{BEF24}. We also start from such lotteries, in which every good appears with probability exactly $1/q$. Which bundle an agent receives matters for the other agents. Using the reduction of \citet{BL16} to instances in which all agents order the goods identically, and following \citet{FG26}, we round a fractional solution while controlling the number of goods requested in each prefix of the order. The difficulty is that rounding may produce too many requests for highly ranked goods. We put prices on ranks and group ranks of comparable prices into lists. Prices derived from prefix constraints by linear programming duality also appear in recent work of \citet{LLTWZ26}, who likewise serve the agents left unserved by rounding greedily from goods that remain, and \citet{FG26b} also use prices on goods. Reserving enough goods to cover the worst rounding error in each list separately would cost two logarithmic factors: one for the number of lists and one for the error in each list.

Instead, we allow an agent to exchange requests on one list for requests on another without losing value. A shortage is witnessed by a cut, consisting of one prefix on each list. It can be remedied either by exchanging requests inside the cut for requests outside it or by supplying extra goods. We therefore need to reserve extra goods only for cuts that allow few exchanges. The key observation is that such cuts constrain one another: if many requests cannot move from one list to another, the same agents can move requests in the opposite direction.

On lists with small prices, we exchange groups of requests of equal total weight. We order pieces of these lists together at several scales and round all their prefixes simultaneously. On lists with larger prices such groups would be too heavy, so we instead let requests from several lists contribute to one exchange. The resulting comparisons between pairs of cuts let us handle all the larger prices with a single rounding argument. Because the cuts allowing few exchanges depend on the prices, which in turn depend on where we reserve goods, we choose the reserves on these lists by a fixed point argument. The total cost of the extra goods is then logarithmic. Grouping by scale combined with discrepancy-based rounding also features in the bin packing algorithm of \citet{Rot13}.

Obtaining an algorithm requires further work. As in \citet{EG26}, we construct each agent's lottery by combining knapsack problems on rounded costs with the multiplicative weights method \citep{AHK12}; our implementation runs in strongly polynomial time and never computes a maximin share. We find where to reserve extra goods by solving polynomially many linear programs, convex quadratic programs and minimum cut problems. For the rounding, we adapt the spectral signing method of \citet{GFL26} to preserve exact linear equations while controlling sums whose coefficients change during rounding. Finally, we give a rational implementation, since a bound on the number of operations in exact real arithmetic would not by itself establish strong polynomiality.

\paragraph{Chores.}
For the logarithmic lower bound, we want each acceptable triple of goods to become an affordable triple of chores. Subtracting each good's value from a common constant would work for bundles of equal size; \citet{GS26} use such a transformation, and \citet{ARSW17}, \citet{EG26b} and \citet{FG26c} likewise reverse type-dependent corrections around common base values. Our bundles, however, may have very different numbers of small goods. We therefore let each population marker offset the cost of exactly the number of small chores it prescribes, and the argument must tolerate $c$ extra recipients. For the upper bound, the difficulty is now a shortage of places for expensive chores, and we reserve agents who can take many inexpensive chores on a list. Lotteries for ordinary agents combined with reserve agents who absorb the remaining chores also appear in \citet{LWZ26}; our reserves are specific to lists and are chosen together with the simultaneous rounding. We order each list from least to most costly and control the shortage in every suffix. The lists, and hence the cuts allowing few exchanges, no longer depend on where we place reserves, so we choose the reserves without the fixed point argument used for goods.

\paragraph{Concurrent work.}
\citet{Far26} also shows that 1-out-of-$(n+1)$ maximin share allocations of goods and 1-out-of-$(n-1)$ maximin share allocations of chores need not exist. Like our counterexamples in \Cref{app:explicit}, the construction uses only two agent types. However, it implies only the weaker lower bounds $d(n)-n=\Omega(\log^* n)$ and $n-d_{\mathrm{ch}}(n)=\Omega(\log^* n)$. We establish the stronger lower bounds $d(n)-n=\Omega(\log n)$ and $n-d_{\mathrm{ch}}(n)=\Omega(\log n)$, together with matching upper bounds $d(n)-n=O(\log n)$ and $n-d_{\mathrm{ch}}(n)=O(\log n)$ that we achieve deterministically in strongly polynomial time for rational inputs.

\section{Indivisible goods}\label{sec:goods}

We first prove that a logarithmic number of extra bundles is necessary, by showing that the rank constraints in three orders cannot all be satisfied with fewer extra bundles. We then prove that this many extra bundles suffice and give a deterministic strongly polynomial-time algorithm.

\subsection{Logarithmically many extra bundles are necessary}\label{sec:lower}

We develop the construction for the second part of \Cref{thm:lower}. Call a bundle \emph{acceptable} to an agent if she values it at least one. Each type of agent will be able to partition all the goods into $q$ acceptable bundles. We will show that if $q-c$ recipients of suitably balanced types can all receive disjoint acceptable bundles, then the logarithm of the number of types is $O(c)$.

\subsubsection{Three orders of the valuation types}

For an integer $k\ge1$, let $N=3^k$ and $R=(N+1)/2$. The types are the leaves of a complete ternary tree of height $k$. Name the children of each internal node $A,B,C$. In the first order, list the leaves below $A$, then $B$, then $C$, recursively using the same order within each subtree. The other two orders use $B,C,A$ and $C,A,B$, respectively. Write $r_a(i)$ for the rank of type $i$ in order $a\in\{0,1,2\}$.

We will count recipients of certain triples. Ideally there are $R$ of them, and the first $j$ types in each order account for at most $Rj/N$ recipients. We need to allow errors in both counts. We give the short argument for the version of the three-permutation bound we use, following \citet{NN11} and the odd-integer formulation of \citet{EPR12}.

\begin{lemma}\label{lem:three}
Let $x_i$ be nonnegative integers with $\sum_i x_i=R-\Gamma$, where $\Gamma$ may be negative. Suppose that for each order $a$ and each prefix $I$ of $j$ types in that order, $\sum_{i\in I}x_i\le Rj/N+C_a$, where $C_a\ge0$. Then
\[
 k\le 2\sum_{a=0}^2 C_a+\max\{2\Gamma,4\Gamma-1\}.
\]
\end{lemma}

\begin{proof}
Give leaf $i$ the odd weight $2x_i-1$. In a subtree of height $h$, let $Z$ be its total weight and let $P$ be the sum, over the three orders, of the maximum weight of a prefix in the subtree, allowing the empty prefix. We claim that $P-Z\ge h+2+\min\{0,Z\}$. For a leaf this follows from $P=3\max\{0,Z\}$ and oddness.

For the induction step, index the children cyclically and write $z_i,P_i$ for their corresponding quantities. In each order take all the children preceding child $i$ and a maximizing prefix inside it. The preceding child in the cycle occurs twice in these three prefixes and the following child once. Hence $P-Z\ge P_i-z_i+z_{i-1}$. We can choose $i$ so that $z_{i-1}+\min\{0,z_i\}\ge1+\min\{0,Z\}$. Indeed, every child total is odd. If at least two are positive, choose $i$ so that $z_{i-1},z_i>0$; then the left side is at least one. Otherwise take $i$ immediately after the unique positive total if there is one, and any $i$ if there is none. In these last two cases $z_i$ and the omitted total are negative, so the left side is at least $Z+1$. The induction hypothesis for child $i$ now gives the claim.

At the root $Z=1-2\Gamma$, and every prefix in order $a$ has weight at most $j/N+2C_a\le1+2C_a$. Substituting $P\le3+2\sum_a C_a$ proves the lemma.
\end{proof}

\subsubsection{The goods and the intended bundles}\label{sec:population}

Let $1\le c\le k$, $M\ge N^2$ and $H\ge1$ be integers, and put $L=2^H$ and $B=RL$. \Cref{lem:loss} below additionally requires $L\ge M^4$; the inventory and the partitions do not. We first describe the inventory and one partition for each type. We will then specify how closely \emph{arbitrary} acceptable bundles must follow these partitions.

Every intended bundle contains three large goods, which we call a \emph{triple}. Some triples also require small goods. Except for $R$ initial triples, every triple has one distinguished large good, called a \emph{marker}, which determines what should accompany it. A \emph{filler} is an unranked large good used to complete a triple. We make exactly as many fillers as their indicated uses require.

\paragraph{Counting recipients of each type.}
There are three categories of small goods, one for each order $a$. In category $a$ make $MB$ small goods of each index $i\in[N]$, to which we assign rank $r_a(i)$. Also make a list $T_a$ of large goods with $B$ copies at each rank in $[N]$. We use two kinds of population markers.
\begin{enumerate}
\item Each of $MB$ markers of the first kind takes two fillers $P,Q$ and three small goods, one in each category, all indexed by the recipient's type.
\item For each category $a$, each of $(N-1)B$ markers of the second kind takes one filler $P$, a good from $T_a$, and $M$ small goods of category $a$ at the same rank as that good. The index of these small goods need not be the recipient's type.
\end{enumerate}
To see how these bundles count recipients, suppose all population markers are used as prescribed, all small goods are used with them, and $m_i$ markers of the first kind go to type $i$. In category $a$, the remaining $MB-m_i$ small goods of index $i$ are used in groups of $M$, so $m_i/M$ goods of rank $r_a(i)$ remain on $T_a$. We will only need an upper bound on the number remaining in \emph{prefixes} of this list. In particular, on a first-kind bundle we can allow the rank of each small good to be \emph{at least} the recipient's rank in its order. On a second-kind bundle we can allow the ranks of the small goods to be \emph{at least} that of the $T_a$ good.

\paragraph{Connecting the initial triples to these counts.}
For each order $a$ and stage $s=0,\ldots,H$, make two lists $U_{a,s},V_{a,s}$ with $R2^s$ copies at each rank. Also make four lists $U_{a,H+1},V_{a,H+1},Y_a,Z_a$ with $B$ copies at each rank, and $(N-1)B$ unranked goods $X_a$. We omit $a$ when working within a single order. The markers here are the $U_s$ goods for $0\le s\le H+1$ and the $X$ goods. The remaining triples require no small goods. Their numbers are per order except for the initial triples, which are shared by all three orders.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Triples & Number & Large goods\\
\midrule
Initial & $R$ in total & $V_{0,0},V_{1,0},V_{2,0}$\\
Pairs, $0\le s<H$ & $(N-1)R2^s$ & $U_s,V_s,F$\\
Doubling, $0\le s<H$ & $R2^s$ & $U_s,V_{s+1},V_{s+1}$\\
\midrule
Final, row 1 & $(N-1)B$ & $U_H,V_H,F'$\\
Final, row 2 & $B$ & $U_H,V_{H+1},Z$\\
Final, row 3 & $(N-1)B$ & $U_{H+1},V_{H+1},F'$\\
Final, row 4 & $B$ & $U_{H+1},Y,T$\\
Final, row 5 & $(N-1)B$ & $X,Y,Z$\\
\bottomrule
\end{tabular}
\end{center}
Here $F,F'$ are fillers. An initial triple for type $i$ takes rank $r_a(i)$ in each order $a$. All other triples in the table use equal ranks within a triple. The second and fourth final rows connect a $U_H$ good to a $T$ good via the lists $V_{H+1}$ and $U_{H+1}$. The goods $X,Y,Z$ will let the additive valuations enforce different rank comparisons on the two sides of this connection.

\paragraph{A partition for each type.}
Fix type $i$. Use all small goods of index $i$ with the first-kind markers and those of every other index with the second-kind markers. In each order $a$ this leaves exactly the $B$ goods of rank $r_a(i)$ on $T_a$. At every rank other than $r_a(i)$ form pairs and use rows 1, 3 and 5 of the final stage. At rank $r_a(i)$ use doubling triples and rows 2 and 4. This leaves exactly $R$ goods of rank $r_a(i)$ on each $V_{a,0}$ for the initial triples. Thus we use the entire inventory. Counting the markers and adding the initial triples gives the number of bundles:
\begin{equation}\label{eq:q}
\begin{aligned}
 q&=MB+3(N-1)B+3NR(2L-1)+3(2N-1)B+R\\
  &=(M+15N-6)B+(1-3N)R.
\end{aligned}
\end{equation}

\subsubsection{Enforcing the intended bundles}\label{sec:values}

We assign weight $w_s=2^{-s}$ to $U_s,V_s$ for $0\le s\le H$, and weight $w_{H+1}=1/L$ to $U_{H+1},V_{H+1}$ and $T$. This is for counting only. Each $U$ good in the table requires its own weight in $V$ goods, or in $T$ goods in row 4. We can afford to lose many more triples at the last stage than at the first.

\begin{lemma}\label{lem:loss}
If $L\ge M^4$, there are nonnegative additive valuations for which each type's partition consists of acceptable bundles. Given $q-c$ disjoint bundles acceptable to their recipients, we can discard bundles and remove small goods so that the remaining bundles have the indicated forms, with the following relaxations:
\begin{enumerate}
\item Each small good has rank at least the recipient's rank in its order at a first-kind marker, and at least the $T$ rank at a second-kind marker.
\item Each $V$ rank in an initial triple is at most the recipient's rank in its order. In a triple with a $U$ good, each $V$ or $T$ rank is at most the $U$ rank. No other comparisons are required.
\end{enumerate}
There remain $R+O(c)$ initial triples. The $U$ goods outside the remaining bundles have total weight $O(c)$, and at most $O(cML)$ small goods lie outside them.
\end{lemma}

\begin{proof}
Give each large good base value $1/3$ and each small good base value zero. We add a sequence of additive labels. A bundle with exactly three large goods is acceptable if all label sums are zero or the first nonzero sum is positive. Labels not specified for a good are zero. Since there are finitely many types and bundles, multiplying successive labels by successive powers of a sufficiently small positive number implements these comparisons without changing any strict base comparison. All large goods retain positive value, and the first nonzero label on each small good will be positive.

Discard bundles containing more than three large goods. Since there are $3q$ large goods and each acceptable bundle needs at least three, at most $3c$ are unused or in excess of three per bundle. Thus $O(c)$ large goods are now missing, meaning outside the remaining bundles.

We use the same observation repeatedly. If a label sums to zero on the inventory and is nonnegative on every remaining bundle, its sum on the remaining bundles is at most the sum of its absolute values on missing goods. When testing the common labels on large goods, we discard bundles of positive sum and proceed to the next label. In particular, any fixed number of bounded integer labels on large goods, each summing to zero in the intended bundles, leaves only $O(c)$ large goods missing: each test discards $O(c)$ triples since a positive sum is at least one.

\paragraph{Which triples can occur?}
First use such integer labels to distinguish the final and population triples. We write the labels as coordinates, tested in any fixed order. Use one unit vector $f$ common to the three orders, and two more unit vectors $y_a,z_a$ for each order $a$, all in distinct coordinates. Write $y,z$ for $y_a,z_a$. Within an order give the following labels:
\[
\begin{array}{cccccccc}
 F'&Y&Z&U_H&V_{H+1}&U_{H+1}&T&X\\ \midrule
 f&y&z&-f&f-z&z-2f&2f-y-z&-y-z .
\end{array}
\]
Give $P,Q$ two further unit vectors and each population marker the negative sum of its two prescribed companions' labels. All intended triples have sum zero.

Two population markers would require two copies of $P$, impossible in a triple. The $P,Q$ coordinates force every population marker to take $P$ and leave just one slot for its other companion, whose label identifies it uniquely up to rank. They also exclude $P,Q$ elsewhere. If a triple uses coordinate $y_a$, cancellation pairs $Y_a$ with $T_a$ or $X_a$, forcing the third good to be $U_{a,H+1}$ or $Z_a$, respectively (rows 4 and 5). Otherwise cancellation of $z_a$ pairs $V_{a,H+1}$ with $Z_a$ or $U_{a,H+1}$, forcing $U_H$ or $F'$, respectively (rows 2 and 3). The order of $U_H$ in row 2 will be checked later. If only coordinate $f$ occurs, cancellation requires an opposite pair $U_H,F'$. Thus only the companion of $U_H,F'$ and triples of three unlabeled goods remain unspecified.

\paragraph{The doubling stages.}
For this label let $u$ be $w_s$ on $U_s$ and $1/L$ on second-kind markers, and let $v$ be $w_s$ on $V_s$ and $1/L$ on $T$, with zeros elsewhere. Give every marker label $-2+u$ and every other large good label $1-v$. These sum to zero on each intended triple, including the initial triples. Discard all positive sums. Their total is $O(c)$.

Two or more markers give negative sum. With none, equality requires three $V_0$ goods, and a positive sum is at least $1/2$. With one marker, the sum is $u-v_1-v_2$. It vanishes on the population triples and rows 2--5 already identified. Otherwise the marker is $U_s$ with $s\le H$. Its available companions have $v$ either zero or a power of two. Equality requires $w_s$ and zero or two copies of $w_s/2$, giving precisely a pair, row 1 or a doubling, ignoring orders. Indeed, $U_H$ already has $F'$ and the unlabeled companions available to earlier markers are just $F$ and $V_0,\ldots,V_H$. At strict excess with this marker both entries are at most $w_s/2$ and one is at most $w_s/4$, so the sum is at least $w_s/4$. The discarded $u+v$ is then at most $2w_s$, at most eight times the excess. Including the triples without markers, the total missing $u+v$ is therefore $O(c)$.

On every remaining triple $v-u$ sums to zero except on an initial triple, where it sums to three. The inventory sum is $3R$, so $R+O(c)$ initial triples remain. Only $O(c)$ population markers and goods from $V_{H+1},U_{H+1},X,Y,Z,T$ are missing: none of them were lost in the doubling test.

\paragraph{Agreement of orders and ranks.}
First give $V_{H+1},Y$ label $j$ at rank $j$, and $U_{H+1},Z$ label $-j$. Only rows 2--5 are affected. We check these ranks before testing the orders, while only $O(c)$ goods with a nonzero rank label are missing. The total positive sum is $O(cN)$ and hence we discard at most that many of these triples, losing $O(cN/L)$ weight of $U$ goods. In each remaining triple of rows 2--5 the two goods carrying these labels have equal rank.

Next let $(b_0,b_1,b_2)=(-4/3,-1/3,5/3)$. In order $a$ give label $w_s b_a$ to $V_s$ and its negative to $U_s$ at every stage, $b_a/L$ to $Y$ and $-b_a/L$ to $X$. The label sums to zero on every intended triple. It already sums to zero in rows 3--5 and on all population triples.

On an initial triple, adding $4/3$ to each entry gives three numbers in $\{0,1,3\}$, which sum to four only if all three orders occur. A positive sum of the original labels is at least one. At a doubling, equality requires that the average of the two $b$ values on the $V$ goods equal the $b$ value on the $U$ good. Since none of the three distinct values is the midpoint of the other two, all orders agree. The same conclusion is immediate for a pair and for rows 1 and 2. For every such triple with marker $U_s$, a positive sum is at least $w_s/2$, since differences of the $b$ values are integers. The sum of absolute labels on missing goods is $O(c)$: the missing $u+v$ is still $O(c)$, and each of the $O(cN)$ missing $X,Y$ goods contributes at most $5/(3L)$. Discarding triples with positive sum thus costs $O(c)$ initial triples and $O(c)$ weight of $U$ goods.

\paragraph{Comparing ranks in opposite directions.}
It remains to impose the rank inequalities. The first comparison must detect even a single $V$ rank that is too high. The last comparison must detect even a single small good whose rank is too low. We use opposite exponential functions, with $Y$ canceling the first comparison in row 4.

For a recipient of type $i$, write $r=r_a(i)$ within order $a$. At rank $j$ put $A_s(j)=w_s(4^{j-r}-1)$ on $U_s$ and its negative on $V_s$, for all $s$ through $H+1$. Also put $-A_H(j)$ on $Y$ and $\max_j A_H(j)$ on $X$. This sum vanishes on the intended bundles except in row 5, where it is nonnegative. In an initial triple a rank above the recipient's contributes a power of at least four, whereas the three powers must sum to at most three. In a pair, doubling or row 1--3 the constant terms cancel and even one $V$ rank above the $U$ rank makes its exponential term at least twice as large as the $U$ term, since increasing a rank by one multiplies the power by four while moving to the next stage at most halves the weight. Thus all required $V$ comparisons hold, regardless of small goods. In row 4 the sum is exactly zero since $U_{H+1},Y$ have the same rank.

\paragraph{The small goods.}
Use three successive labels, one for each category. Give a small good of that category label one and each population marker the negative of the number it prescribes in that category. All intended sums vanish. Consider only the population bundles, on which the preceding comparison was zero. Initially $O(c)$ population markers are missing. If $D$ are missing before a test, at most $MD$ goods of this category are available beyond the prescriptions of the remaining markers. The excess on every remaining population bundle is nonnegative. Discard those with positive excess, increasing the missing marker count to at most $(M+1)D$. After three tests $O(cM^3)$ markers are missing. The surviving population bundles have exactly the prescribed categories. At most $O(cM^4)$ small goods lie outside them, by the prescriptions of the missing markers.

Discard row 4 bundles containing any small goods, losing $O(cM^4/L)$ weight of $U$ goods. Ignore any small goods on the other nonpopulation bundles; we have already established all their required comparisons.

For the last label put $B_a(j)=1-(2M)^{r-j}$ on a small good of category $a$ and rank $j$, put $-MB_a(j)$ on $T_a$ at rank $j$ and $MB_a(j)$ on $Y_a$ at rank $j$. In row 5 we must also preserve acceptability when the preceding comparison ties; give $X_a$ label $-M\min_j B_a(j)$. On intended population triples the sum is zero since $B_a(r)=0$ and the $M$ identical terms at a second-kind marker cancel the term on $T$. In row 4 the sum is $M(B_a(j)-B_a(j'))$ for $Y$ rank $j$ and $T$ rank $j'$. Thus the intended triple passes, and strict monotonicity forces $j'\le j$ on the remaining triples. At a first-kind marker a rank below $r$ contributes at most $1-2M$, outweighing the other two contributions. At a second-kind marker with $T$ rank $j$, the $M$ powers for the small goods must sum to at most $M(2M)^{r-j}$, so none of their ranks is below $j$. This proves the lemma since $L\ge M^4$.
\end{proof}

\subsubsection{From acceptable bundles to prefix bounds}\label{sec:counting}

Suppose $q-c$ recipients obtain disjoint acceptable bundles, where $1\le c\le k$, and each prefix of $j$ types in each order contains at most $qj/N+N+B$ recipients. Apply \Cref{lem:loss} and let $x_i$ count the remaining initial triples received by type $i$. Then $\sum_i x_i=R+O(c)$.

Fix a prefix $I$ of length $j$ in order $a$. Of the $MBj$ small goods in this prefix, at most $qj/N+N+B$ go to first-kind markers, since each such use is by a recipient in $I$. All but $O(cML)$ of the rest go to second-kind markers, which each take at most $M$ of them and require a $T_a$ good in this prefix. Of the $Bj$ such $T_a$ goods, the number available for row 4 is therefore at most
\[
 Bj-\frac{MBj-(qj/N+N+B)-O(cML)}{M}
 \le \frac{Bj}{N}+O(cL),
\]
since $q=MB+O(NB)$ by \eqref{eq:q}, $B=RL$ and $M\ge N^2$.

Before allocation, the $U$ and $V$ weights in this prefix agree. Each remaining $U$ in the prefix requires its own weight in $V$ goods there, except in row 4, where the $T$ goods just counted supply weight at most $Rj/N+O(c)$. Each initial triple given to a type in $I$ uses an additional unit of $V$ weight in the prefix. Since the missing $U$ weight is $O(c)$, we obtain $\sum_{i\in I}x_i\le Rj/N+O(c)$. Thus \Cref{lem:three} gives $k=O(c)$ with an absolute implied constant.

\begin{proof}[Proof of \Cref{thm:lower}]
The first part follows from \Cref{prop:explicit} in \Cref{app:explicit}. We now prove the second part.

Fix $\alpha>0$ sufficiently small. For all sufficiently large $n$, take $k=\lfloor(\log_3 n)/12\rfloor$ and $c=\lfloor\alpha\log n\rfloor$. Then $1\le c\le k$, and $k$ exceeds the bound $O(c)$ just obtained. We choose integers $N^2\le M<4N^2$ and $H$ with $L\ge M^4$ and $q\le n<q+B$. Start with $M=N^2$ and the least power of two $L\ge(4N^2)^4$. Then $q=O(N^{11})=o(n)$, since $N\le n^{1/12}$. Double $L$ as long as $q\le n$ still holds. At this last $L$, raising $M$ to $4N^2$ would give a larger $q$ than one more doubling, since $4N^2+15N-6>2(N^2+15N-6)$ for large $N$, and hence $q>n$. Each unit increase of $M$ adds exactly $B$ to $q$, so the largest $M<4N^2$ with $q\le n$ also satisfies $n<q+B$.

Divide the $n$ agents as evenly as possible among the $N$ types. Add $n+c-q$ goods worth one each to everyone. Each type's partition extends by singletons, so each agent's 1-out-of-$(n+c)$ maximin share is at least one. Any allocation meeting these shares would leave at least $q-c$ agents with no added good. Retain exactly $q-c$ such agents. Each prefix of $j$ types contains at most $nj/N+N\le qj/N+N+B$ of them, so \Cref{sec:counting} gives $k=O(c)$, a contradiction.
\end{proof}

\subsection{Logarithmically many extra bundles suffice}\label{sec:upper}

We prove \Cref{thm:upper}. Fix an integer $q\ge n$ and a target for each agent. For now, suppose each agent has a lottery over bundles meeting her target, in which the probability of each good is $1/q$. For example, the uniform lottery on a partition attaining $\MMS_i(q)$ works for target $\MMS_i(q)$. We show that, for a suitable absolute constant $C_0$, some allocation gives every agent her target whenever $q-n\ge C_0\lceil\log(n+2)\rceil$. In \Cref{sec:computation} we construct lotteries with these probabilities meeting targets of at least $\MMS_i(q+1)$, without computing any maximin shares. This costs only one additional bundle in \Cref{thm:upper}.

We will set aside enough goods to serve $O(\log n)$ agents. Each remaining good represents a position in a list ordered by value. A bundle in an agent's lottery becomes a collection of requests for positions. In expectation we have one request per position. Rounding the lotteries could leave us with too many requests for the earlier positions. To make room, we replace some outcomes by the option of omitting the agent and serving her later from the goods set aside.

We use prices to decide which outcomes to omit and where to reserve the space thus freed. The proof treats the smallest prices first, then deals with the larger prices together. In each case we specify exchanges that preserve an agent's target and bound how much extra space is needed when these exchanges do not suffice. We round all the lotteries just once, imposing the requirements of both arguments simultaneously.

\subsubsection{Reducing the supply and the number of choices}\label{sec:slots}

Agents with zero target need nothing. Disregard them, keeping $q$ unchanged and using $n$ for the remaining number of agents; this can only weaken the required lower bound on $q$. If none remain we are done. Normalize the other targets to one. For each agent order the goods separately by nonincreasing value, breaking ties arbitrarily. As in the reduction of \citet{BL16} to identically ordered instances, we can allocate ranks instead of goods: process assigned ranks in increasing order, giving the recipient of each rank her favorite remaining good. When we process rank $r$, at most $r-1$ goods have been removed, so this does not decrease anyone's value. Capping individual values at one gives total value at least $q$: each outcome is still worth at least one, and each rank occurs with probability $1/q$. Put $L=\lceil\log(n+2)\rceil$.

Pad the ordered list with dummy goods of value zero to make its length a multiple of $q$, including each dummy good in the lottery with probability $1/q$. Regard each rank as an interval of length one and divide this line into \emph{slots} of length $q/n$. Each agent values a slot at the value of the first rank with which it has positive overlap. A slot can thus be supplied by its first such rank. We keep these ranks as representatives and set the other goods aside.

\begin{lemma}\label{lem:remaining}
The goods set aside suffice to serve any $u$ agents with $2u\le q-n$.
\end{lemma}

\begin{proof}
For this argument only, cap individual good values at one. Each agent's total capped value is at least $q$ by the preceding observation. Slot $j$ has representative $1+\lfloor(j-1)q/n\rfloor$, so at most $rn/q+1$ representatives occur through rank $r$. If $w_r$ are an agent's capped values, with a final zero appended, summing this prefix bound against $w_r-w_{r+1}$ bounds her value of the representatives by $(n/q)\sum_r w_r+1$. Thus the goods set aside are worth at least $q-n-1$ to her. Add such goods to a bundle until some unserved agent reaches one, give her that bundle, and repeat. Each bundle costs less than two to every agent still waiting, so even before the last step the remaining goods are worth at least one. This greedy completion, with the same threshold, appears in \citet{FG26}.
\end{proof}

The same greedy procedure on all the goods works when $q\ge2n$. Taking $C_0$ sufficiently large covers all bounded values of $n$, including those arising from removal of agents with zero targets.

\paragraph{A lottery over requests.}
Draw a bundle from the lottery. For each of its ranks request one overlapping slot, with probabilities equal to the lengths of the overlaps. We can use the same uniform number in $[0,1)$ for all these choices, partitioning the unit interval separately for each rank. Each resulting multiset of requests is worth at least one. Each agent requests each slot $1/n$ times in expectation since the slot has length $q/n$. Repeated requests are allowed; we will supply them by distinct slots. We henceforth assume $q<2n$, so a slot meets at most three ranks.

Let $h$ be the smaller of the number of slots and $n^2$. Retain the first $h$ slots, now numbered as ranks $1,\ldots,h$. If a tail remains, replace it temporarily by one divisible resource of supply one, worth the total value of the tail to each agent. In each outcome replace the tail requests by their \emph{resource demand}, the ratio of their value to this total, using $1/n$ when the total is zero. A resource demand is nonnegative and may exceed one, since an option can request a tail slot several times. Its expectation is $1/n$ per agent. Omit the resource and all terms concerning it if the tail is empty.

Keep at most $h+1$ outcomes, henceforth called \emph{options}, per agent. Indeed, if the vectors consisting of the $h$ request counts and a final one are dependent, move probabilities along a dependence, choosing the sign so that expected resource demand does not increase. Stop when one positive probability reaches zero and repeat. This preserves all expected counts and leaves total expected resource demand at most one. Each option makes at most $3h$ requests in the first $h$ slots, which we call the head. We discuss only the head until we restore the tail.

\subsubsection{Reserving space for rounding}\label{sec:prices}

A request at rank $r$ can be supplied by any slot of rank at most $r$. Thus, to reserve extra space at rank $r$, we have to free a slot no later than $r$. We first show how prices tell us where we can afford to do so.

Write $w_c$ for the probability of option $c$, including the identity of its agent in $c$, and $d_{cr}$ for its number of requests at rank $r$. For nonincreasing nonnegative prices $p=(p_1,\ldots,p_h)$ write $p(c)=\sum_r p_r d_{cr}$. Given a vector $y\ge0$ of desired reserves measured in numbers of slots, we can omit probability $u_c\in[0,w_c]$ of each option, requiring $\sum_c u_c\sum_{r\le t}d_{cr}\ge\sum_{r\le t}y_r$ for every $t$. By linear programming duality the minimum of $\sum_c u_c$ is
\[
 \sup_{p_1\ge\cdots\ge p_h\ge0}\{p\cdot y-D(p)\},\qquad D(p)=\sum_c w_c(p(c)-1)_+,
\]
where $x_+=\max(x,0)$. Indeed $p_r$ is the sum of the dual multipliers of the prefix constraints for $t\ge r$, and minimizing the Lagrangian over the box for $u$ gives the displayed expression. If the constraints are infeasible the supremum is infinite.

We use one list of ranks for each weight $P=2^{-k}$, starting at $k=0$ and ending at the first $k$ with $P\le1/(128h)$. We identify a list by its weight or its index. Call a list \emph{finer} than another if its weight is smaller, and \emph{coarser} otherwise. To reserve weight $B$ on list $P$ at rank $r$ costs $B/P$ slots at that rank. At prices $p$ we reserve only at
\[
 r_k(p)=\min\{r:p_r\le2048P\}.
\]
If the set is empty, call the list absent at $p$. A rule assigns nonnegative weights $B_k(p)$ to the present lists with $\sum_k B_k(p)\le\Xi$, where the budget $\Xi\ge1$ will be $O(L)$. Let $y(p)$ be the resulting vector of reserves in slots. The rule may be discontinuous.

\begin{lemma}\label{lem:prices}
Put $K_0=8192\Xi$ and $\mathcal D=\{p:p_1\ge\cdots\ge p_h\ge0,\ D(p)\le K_0\}$. For any rule as above there is a distribution $\lambda$ on polynomially many pairs $(p,y(p))$ with $p\in\mathcal D$ such that $\bar y=\E_\lambda y(p)$ satisfies
\begin{equation}\label{eq:mixture}
 \sup_{p'\in\mathcal D}p'\cdot\bar y\le K_0/2.
\end{equation}
For any such distribution, even a mixture obtained using different rules with the same budget, set $\bar p=\E_\lambda p$. We can retain only options with $\bar p(c)\le2$, omitting total probability $Z\le2K_0$ of total $\bar p$-cost at most $3K_0$, so that the expected retained counts $a_r$ satisfy
\begin{equation}\label{eq:prefix-price}
 \sum_{r\le t}(a_r+\bar y_r)\le t\qquad(t=1,\ldots,h).
\end{equation}
\end{lemma}

\begin{proof}
We have $\sum_r p_r=\sum_c w_c p(c)\le n+K_0$ in $\mathcal D$, since aggregate demand at each rank is one. Also $p\cdot y(p)\le2048\Xi=K_0/4$. Let $U=256h\Xi+1$, so $\|y(p)\|_2\le U$. Starting at zero, repeatedly add $U^{-2}y(p)$ to the current $p$ and project onto the closed convex set $\mathcal D$ in Euclidean distance. Take the uniform distribution over the pairs before these updates for $T=\lceil4(n+K_0)^2U^2\rceil$ iterations. For any $p'\in\mathcal D$, expanding the squared distance to $p'$ before projection and using that projection cannot increase this distance gives, on summing,
\[
 \E_\lambda (p'-p)\cdot y(p)\le\frac{(n+K_0)^2U^2}{2T}+\frac12.
\]
This proves \eqref{eq:mixture}.

For $D(p)>K_0$, convexity and $D(0)=0$ give $(K_0/D(p))p\in\mathcal D$, so $p\cdot\bar y\le D(p)/2$. The dual formula now gives omissions of total probability at most $K_0$ funding $\bar y$. Since $D(\bar p)\le K_0$, additionally omitting every option of cost above two increases the probability by at most $K_0$. The total omitted cost is at most $Z+D(\bar p)$. The constraints on $u$ give \eqref{eq:prefix-price}.
\end{proof}

\paragraph{Assigning requests to lists.}
Later we will choose the distribution in \Cref{lem:prices}. We explain how to use any such distribution. Assign a request at rank $r$ to a list with weight comparable to its price. We will compare nearby price vectors, so we first use strictly positive probabilities that change little in relative terms. Put
\[
 z_r=\max\{1/(128h),\min\{1,\bar p_r/8\}\},\qquad
 \psi_{rP}=\frac{\min\{P/z_r,z_r/P\}^{100L}}{\sum_Q\min\{Q/z_r,z_r/Q\}^{100L}}.
\]
For actual assignments keep only $1/4\le P/z_r\le4$ and renormalize, giving probabilities $\phi_{rP}$. At least one term in the denominator is at least $2^{-100L}$, so the discarded probability is $O(L2^{-100L})$. A retained option has total assigned weight at most $\bar p(c)/2+3/32<2$, since each weight is at most $4z_r$ and there are at most $3h$ requests. By the same calculation the expected weight omitted is $O(K_0)$. Every retained origin $(r,P)$ has $\bar p_r\le32P$.

\paragraph{Three ranges of lists.}
Use the first $J=8\lceil\log\lceil\log L\rceil\rceil+32$ lists together, reducing $J$ to the number of lists if necessary. Divide the remaining lists into at most two ranges, using indices $[J,\lfloor2^{J/4}\rfloor)$ and all later indices. Ignore empty ranges. For sufficiently large $n$, each of these last two ranges starting at $b$ has at most $2^{b/4}$ lists: there are only $O(L)$ lists in total and $2^{J/4}\ge(\log L)^2$ when the second range is needed. Write $s=2^{-b}$ for its largest weight. Thus $\sum\sqrt s=O(1)$ when summed over the lists in these two ranges.

In each option choose lists independently for all requests that could be assigned to the first $J$ lists. Couple all other requests using a common uniform number as in \Cref{sec:slots}. For any option costing at most three, only $O(2^J)$ requests need independent choices: either $h=O(2^J)$ or each such request costs $\Omega(2^{-J})$. Since $2^J=O((\log L)^8)=o(L)$ and each choice has at most five possible answers, the lottery has polynomial support. We use only the marginals of assignments to fully omitted options. Before omissions, each agent has expected weight $P\phi_{rP}/n$ at $(r,P)$. After omissions the total expected weight there is $P\phi_{rP}a_r$.

\paragraph{Where the reserve is available.}
We may move any reserve to a later rank in its list, or discard it, without invalidating \eqref{eq:prefix-price}. For any rank with $\bar p_r\le64P$ we have
\begin{equation}\label{eq:markov}
 \Pr_\lambda[r_k(p)\text{ exists and }r_k(p)\le r]\ge31/32
\end{equation}
by Markov's inequality. All such ranks are legal destinations for exchanges. On the last two ranges we will also allow certain earlier positions. Write $B(A)$ for the total reserve weight in a set $A$ of positions after any moves or discards, averaging over $\lambda$. We will spend one quarter of the reserve on rounding and one quarter on implementing exchanges. The remaining half is needed when we return to counts of slots.

\subsubsection{Exchanges on the last two ranges}\label{sec:switches}

We now work in either of the last two ranges. We first explain how to determine the reserve rule for these lists, leaving the rule for the first $J$ lists unspecified. We then bound the error in rounding, assuming we use the resulting distribution. These arguments hold also for a mixture of rules that agree on the last two ranges.

\paragraph{Permitted exchanges.}
Density means the value of a rank to the agent divided by its list weight. Densities are nonincreasing within a list. Split each retained option, after assigning lists, into two copies of equal probability. Use the same copy in both of these ranges. A source list $P$ can offer exchanges to the following destination lists $Q$ within its range.
\begin{itemize}
\item In the first copy, a request on list $P$ can be replaced on any finer list $Q$ by $P/Q$ copies of a rank of at least the same density.
\item In the second copy, order the option's requests on list $P$ by rank and group them consecutively into groups of $s/P$ requests, leaving a possible final incomplete group alone. On any coarser list $Q$, a complete group can be replaced by $s/Q$ copies of a rank of density at least the highest in the group.
\end{itemize}
Use the last eligible rank among the legal destinations; if there is none, offer no exchange to that list. We \emph{record} a request of the first copy at its own rank, with capacity $P$, and a complete group of the second copy at its last rank, with capacity $s$. The capacity is shared among all possible destinations: we may use the request or group only once. All the exchanges preserve total weight and cannot decrease the recipient's value. Charging a group's removal at its last rank never overstates the decrease in a source prefix.

\begin{definition}[Cuts]\label{def:cuts}
A cut $A$ in a range consists of one prefix, possibly empty, on each of its lists. Write $S(A)$ for the lists whose prefix contains a position $(r,P)$ with $\phi_{rP}>0$ and $\bar p_r\le64P$. A request or group can \emph{leave} $A$ if its recorded rank is in $A$ and some offered destination is outside $A$. After choosing one option per agent, write $c_A(X)$ for the selected capacity that can leave $A$ from ranks recorded in $X\subseteq A$, counting each request or group only once. Put $c(A)=c_A(A)$.
\end{definition}

The reason to consider cuts is that earlier goods can supply later requests on their list. Thus a shortage can be witnessed by prefixes. We will bound the discrepancy in the requested weight in $A$ in terms of $c(A)$ and two sources of extra supply: the reserve in $A$ and the requests already removed by omissions. For any set $X$ of positions, let $o(X)$ denote the expected weight removed by omissions, the sum of $P(1-a_r)\phi_{rP}$ over positions $(r,P)\in X$. Like $c_A(X)$, this quantity is additive over disjoint sets. Unlike $c_A(X)$, it is known before rounding.

When making intervals and pieces of a list use only positions with $\phi_{rP}>0$ and $\bar p_r\le64P$, keeping their original order. These include every possible retained origin. For a set $I$ of such positions on one list put $m(I)=P\sum_{r\in I}\phi_{rP}$. This is the expected weight before omissions, of which each agent contributes exactly $m(I)/n$. A cut uses the full order of legal positions, including those that are destinations only. Thus an interval below may skip destinations but never skips an intervening origin.

\paragraph{Comparing two cuts.}
Suppose $A$ contains an interval $X$ on a finer list and misses an interval $Y$ on a coarser list. If many groups in $X$ cannot move to $Y$, their agents must value some rank in $X$ highly enough to move individual requests from $Y$ to $X$. We quantify this comparison at several scales. We will use it both to reserve goods before choosing the prices and to order the requests once we know the prices.

For an interval $I$ in list $P$, write $w_c(I)$ for the weight an expanded option $c$ requests there, zero on omission. Define
\[
 \mu(I)=\sum_i \E_{c\text{ of }i}\big[(w_c(I)-2s)_+\big].
\]
In each option mark $\min(2s,w_c(I))$ weight in $I$, so that the expected unmarked weight is $\mu(I)$. In the first copy mark from the left. In the second copy first mark all requests in $I$ not in complete groups wholly contained in $I$, then mark the remaining amount from the left. The first and last groups meeting $I$ account for all exceptions, so this is possible. We may mark part of a request; exchanges still apply to whole requests or groups. In particular $\mu(I)\le m(I)$.

We call $m(I)$ the \emph{mass} of $I$ to distinguish it from the weight of an individual request. To compare intervals across lists we use the adjusted mass $M(I)=2^{8k}m(I)$ on list $P=2^{-k}$. The factor $2^{8k}$ will allow us to sum errors over the possible destinations of an exchange. Let $W$ be a sufficiently large absolute constant and put $R=2^{16}$. For $0\le j<K$ use the scales $t_j=WR^{j/2}$, where $K$ is the smallest positive integer with $WR^{K/2}>(512n^2)^{10}$. The right side bounds the sum of adjusted masses: $2^k\le256h$, the sum of the unadjusted masses is at most $h$, and $h\le n^2$. In particular $K=O(L)$.

At stage $j$ we consider intervals $I\subseteq A$ on a single list $P=2^{-k}$ with $\mu(I)\ge W$ and $M(I)\le\sqrt R\,t_j$. Put $\epsilon=1/1000$ and $\beta=\epsilon/(8\sqrt R)$. Consider the following two conditions on $I$ and $A$, where $d$ denotes a positive difference of list indices within the range.
\begin{enumerate}
\item\label{cond:coarser} For each coarser list of index $k-d$, the expected unmarked weight in $I$ in the second copy that cannot leave $A$ via this list is at least $\epsilon W/d^2$.
\item\label{cond:finer} For each finer list of index $k+d$, the expected weight in $I$ in the first copy that can leave $A$ via this list, plus $o(I)$, is at most $\beta W2^{4d}M(I)/t_j$.
\end{enumerate}
Both expectations include the probability $1/2$ of the indicated copy. We use the two conditions differently: we will require the first on each of several intervals, but allow the second to fail on a small fraction of them for each fixed destination.

\begin{lemma}\label{lem:cross}
Suppose $X\subseteq A\setminus D$ and $Y\subseteq D\setminus A$ are intervals as above at the same stage, with $X$ on the finer list. If $X$ satisfies condition~\ref{cond:coarser} for $A$, then $Y$ fails condition~\ref{cond:finer} for $D$ for the destination list of $X$.
\end{lemma}

\begin{proof}
Let $d$ be the difference of the list indices. Let $S$ consist of agents who, in a positive-probability second copy, have a group wholly in $X$ with some unmarked weight that cannot leave $A$ via the list of $Y$. Since each agent contributes at most $m(X)/n$ in expectation, $|S|m(X)/n\ge\epsilon W/d^2$.

For each such agent the highest-density request of her indicated group has strictly higher density than every positive-$\phi$ position of $Y$. Otherwise the last eligible destination would lie outside $A$. That request in $X$ has positive $\phi$ and lies outside $D$. Consequently every first-copy request of this agent in $Y$ can leave $D$ via the list of $X$. Before omissions the agents of $S$ have expected weight $|S|m(Y)/n$ in $Y$. Counting half of what is retained and all omitted weight, the quantity in condition~\ref{cond:finer} for this destination is at least
\[
 \frac{|S|m(Y)}{2n}\ge\frac{\epsilon Wm(Y)}{2d^2m(X)}
 \ge\frac{\epsilon W2^{8d}}{2d^2\sqrt R}\frac{M(Y)}{t_j}
 >\beta W2^{4d}\frac{M(Y)}{t_j}.
\]
The second inequality uses $M(X)\le\sqrt R\,t_j$ and the last uses $4\cdot 2^{4d}>d^2$.
\end{proof}

\subsubsection{Where to reserve goods}\label{sec:reserves}

At stage $j$, put $\lambda_j(I)=(M(I)/t_j)^2$. We will use this quantity to measure the contribution of $I$ to a group. Its square dependence on mass matters: an interval that remains in the construction for one more stage will contribute only $1/R$ as much at that stage.

A test in a range consists of a cut $A$ and a collection $\mathcal I$ of pairwise disjoint intervals, each on one list in the range. They need not all be on the same list. The test is \emph{active} at stage $j$ if the following requirements hold:
\begin{itemize}
\item For every $I\in\mathcal I$ we have $I\subseteq A$, $\mu(I)\ge W$, $M(I)\le\sqrt R\,t_j$, and condition~\ref{cond:coarser} holds.
\item The sum $\lambda_j(\mathcal I)=\sum_{I\in\mathcal I}\lambda_j(I)$ is at least $1/2$.
\item For each fixed destination list $Q$, the intervals on coarser lists that fail condition~\ref{cond:finer} for $Q$ contribute at most $\lambda_j(\mathcal I)/16$ to this sum.
\end{itemize}
Write $T(A)$ for the set of stages at which $A$ has an active test.

The rule must decide where to put the reserve at $p$, whereas intervals and active tests are determined only later, at the average prices $\bar p$. The following tournament uses only $p$ and the agents' preferences over ranks.

At each stage $j$ compare the present lists in this range at their respective ranks $r_k(p)$. Between a finer list $k$ and a coarser list $l$, with $d=k-l$, let $k$ win if the fraction of agents who strictly prefer $(r_k(p),2^{-k})$ to $(r_l(p),2^{-l})$ in density is at least
\[
 \frac{\epsilon W2^{8k}}{d^2\sqrt R\,t_j}.
\]
Otherwise $l$ wins. Let $\pi_j^p$ be a distribution winning against each fixed present list with probability at least $1/2$, counting a tie with itself as half. This distribution exists by the minimax theorem for the symmetric game with opposite payoffs for a win and a loss. Use zero masses if no list is present. For a sufficiently large integer $F$ reserve on each present list $k$ weight
\[
 B_k(p)=F\left(1+\lceil L\sqrt{s}\rceil+\sum_{j=0}^{K-1}\pi_j^p(k)\right).
\]
The first two terms give the same baseline on every present list of the range. The total over both ranges is $O_F(L)$, since $K=O(L)$ and the sum of $\sqrt s$ over lists is bounded.

For each list take the first rank at which the cumulative expected baseline reaches $32s$. Move all reserves earlier than that rank to it; if there is no such rank, discard the reserves of that list. In addition to the legal positions specified earlier, allow as destinations the ranks $r_k(p)$ at or after this threshold for $p$ in the support. By \eqref{eq:markov} every previously legal position is also at or after the threshold. Thus a nonempty legal prefix has reserve at least $32s$. The probability that some present list in the range has its rank strictly before its threshold, counting also lists whose reserves were discarded, is at most $32s\,2^{b/4}/F$ by summing over lists. This is less than $1/32$ for our choice of $F$.

\begin{lemma}\label{lem:hit}
Every cut $A$ in either of the last two ranges satisfies
\begin{equation}\label{eq:hit}
 B(A)\ge F\left(\tfrac{31}{32}(1+L\sqrt s)|S(A)|+\tfrac14|T(A)|\right).
\end{equation}
\end{lemma}

\begin{proof}
The baseline contribution follows from \eqref{eq:markov} at the first position $(r,P)$ with $\phi_{rP}>0$ and $\bar p_r\le64P$ on each list in $S(A)$. Fix an active test at stage $j$. Draw an interval $I$ of the test proportionally to $\lambda_j(I)$, independently draw a pair from $\lambda$, and at its prices $p$ draw a list $l$ from $\pi_j^p$ if possible. Write $k$ for the list of $I$. With probability at least $31/32$, $r_k(p)$ exists and is no later than the first position of $I$. Conditional on any such $I,p$, the draw $l$ wins against $k$ with probability at least $1/2$.

Suppose this happens, $r_l(p)$ was not moved or discarded, and it is outside $A$. Clearly $l\ne k$. If $l<k$, condition~\ref{cond:coarser} gives agents of fraction at least $\epsilon W/(d^2m(I))$ with a complete group in $I$ unable to leave via $l$, where $d=k-l$. As in \Cref{lem:cross}, each sees some request there of density strictly higher than at $r_l(p)$, and hence so is the density at $r_k(p)$. Since $2^{8k}m(I)\le\sqrt R\,t_j$, this means $k$ wins, a contradiction.

If $l>k$, put $d=l-k$. The winning fraction for $l$ sees every position in $I$ below $r_l(p)$ in density. The first-copy weight able to leave via $l$ plus omissions is therefore at least $\epsilon W2^{8l}m(I)/(2d^2\sqrt R\,t_j)>\beta W2^{4d}M(I)/t_j$. Thus condition~\ref{cond:finer} fails. For each fixed $p,l$ this event has probability at most $1/16$ over $I$. Subtracting also the probability of moving or discarding a reserve leaves at least $(31/32)/2-1/16-1/32>1/4$ of the stage distribution in the cut. Summing proves the lemma.
\end{proof}

\subsubsection{Combining the orders of requests}\label{sec:order}

We now construct one order at each stage of each range. Our goal is to represent a cut by a sequence of prefixes of these orders. There are two ways the representation can incur error. A piece may be on the wrong side of its prefix when it first enters an order. Also, when we combine entries into groups for the next stage, the new prefix may disagree with the preceding prefix on some children of these groups. We will bound both errors in terms of the exchanges available \emph{after} rounding. The orders themselves must be fixed before rounding.

\paragraph{Pieces and groups.}
Work in one range. Divide each list into consecutive pieces, ending a piece as soon as $\mu$ reaches $W$. Such a full piece has $\mu\in[W,W+1]$, since adding one rank increases $\mu$ by at most its expected weight, at most one. Leave a possible short final piece aside. Each full piece $I$ has $W\le M(I)$ and is introduced at the unique stage $j$ with $t_j\le M(I)<\sqrt R\,t_j$.

At stage $j$, the \emph{new entries} are the full pieces introduced at this stage. The \emph{old entries}, if any, are the groups carried forward from stage $j-1$, in one sequence. We merge the entries into an order $O_j$ preserving the relative order of the old entries. We then group the first $R$ entries together, the next $R$ together, and so on, permanently setting aside a final remainder of fewer than $R$ entries. Each group becomes one old entry of the next stage. Its $R$ immediate children are the entries just grouped together.

For an entry $v$ at stage $j$, let $w_v=\sum_{I\in v}\lambda_j(I)$, summing over its constituent full pieces. A new entry has $1\le w_v<R$. The weight of an old entry is the average of its children's weights since $t_j^2=Rt_{j-1}^2$. Thus every entry has weight in $[1,R)$. At the last stage there are fewer than $R$ entries: otherwise the square root of the sum of the squared adjusted masses of their constituent pieces would be at least $\sqrt R\,t_{K-1}$, greater than the total adjusted mass.

\paragraph{A weighted ordering lemma.}
We choose the order by comparing entries in pairs. The comparisons need not be transitive. The following lemma allows some exceptions to the comparisons while preserving the order of the old entries. For a set of entries $V$ write $w(V)=\sum_{v\in V}w_v$.

\begin{lemma}\label{lem:tournament}
Let entries of weights in $[1,R]$ be compared in a tournament, and fix an order on a subset of old entries. There is an order of all entries respecting the old order with the following property. Let $\mathcal U$ be any set of entries, and suppose that outside an exceptional set $\mathcal E$ every entry of $\mathcal U$ beats every entry not in $\mathcal U$. If the old entries in $\mathcal U$ differ from some prefix of the old order by a symmetric difference of weight $\gamma$, then the resulting order has a prefix $\mathcal P$ with $w(\mathcal P\triangle\mathcal U)\le5w(\mathcal E)+2R+2\gamma$.
\end{lemma}

\begin{proof}
Put $b=w(\mathcal E)$. The \emph{score} of an entry is the total weight of the entries beating it. First sort the entries in increasing order of score, breaking ties arbitrarily. Let $\mathcal P_0$ consist of all entries with score at most $w(\mathcal U)+b$. It includes $\mathcal U\setminus\mathcal E$. Every entry in $V=\mathcal P_0\setminus(\mathcal U\cup\mathcal E)$ loses to $\mathcal U\setminus\mathcal E$, so its score within $V$ is at most $2b$. Summing these internal scores weighted by the entries' own weights gives
\[
 2b\,w(V)\ge\sum_{\{u,v\}\subseteq V}w_uw_v
 =\frac12\left(w(V)^2-\sum_{v\in V}w_v^2\right)\ge\frac12w(V)(w(V)-R).
\]
Hence $w(V)\le4b+R$ and $w(\mathcal P_0\triangle\mathcal U)\le5b+R$.

Keep the new entries in sorted order. Before each new entry insert the longest prefix of the prescribed old order of weight at most the weight of old entries preceding this new entry in the sorted order, inserting only entries not yet placed. Append the remaining old entries. We can realize the new entries of $\mathcal P_0$ exactly and its old weight to within $R$ by a prefix $\mathcal P$ of this order: use the longest old prefix of weight at most the old weight of $\mathcal P_0$. Its length lies between the insertion lengths at the last included and first excluded new entries, with endpoints zero and the full old count if needed.

By nestedness, the old part of $\mathcal P$ differs from the approximating old prefix for $\mathcal U$ by precisely the absolute difference of their weights. This is at most $R+\gamma$ plus the weight of the old part of $\mathcal P_0\triangle\mathcal U$. Returning to the old part of $\mathcal U$ costs another $\gamma$. Adding the error on new entries gives $w(\mathcal P\triangle\mathcal U)\le w(\mathcal P_0\triangle\mathcal U)+R+2\gamma$, as desired.
\end{proof}

\paragraph{Comparing the entries.}
At stage $j$, first compare pairs of constituent pieces. On one list the earlier piece wins. For $X$ on a finer list and $Y$ on a coarser list, let $X$ win if some cut contains $X$, misses $Y$ entirely, and satisfies condition~\ref{cond:coarser} on $X$. Otherwise $Y$ wins. By \Cref{lem:cross}, if a cut contains $Y$ and misses $X$ entirely, a loss by $Y$ implies failure of condition~\ref{cond:finer} on $Y$ for the list of $X$. The lemma applies because both pieces have adjusted mass at most $\sqrt R\,t_j$, even if they were introduced earlier.

To compare two entries, draw one constituent piece from each independently, proportionally to $\lambda_j(I)$. The entry whose piece wins with probability greater than $1/2$ wins the comparison, breaking ties arbitrarily. This defines a tournament. Use the order of \Cref{lem:tournament} as $O_j$, with the old entries in their inherited order. This finishes the construction.

\subsubsection{Choosing one option per agent}\label{sec:round}

We use the following simultaneous rounding lemma. For a sum of weights, its \emph{discrepancy} is the selected total minus its original expectation. The part of the lemma concerning a forest will let us control the errors across all stages together.

In each forest the vertices occupy levels $0,\ldots,d-1$, with the parent of a vertex, if present, one level earlier. Each level is ordered: vertices with parents come first, in nondecreasing order of their parents, followed by roots. Leaves need not lie at the same level. Choose any prefix at each level and let $f(v)$ indicate membership. Write $\rho(v)$ for the parent of $v$, taking $f(\rho(v))=0$ at a root. Let $\theta$ be the number of nonempty prefixes and $\Phi=\sum_v |f(v)-f(\rho(v))|$. Thus $\Phi$ counts changes of membership from a parent to a child, including the selected roots.

\begin{lemma}\label{lem:round}
All lists and forests below have $n^{O(1)}$ positions and vertices in total. Each of $n$ agents has a lottery on finitely many options with $n^{O(1)}$ options in total. An option specifies nonnegative weights on positions in ordered lists, of total weight at most one across the lists. We may use a constant number of such families with this bound separately in each. It also specifies nonnegative weights of total at most one on the leaves of a collection of forests as above. We can choose one option per agent satisfying the following bounds simultaneously:
\begin{enumerate}
\item On any interval of expected weight $X$ in a list the absolute discrepancy is $O(\log(2+X))$. If each option places at most $b$ weight on the entire list, the absolute discrepancy on each interval is also $O(L\sqrt b)$.
\item Each leaf has constant absolute discrepancy. In each forest, for every choice of prefixes, the absolute discrepancy on the leaves in the prefixes is $O(\theta+\Phi)$.
\item One further linear statistic of the choices, with arbitrary coefficients, does not increase.
\end{enumerate}
\end{lemma}

We prove \Cref{lem:round} in \Cref{app:round}. To apply it, put the orders $O_{K-1},\ldots,O_0$ of each range on successive levels of a forest. Each old entry has its $R$ children in the following level, the entries set aside are roots, and the new entries are the leaves. The requirement on the orders holds because we preserved the relative order of the old entries. Place on each leaf the weight of the requests in its full piece.

The expanded lotteries have polynomial support by the bound in \Cref{sec:prices}; the additional copies for the first $J$ lists below increase the size by only a factor of two. Divide all weights in a family by a suitable absolute constant whenever needed. Use the last statistic for total resource demand, so the selected demand is at most one. Count omissions with unit weight at one position, giving at most $Z+O(L)$ omissions.

\paragraph{Partial pieces.}
In each piece, including a short end, track the marked and unmarked weights separately in rank order, each on its own list. The first estimate of \Cref{lem:round} bounds the discrepancy on any interval within the piece by $O(L\sqrt{s}+\log(2+W))$: the marked weight per option is at most $2s$, and the expected unmarked weight is at most $W+1$. On a \emph{whole} full piece we will use the constant bound for a leaf, irrespective of $s$.

\paragraph{Exchanges to coarser lists.}
We show that if a full piece $I$ contained in a cut $A$ fails condition~\ref{cond:coarser}, then $c_A(I)\ge W/3$. Fix such a piece before considering the cut. For each coarser list, the sets of unmarked requests in second copies in $I$ that cannot leave via that list are nested as its prefix grows. Take the largest such set of expected weight less than $\epsilon W/d^2$, using the empty set if there is none. Here $d$ is the difference of the two indices. The union over coarser lists has expected weight less than $2\epsilon W$, since $\sum_{d\ge1}1/d^2<2$.

Track the unmarked weight of second copies in $I$ outside this union as a single position per full piece. The expected weight at this position lies between $W/2-2\epsilon W$ and $(W+1)/2$. The discrepancy is $O(\log(2+W))$, so the selected weight is at least $W/3$ for $W$ sufficiently large. If the condition fails, all this weight can leave via the offending list. All groups contributing to it lie wholly in $I$, so their recorded capacities count toward $c_A(I)$.

\paragraph{Exchanges to finer lists.}
We need a different estimate for condition~\ref{cond:finer}. Its right side can be very small for a piece introduced many stages earlier. We bound the error on several such pieces together.

Fix an entry $v$ at stage $j$, a source list $P$ of index $k$ and a finer destination list $Q$ of index $k+d$. For $a\ge0$ consider the constituent pieces of $v$ on $P$ introduced at stage $j-a$. There are at most $R^a$ such pieces, since each group has $R$ children. In the order of $P$, those wholly contained in $A$ form a prefix of this sequence. Let $H$ be their union and let $e_{A,Q}(H)$ be the expected weight of first-copy requests in $H$ able to leave $A$ via $Q$. We can ensure that for all these choices and all cuts,
\begin{equation}\label{eq:finer}
 e_{A,Q}(H)+o(H)\le 2(c_A(H)+o(H))+C_1(a+1)^4d^2
\end{equation}
for an absolute constant $C_1$.

To see this, pad the sequence by empty pieces to length $R^a$ and bisect it repeatedly down to single pieces. For each resulting dyadic block, including the entire sequence, form one list of its first-copy requests in order of last eligible destination on $Q$, putting requests with no eligible destination first. For a block contained in $A$, every origin lies in $A$, so the requests able to leave $A$ via $Q$ form a suffix of its list. Divide the weights in this list by $(a+1)^3d^2$. For fixed $a$, a request is in at most one such entry at one stage, and for each $d$ it is in at most $1+a\log R$ blocks. Thus the total scaled weight per option across all these lists is bounded by
\[
 2\sum_{a\ge0}\sum_{d\ge1}\frac{1+a\log R}{(a+1)^3d^2}=O(1).
\]
For a suffix of scaled expectation $x$, the discrepancy bound $O(\log(2+x))$ is at most $x/2$ plus an absolute constant. Undo the scaling and add over the $O(a+1)$ dyadic blocks into which the prefix $H$ decomposes; each is contained in $H\subseteq A$, so the suffix estimate applies to it. Since the selected weight leaving via this destination is at most $c_A(H)$, this proves \eqref{eq:finer}. All the lists just described are fixed before rounding: the cut only determines which suffixes and which intervals we use.

\subsubsection{Bounding the discrepancy on a cut}\label{sec:cut-discrepancy}

Fix a cut $A$ in one range. We will choose a prefix $P_j$ of each order $O_j$. We first bound the total weight of pieces on which the exchange conditions fail. We then show how to choose the prefixes, and finally apply the bound for the forest in \Cref{lem:round}.

\paragraph{Failures of the exchange conditions.}
A full piece is included, missed or partial according to whether $A$ contains all, none or some but not all of it. For an entry $v$ at stage $j$, let $U_v$ be the sum of $\lambda_j(I)$ over its partial pieces and its included pieces failing condition~\ref{cond:coarser}. Over all entries of all stages,
\begin{equation}\label{eq:coarse-errors}
 \sum_v U_v=O\big(|S(A)|+c(A)/W\big).
\end{equation}
Indeed, there is at most one partial piece per list in $S(A)$. Every included piece failing the condition costs at least $W/3$ of the selected capacity by \Cref{sec:round}, and the pieces are disjoint. Each piece has weight less than $R$ at introduction, decreasing by a factor of $R$ at every subsequent stage in which it occurs.

Let $V_v$ be the maximum, over destination lists $Q$, of the total $\lambda_j(I)$ of included pieces in $v$ on lists coarser than $Q$ that fail condition~\ref{cond:finer} for $Q$. We need only a maximum because we compare these pieces against one piece of another entry at a time. Put $V'_v=V_v$ if $V_v\ge1/64$, and $V'_v=0$ otherwise. We claim that
\begin{equation}\label{eq:fine-errors}
 \sum_v V'_v=O\big((c(A)+o(A))/W\big).
\end{equation}

Fix $Q$ and group pieces as in \eqref{eq:finer}, by $a$ stages since introduction and $d$ indices from $Q$. A failure for $Q$ satisfies
\[
 \lambda_j(I)=\left(\frac{M(I)}{t_j}\right)^2
 \le\frac{\sqrt R\,R^{-a/2}}{\beta W2^{4d}}\big(e_{A,Q}(I)+o(I)\big),
\]
since $M(I)/t_j<\sqrt R\,R^{-a/2}$. Sum first over the failures in $H$, bounding the sum of the nonnegative terms in parentheses by their total on $H$. Apply \eqref{eq:finer}, then sum over $a,d$. Writing $a(I)$ for the number of stages since $I$ was introduced, we obtain
\[
 V_v\le\frac{C_2}{W}\left(1+\sum_{\substack{I\in v\\ I\subseteq A}} R^{-a(I)/2}\big(c_A(I)+o(I)\big)\right)
\]
for an absolute constant $C_2$. Indeed, for a fixed destination each piece contributes to only one pair $a,d$, and $\sum_{a\ge0,d\ge1}R^{-a/2}2^{-4d}(a+1)^4d^2$ converges. The bound is independent of $Q$, so it also bounds the maximum. Take $W\ge128C_2$. When $V'_v>0$, the additive term $C_2/W$ is at most $V_v/2$. Move it to the left and sum over entries, using $\sum_{a\ge0}R^{-a/2}=O(1)$ for each piece. This proves \eqref{eq:fine-errors}.

\paragraph{Choosing the prefixes.}
Let $p_j$ be the length of $P_j$, let $g_j$ be the number of old entries in it, and let $N_j$ be the number of new entries for which membership in $P_j$ disagrees with being wholly included in $A$. Thus partial pieces count as not included. Expanding the $g_j$ old entries gives a prefix of $O_{j-1}$ of length $Rg_j$. The next lemma bounds both the number of errors on new entries and the changes between consecutive prefixes.

\begin{lemma}\label{lem:order}
There are prefixes $P_j$, empty for $j\notin T(A)$, satisfying
\begin{equation}\label{eq:error}
 \sum_{j=0}^{K-1}N_j+\sum_{j=1}^{K-1}|p_{j-1}-Rg_j|
 =O\left(|S(A)|+|T(A)|+\frac{c(A)+o(A)}{W}\right).
\end{equation}
\end{lemma}

\begin{proof}
At stage $j$ call an entry included if at least half of its weight is on included pieces, and let $\mathcal U_j$ be the set of included entries. For each entry $v$ let $z_v$ be the weight of its pieces disagreeing with this classification. Throughout this argument the weight of a piece at stage $j$ means $\lambda_j(I)$. Put $D_j=\sum_{v\in O_j}z_v$ and $E_j=\sum_{v\in O_j}(U_v+V'_v)$.

Declare an entry exceptional if $z_v+U_v+V'_v\ge w_v/8$. The exceptional entries have total weight at most $8(D_j+E_j)$. We show that outside these exceptions every included entry beats every entry not included. Indeed, an included nonexceptional entry $v$ has more than $7w_v/8$ on included pieces satisfying condition~\ref{cond:coarser}. Fix any entirely missed piece of a second entry. Among these included pieces, only those failing condition~\ref{cond:finer} for the missed piece's list can lose to it. Their weight is at most $V_v\le V'_v+1/64\le w_v/8+w_v/64$, since $w_v\ge1$. A nonexceptional entry that is not included has more than $7/8$ of its weight on entirely missed pieces, since partial pieces count toward $U_v$. Thus the probability that the piece drawn from $v$ wins exceeds $(7/8-1/8-1/64)(7/8)>1/2$.

Let $H_j$ be the total weight of pieces whose inclusion in $A$ disagrees with membership of their entry in $P_j$. Set $H_{-1}=p_{-1}=0$. On the old entries consider the prefix $\mathcal Q_j$ of length $\lfloor p_{j-1}/R\rfloor$. This is well defined even if $P_{j-1}$ meets a final incomplete group. Using $\mathcal Q_j$ on the old entries incurs disagreement of weight at most
\[
 \zeta_j=H_{j-1}/R+R\,\mathbf 1_{\{p_{j-1}>0\}}.
\]
Indeed, the weights of pieces are divided by $R$ and at most one complete group is partly in the preceding prefix. The new entries are single pieces. Since classifying by majority minimizes disagreement on each entry, $D_j\le\zeta_j$. By comparing both classifications with the pieces themselves, the symmetric difference between $\mathcal Q_j$ and the old part of $\mathcal U_j$ has weight $\gamma_j\le\zeta_j+D_j\le2\zeta_j$.

When $j\in T(A)$, apply \Cref{lem:tournament} with $\mathcal U_j$ and $\mathcal Q_j$. The resulting prefix satisfies
\[
 H_j\le D_j+40(D_j+E_j)+2R+2\gamma_j\le45\zeta_j+40E_j+2R.
\]

When $j\notin T(A)$ take $P_j$ empty. For each entry let $u_v$ be the weight of its included pieces satisfying condition~\ref{cond:coarser}. If $u_v\ge1/2$, these pieces would give an active test unless $V_v>u_v/16$. Thus $u_v\le16V'_v$. If $u_v<1/2$, then $u_v\le w_v-u_v$ since $w_v\ge1$. In an included entry $w_v-u_v\le z_v+U_v$, and in an entry not included $u_v\le z_v$. In all cases the total weight of included pieces is at most $u_v+U_v\le z_v+2U_v+16V'_v$. Hence $H_j\le D_j+16E_j$.

Since a nonempty prefix requires $j\in T(A)$, summing the two bounds gives
\[
 \sum_j H_j\le \frac{45}{R}\sum_j H_j+47R|T(A)|+40\sum_j E_j.
\]
As $45<R$, \eqref{eq:coarse-errors} and \eqref{eq:fine-errors} bound $\sum_j H_j$ by the right side of \eqref{eq:error} up to a constant factor. The same holds for $\sum_j\zeta_j$. Each new entry has weight at least one, so $N_j\le H_j$. Also, the old part of $P_j$ and $\mathcal Q_j$ are nested, and their symmetric difference has weight at most $H_j+\zeta_j$ by comparison with the included pieces. Every old entry has weight at least one, so $|g_j-\lfloor p_{j-1}/R\rfloor|\le H_j+\zeta_j$. Consequently $|p_{j-1}-Rg_j|\le R(H_j+\zeta_j)+R\,\mathbf 1_{\{p_{j-1}>0\}}$. Summing proves the lemma.
\end{proof}

\paragraph{The error on the selected prefixes.}
Write $\Delta(A)$ for the discrepancy in the total weight requested in $A$. Apply \Cref{lem:round} to the forest of this range, with the prefixes of \Cref{lem:order}. We have $\theta\le |T(A)|$. Since the children of the selected old entries form a prefix and all ungrouped entries come last, the number of membership changes, including those at roots, is
\[
 \Phi=p_{K-1}+\sum_{j=1}^{K-1}|p_{j-1}-Rg_j|.
\]
The first term is less than $R$ and vanishes if the last prefix is empty. Thus the discrepancy on the leaves in these prefixes is bounded by the right side of \eqref{eq:error} up to a constant factor.

Passing to the pieces wholly contained in $A$ changes at most $\sum_j N_j$ whole leaves, each with constant discrepancy. It remains to include at most one partial piece or short final piece per list in $S(A)$. By the partial piece estimate of \Cref{sec:round}, we obtain
\[
 |\Delta(A)|\le C_3\left((\log(2+W)+L\sqrt s)|S(A)|+|T(A)|+\frac{c(A)+o(A)}{W}\right).
\]
Here $C_3$ is independent of $F$ and of all sufficiently large $W$: in particular, the rounding lemma bounds the discrepancy on a whole leaf independently of its expected weight. Choose $W$ large enough that $C_3/W\le1/2$ and then $F$ sufficiently large. By \eqref{eq:hit}, every cut in either of the last two ranges satisfies
\begin{equation}\label{eq:flow}
 \Delta(A)\le c(A)+\frac12 o(A)+\frac14 B(A).
\end{equation}

\subsubsection{Exchanges on the first lists}\label{sec:first}

For the first $J$ lists, making all groups have weight one would leave too much error on incomplete groups. Instead we let the group size depend on its own list. To move one request to a coarser list, we may combine several groups of the same agent from different lists. The next lemma gives two properties of these exchanges. The first bounds how much weight can stay inside a cut despite the existence of attractive destinations outside. The second ensures that the offers we count really suffice for an integral allocation.

Take $N$ to be an upper bound on the number of selected requests and $\kappa\ge2$ an integer branching factor, and put
\[
 T=2+\lceil\log(J+1)\rceil,\qquad D=\lceil\log_\kappa\max(2,N)\rceil,\qquad
 \rho_t=2^{-T-8}(128\kappa J)^{t-T}\quad(0\le t\le T).
\]
Throughout the argument for the first lists, a cut specifies a rank prefix on each of them. Legal destinations on each list must include all origins there.

\begin{lemma}\label{lem:mixed}
Suppose each agent's requests on the first $J$ lists have weight at most two. For each agent $i$ we can form disjoint groups $x$ of her requests, of weights $v_x$, each group on one list. At its last rank record offers to other positions, with shared capacity $\rho_0v_x$. Let $c_i(A)$ count this capacity once per group recorded in $A$ with an offer outside $A$. The groups and density thresholds of offers depend only on this agent's requests and values. Restricting the legal destinations without removing any origin cannot increase $c_i(A)$.

For $0<Q\le1$ let $d_i(A,Q)$ be the greatest density to $i$ at a legal position outside $A$ on a list of weight at most $Q$, or $-\infty$ if none exists. For an absolute constant $C$,
\begin{equation}\label{eq:mixed}
 \begin{aligned}
 &\text{weight of $i$'s requests in $A$ on lists of weight at most $Q$}\\
 &\qquad\text{with density at most $d_i(A,Q)$}\ \le C Q^{1/4}+\rho_0^{-1}c_i(A).
 \end{aligned}
\end{equation}
Suppose at each position we specify a nonnegative supply of weight. If in every cut the demand minus supply is at most $\sum_i c_i(A)$, then integral exchanges can meet every list's prefix supply bounds with $O(T(1+D))$ additional weight at the beginning of each list, without decreasing any agent's value. We may also include disjoint individual requests with the first-copy offers of \Cref{sec:switches}, counting their outgoing capacity in addition to $\sum_i c_i(A)$.
\end{lemma}

We prove the lemma in \Cref{app:mixed}. We use $N=4n^3$ and $\kappa=2^{\lceil\sqrt{\lceil\log(2+L)\rceil}\rceil}$. Thus $\rho_0^{-1}=L^{o(1)}$ and $JT(1+D)=o(L)$ since $J=O(\log\log L)$ and $D=O(1+L/\sqrt{\log L})$. Independently of the two copies on the last two ranges, split every option into two equiprobable copies on the first lists. In the first copy offer each request individually to all finer lists among the first $J$ as before. In the second use \Cref{lem:mixed}. Count only the initial offers of the lemma. For a cut $A$, use $c(A)$ for the sum of the two capacities after selection. Before selection its expectation includes the probability $1/2$ of each copy.

\subsubsection{A discrepancy bound for the first lists}\label{sec:prefix}

Two cuts allowing little exchange cannot differ arbitrarily. Suppose the second cut extends much farther on one list. For almost all agents, requests on finer lists in the first cut but outside the second must be exchangeable for the extra positions. Otherwise the first copy could use these requests as destinations to leave the second cut. By \eqref{eq:mixed}, the second copy then limits the weight on the finer lists. We state the rounding result for this situation without reference to valuations.

Represent each list by a line segment $[0,n^2]$. A cut is a union of one initial interval per line. Ignore endpoints and write $|U|$ for total length. Each option gives a nonnegative measure $\mu_i$ for agent $i$ on these lines. For a set $U$ put $E_b(U)=\sum_i\E[(\mu_i(U)-b)_+]$, the expected weight in excess of $b$ per agent.

For this argument put $d=\lceil L^{9/10}\rceil$, $R=2^d$ and $K=\lceil3L/d\rceil$, replacing the parameters used on the last two ranges. Extend the lines with zero weight to $R^K$. At each length $t=1,R,\ldots,R^K$ divide the lines into cells of length $t$, starting at zero. Given a family $\mathcal F$ of cuts, construct an order of the cells of that length by inserting the lines one at a time, from $J-1$ down to zero. Insert each cell $y$ after the longest prefix of the old order in which every cell meets every cut of $\mathcal F$ containing $y$ in full. Preserve the natural order within a line, which is possible since the insertion points are nondecreasing. On the suffix of lines of index at least $s$, let $P^s_t(A)$ be the prefix of the restricted order before the first cell disjoint from $A$, or the whole order if there is no such cell.

\begin{lemma}\label{lem:prefix}
In addition to the data of \Cref{lem:round}, let each option give a measure of mass at most one on $J=O(\log\log L)$ lines as above, with densities constant on polynomially many intervals. Suppose the total expected measure is dominated by length. Let $\mathcal F$ be a finite family of cuts. Suppose that whenever $A,A'\in\mathcal F$ and $A'$ extends $\delta\ge1$ farther than $A$ on line $j$, every measurable $U\subseteq A\setminus A'$ on lines of index strictly greater than $j$ satisfies, for a fixed constant $C$,
\begin{equation}\label{eq:comparison}
 E_{C2^{-j/4}}(U)\le L^C(1+|U|/\delta).
\end{equation}
Then we can make the choice in \Cref{lem:round} so that additionally the discrepancy $\Delta(A)$ on every $A\in\mathcal F$ satisfies
\begin{equation}\label{eq:prefix-bound}
 |\Delta(A)|\le C'\left(L^{19/20}+d\sum_{t,s}2^{-s/64}\,
 \mathbf{1}\{P^s_t(A)\text{ has at least three cells on one line}\}\right),
\end{equation}
where $t=1,R,\ldots,R^{K-1}$, $0\le s<J$, and $C'$ depends only on $C$ and the fixed bounds on sizes.
\end{lemma}

We prove \Cref{lem:prefix} in \Cref{app:prefix}. Its right side is $O(L)$ since $dK=O(L)$ and the coefficients decrease geometrically in $s$. More importantly, each term of the sum can be paid for by the line of the first cell of the corresponding order: whenever the term is present, the cut meets that line. This identifies where we would like to reserve weight. The difficulty is that the family of cuts with little exchange depends on the prices, which in turn depend on the reserves.

\subsubsection{Choosing the reserves on the first lists}\label{sec:grid}

We resolve this dependence using two finite grids. The first describes how much to reserve on each list. The second gives nearby mixtures of the resulting prices. We can use any one of these mixtures if, for each term of \eqref{eq:prefix-bound}, the lines charged at the nearby mixtures all meet the cut. We prove this last property by comparing only the first few cells of the orders.

For each pair $t,s$ in \eqref{eq:prefix-bound} assign a charge $\lceil Fd\,2^{-\lfloor s/64\rfloor}\rceil$ to one line of the suffix starting at $s$. Let $M$ be the sum of these charges and put $b=F(\lceil L^{19/20}\rceil+T(1+D))$. We have $M=O_F(L)$ and $Jb=o(L)$ for fixed $F$.

\paragraph{Distributing the charges.}
Let $x$ vary over the simplex of nonnegative vectors on the first $J$ lists with sum $M$. For every integer vector $v$ of this simplex apply \Cref{lem:prices}, assigning $b+v_k+2$ to each present list $k<J$ and using the rule of \Cref{sec:reserves} elsewhere. Use one common budget $\Xi=O_F(L)$. Write $\lambda_v$ for the resulting distribution. Any mixture of these distributions satisfies \eqref{eq:mixture}. We seek a mixture supported on vectors $v$ within one of $x$ in every coordinate. Each present list $k<J$ then receives at least $b+x_k$. Its final legal positions are exactly those with $\bar p_r\le64P$. Move reserves before the first legal position to that position, discarding the reserves of lists without legal positions. By \eqref{eq:markov}, each nonempty legal prefix now has at least $(31/32)(b+x_k)$ weight reserved.

For each $x$ interpolate between integer vectors by rounding each cumulative sum to $\lfloor\sum_{i\le k}x_i+U\rfloor$ with a common $U$ uniform on $[0,1)$ and taking differences. This yields weights $\theta_v(x)$ continuous since the length of each defining intersection is continuous. There are at most $J$ positive weights, and $|v_i-x_i|\le1$ on their support. Thus $\theta_v$ is a distribution on integer vectors. Write $a_v=\theta_v/\max_w\theta_w$. Round each positive $a_v$ independently to adjacent points of the grid consisting of zero, $n^{-12}$, successive multiples by the factor $1+L^{-6}$ up to one, and one, preserving the expectation. A zero stays zero. At least one coordinate is one. Normalize each resulting vector to sum one, obtaining a vector $u$ called a corner; call the mixture $\lambda(u)=\sum_v u_v\lambda_v$.

\paragraph{The charge at a corner.}
At each corner $u$ use the average prices $p^u$ of $\lambda(u)$ to define $\psi^u,\phi^u$ as in \Cref{sec:prices}. Temporarily omit exactly the options costing more than three, and use destinations with $p^u_r\le48P$. These include all origins of the remaining options: each such rank costs at most three, and $\phi^u_{rP}>0$ implies $p^u_r\le32P$. Their assigned weights total at most $3/2+3/32<2$ per option. Form the offers of \Cref{sec:first}. Let $\mathcal F_u$ consist of all rank cuts for which the expected capacity leaving the cut, including both copies with their probabilities, is at most $10H_0$, where $H_0=4L^6$. We allow all ranks as endpoints, including those that are not legal destinations.

Give rank $r$ on list $P$ length $P\psi^u_{rP}$, positive even at ranks with no requests. Each rank prefix thus corresponds to an initial interval. Construct the orders of \Cref{sec:prefix} for $\mathcal F_u$ at lengths $3t/2$ instead of $t$, padding each line to $3R^K/2$. For every $t,s$ assign its charge to the line of the first cell in the corresponding suffix order. Let $f(u)$ be the vector of total charges per line. Its coordinates sum to $M$.

\paragraph{A finite search.}
The map $x\mapsto\E f(u)$ is a continuous self-map of the simplex. Indeed, the interpolation probabilities agree at adjacent grid boundaries, and a coordinate becoming zero has vanishing probability of rounding to a positive value. Brouwer's fixed point theorem gives a point $x=\E f(u)$. We need only the following consequence. There is a support of at most $J$ integer vectors $v$, a choice of one coordinate $a_v$ fixed at one and a product of adjacent grid intervals for the others, such that a convex combination $x$ of the images of its corners is within one coordinatewise of every $v$ in the support. Take the support and intervals at the fixed point.

Find any such product and convex combination by enumeration and linear programming. Use any one of its corners for our actual distribution $\lambda$, prices $\bar p$ and omissions of \Cref{lem:prices}. Call all its corners \emph{reference points}. The coefficients in the convex combination of $f(u)$ need not be the probabilities in the actual mixture. We use them only for the reserve bound.

\paragraph{Comparing the lotteries.}
At any two reference points, the average prices in each coordinate differ by at most a factor $1+O(L^{-6})$ and an additive $O(J(n+K_0)n^{-12})$. Indeed, adjacent positive grid values have this ratio bound, the smallest positive value is $n^{-12}$, the normalizing sum is at least one, and each price is at most $n+K_0$. Thus the $z_r$ differ by factors $1+O(L^{-6})$ since $h\le n^2$, and the $\psi_{rP}$ by factors $1+O(L^{-5})$. In particular every rank prefix has comparable lengths in these coordinates, with zero length preserved exactly.

For any option costing at most three at both points, identify all assignments of a request outside the first $J$ lists with a single outcome. For any function of these assignments taking values in $[0,2]$, its expectation at either point is at most twice that at the other plus $n^{-50}$, for sufficiently large $n$. To see this, only $O(2^J)$ requests can use a first list at either point. On these requests we may use independent trials even when some are forced outside the first lists. Temporarily use the untruncated probabilities $\psi$. Products of the probabilities differ by factors at most $(1+O(L^{-5}))^{O(2^J)}<2$. Conditioning each trial back on its permitted choices changes either expectation by $O(2^J L2^{-100L})$.

All options actually retained cost at most two, hence at most three at every reference point by the bound of $3h$ requests. Their possible actual origins cost at most $32P$ at $\bar p$, and so are legal destinations at every reference point, whose destinations in turn are legal at $\bar p$. These inclusions follow from $P\ge1/(256h)$ and the price comparison. For a fixed assignment the outgoing capacity cannot decrease upon enlarging the destination sets, since the groups and offer thresholds are unchanged. This holds also when comparing the two sets on an assignment possible at the reference point alone: use the same groups and vary only the offered destinations. Hence every actual cut of expected capacity at most $H_0$ belongs to every $\mathcal F_u$. Indeed, using just the reference destinations, the expected capacity at the reference point on the retained probability masses is at most $2H_0+o(1)$ by the preceding comparison. Additional probability mass there, including partial omissions, totals at most $2K_0$, costing at most $4K_0$ in capacity. The comparison uses only bounded functions on the union of the two supports, which may be set to zero elsewhere.

\paragraph{Which lines pay for a cut?}
Use the union $\mathcal F=\bigcup_u\mathcal F_u$ of the reference families, now representing all rank cuts in the final coordinates of lengths $P\psi_{rP}$ at $\bar p$. In these coordinates use the original cell lengths $t$. In the final exchange problem extend each prefix of legal positions to all ranks through its last legal position, using the empty rank prefix if the legal prefix is empty.

Consider such a cut $A$ of actual expected capacity at most $H_0$. Suppose $P^s_t(A)$ contains three cells from line $k$. The first two are full, so at every reference point $u$ the first cell of length $3t/2$ on $k$ is full. If the line receiving the charge at $u$ does not meet $A$, the first cell in the reference order is empty. Apply \Cref{lem:chain} at $u$ from this cell to the first cell on $k$. The lemma provides a chain on lines of strictly increasing indices, with every intermediate cell first on its line. Each link has a witnessing cut in $\mathcal F_u$ containing its source cell and missing its target, except that the last witness need only end before the end of the first cell on $k$.

All these witnesses belong to $\mathcal F$. By the length comparison, in final coordinates they contain a full first cell of length $t$ at their source and miss the first cell at their target, except that the last witness ends before $2t$ on line $k$. The insertion rule therefore puts the first cell of the charged line before the third cell of $k$ in the final order. This contradicts the definition of $P^s_t(A)$. Thus $A$ meets the charged line at every reference point. Averaging with the coefficients giving $x$ shows that $\sum_{k:\,A\text{ meets }k}x_k$ covers all the corresponding charges, simultaneously over $t,s$.

\subsubsection{Bounding the discrepancy on the first lists}\label{sec:compare}

Spread each request uniformly over its rank interval of length $P\psi_{rP}$, and divide the resulting measures by two. Their masses are at most one per option. The total expected density is at most one and each agent contributes at most $1/n$, since $\phi_{rP}\le2\psi_{rP}$. We check \eqref{eq:comparison} for the union $\mathcal F$ in the final coordinates. We use unscaled weights in the argument and absorb the factor of two into constants.

Take $A\in\mathcal F_u$ and $A'\in\mathcal F_{u'}$. Suppose $A'$ extends $\delta\ge1$ farther on line $j$. For $\delta\le L^3$ the total expected weight at most $2|U|$ suffices. Otherwise let $Y$ consist of the intervening positions on that line with $\phi_{rP}>0$ and $\bar p_r\le2$, where $P=2^{-j}$. They are legal at both reference points. Positions of price above two account for $O(K_0)$ length: every option requesting such a rank was omitted, and the total omitted price is at most $3K_0$. The length lost to positions with $\phi_{rP}=0$ is $O(hL2^{-100L})$. Hence the weight on $Y$ before omissions exceeds $\delta/2$ in expectation, with equal contributions from all agents.

Fix a possible retained origin $x$ in $A\setminus A'$ on a line of larger index. Consider the agents valuing $x$ in density strictly above every position in $Y$. Every first-copy request they make in $Y$ can leave $A'$ via the list of $x$ at $u'$, since $x$ is an eligible missed destination. Thus the expected weight in these retained first-copy requests under the final distribution is $O(H_0)$. Indeed, apply the lottery comparison to the weight of these requests using the destinations at $u'$; there it is bounded by capacity leaving $A'$. Restoring the other half of the requests and the $O(K_0)$ omitted weight shows that the fraction of such agents is $O(H_0/\delta)$. By the individual density bound, their contributions, for the respective $x$, have total expectation $O(H_0|U|/\delta)$ on any $U$ in \eqref{eq:comparison}.

Every other contribution to $U$ has a witness in $Y$ of at least its density outside $A$. For each assignment count the weight of all such requests in $A\setminus A'$ on the finer lists, without restricting to $U$. By \eqref{eq:mixed} at $u$ the positive part of this weight minus $C2^{-j/4}$ is bounded by $\rho_0^{-1}c_i(A)$ in the second copy. This is a joint bound for all contributing positions of an option. The positive part itself is bounded by two. Apply the lottery comparison to it with the fixed reference destinations, restricting to assignments whose origins are legal there (all assignments in either support are). Using the half probability of the second copy and the fact that assignment precedes copying, its total expectation at the final point is $O(\rho_0^{-1}H_0)+o(1)$. Adding the previous contributions proves \eqref{eq:comparison}, since $\rho_0^{-1}=L^{o(1)}$.

We now apply \Cref{lem:prefix} together with all the requirements on the other two ranges. For a nonempty cut with expected outgoing capacity at most $H_0$, the term $C'L^{19/20}$ in \eqref{eq:prefix-bound} is paid for by the baseline on any line it meets. The other terms are paid for by the charges just analyzed. Each such line has at least $(31/32)(b+x_k)$ reserve weight in the cut. Thus for sufficiently large $F$, even undoing the scaling, $|\Delta(A)|\le B(A)/4$. The empty cut has discrepancy zero.

\paragraph{Cuts with many exchanges.}
We include additional ordered lists in the same rounding to handle the other cuts. For each copy and each ordered pair of source and destination lists, bisect the source ranks in a binary tree, padding to a power of two. In each node list all offers recorded there with a destination on the indicated list, in order of last eligible destination. For the second copy record only the shared capacity $\rho_0v_x$ of the group. Divide weights by an $O(JL)$ bound on the total per option, valid since each offer contributes at most once per destination and ancestor. For fixed source and destination, the capacity leaving any cut through this pair is a sum of $O(L)$ suffixes of such lists. Thus by \Cref{lem:round} its discrepancy is $O(JL^3)$ after undoing the scaling.

If the expected capacity of the cut exceeds $H_0$, for one copy and one pair of lists the expected outgoing capacity exceeds $H_0/(2J^2)$. For this pair alone the selected capacity therefore exceeds any fixed multiple of $JL$ for sufficiently large $n$. No shared capacity is counted twice within the pair. By also tracking each of the first lists in rank order in \Cref{lem:round}, we have $|\Delta(A)|=O(JL)$ even for these cuts. This proves \eqref{eq:flow} on the first lists too. All requirements are fixed before choosing the options; the two additional families have bounded weight per option after rescaling and polynomially many positions.

\subsubsection{From requests to an allocation}\label{sec:flow}

We first implement fractional exchanges on the last two ranges. At each legal position $r$ of list $P$ give the position an edge from a common source of capacity equal to the selected weight requested there. Give it an edge to a common sink of capacity $P\phi_{rP}(a_r+1)/2$, its expected retained weight plus half its omitted weight. At every such position add one quarter of its reserve to the sink capacity. Add infinite-capacity edges to the immediate predecessor on the same list. For each selected request or group offering exchanges, create a new vertex reached from the recorded position by an edge of the offered capacity, with infinite-capacity edges from this vertex to all its possible destinations.

The positions on the source side of any finite cut form a prefix on each list. For fixed prefixes $A$, minimizing over the sides of the new vertices charges exactly $c(A)$ for the exchanges. Subtracting the total capacity out of the source from the minimum cut capacity for these prefixes gives the right side of \eqref{eq:flow} minus its left side. By max-flow min-cut there is a flow saturating all source edges. Subtract the exchange flows at their recorded origins and add them at their destinations. By flow conservation the adjusted request weight on any prefix is at most its total sink capacity, since predecessor edges can only enter the prefix.

\paragraph{Integral exchanges.}
For each of the two copies, handle all offers of the same capacity $p$ in the range together. Divide their flows by $p$. An offer has one origin and may send a total of at most one unit to its possible destinations. We round these totals, as well as every origin and destination prefix total, to their floors or ceilings, using a circulation as in two-way rounding \citep{Knu95}.

Use separate copies of the lists for origins and destinations. Send flow from a common start into the last position of each origin list and along its chain from last to first, diverting the specified amounts through the individual offers to their destinations. Send flow along the destination chains from first to last and out to a common end, then back to the start. The flow entering an origin position on its chain is the outgoing total of its prefix; the flow leaving a destination position on its chain is the corresponding incoming prefix total. Give every edge lower and upper bounds equal to the floor and ceiling of its flow. Integrality of circulations with integer bounds gives the desired choices. In particular each offer that is used goes to a single eligible destination.

Restoring weights, each prefix error in either direction is at most $p$. In the first copy a list of weight $P$ has outgoing error at most $P$ and incoming error at most $\sum_{P<Q\le s}Q$ over larger dyadic weights. In the second copy the error in either direction is at most $s$. Their sum is at most $4s$, covered by another quarter of the reserve, since every nonempty legal prefix has reserve at least $32s$. Perform the chosen exchanges. The groups are disjoint, and removing their actual requests instead of charging the entire weight at the last rank only helps each source prefix. No agent loses value.

On the first lists take the same supplies, namely the base sink capacities plus a quarter of the reserves. By \eqref{eq:flow}, \Cref{lem:mixed} applies with these supplies. Its additional cost of $O(T(1+D))$ per list is covered by another quarter of the reserve, since the first legal position has at least $(31/32)b$ reserve weight whenever the list is nonempty.

\paragraph{Supplying the requests.}
Convert each list's prefix bound to counts by dividing by $P$. Since $\sum_P\phi_{rP}=1$, discarding unavailable positions only decreases the sum of the base capacities in counts. Moving reserves later or discarding them cannot increase their sum through any rank. Thus the total number of requests through $t$ is at most
\[
 \frac12\sum_{r\le t}(a_r+1)+\frac12\sum_{r\le t}\bar y_r\le t
\]
by \eqref{eq:prefix-price}. Processing the requests in order supplies each with a distinct slot no later than requested.

If a tail was set aside, the selected options have total resource demand at most one. Free at least $n$ of the first $n^2$ positions if necessary by omitting one more agent: if fewer than $n$ are free, some agent uses at least $n$ of them. For an agent with resource demand $\tau_i$, request $\lceil j\tau_i\rceil-\lceil(j-1)\tau_i\rceil$ copies of tail position $j$, as in the tail completion of \citet{FG26}. The first $j$ positions contribute at least $j\tau_i$ requests for this agent, so summation by parts shows that these requests are worth at least $\tau_i$ times the total tail value, the value of her original tail requests. Together these requests use at most $j+n$ positions through $j$. Supply them using the free earlier slots and the tail, in order.

The number of omitted agents is at most $Z+O(L)=O(L)$. Choose $C_0$ large enough that $q-n$ is at least twice this bound. Supply the assigned slots by their representatives and serve the omitted agents by \Cref{lem:remaining}. Translating ranks back to actual goods and distributing any unused goods gives every agent her target. This proves the existence assertion.

\subsubsection{Computing the allocation in strongly polynomial time}\label{sec:computation}

We give a deterministic algorithm using $\operatorname{poly}(n,m)$ arithmetic operations and comparisons, independently of the bit lengths of the values of the goods. For rational inputs all intermediate numbers have bit length polynomial in the input size. The distinction we use is that, apart from sums, ratios and comparisons involving valuations, the numbers in the algorithm have bit lengths bounded by $\operatorname{poly}(n,m)$ alone. Thus we can even use algorithms polynomial in the binary encoding length for the optimization problems below.

\paragraph{Finding the lotteries.}
Write $p=q+1$ for the desired denominator in this paragraph only. If $m<p$, all shares are zero. An agent with fewer than $p$ positive goods also has zero share. For the others we will produce lotteries over bundles worth at least $\MMS_i(p)$, with each marginal exactly $1/q$. The target we use is the minimum value in the lottery. In particular we do not need to decide if an agent can divide the goods into $p$ bundles meeting a specified value.

Fix one agent. Start each good with weight one and let $\gamma=1/(10p)$. In each iteration normalize the weights to costs summing to one. Round costs up in units of $\gamma/(mp)$ and find a maximum-value set of rounded cost at most $\lfloor(1+\gamma)m/\gamma\rfloor$ units. This is the usual $0$--$1$ knapsack dynamic program, with polynomially many states and only additions and comparisons on values. Some part of an optimal $p$-partition costs at most $1/p$ before rounding, hence fits after rounding. Thus the set found has value at least $\MMS_i(p)$ and original cost at most $(1+\gamma)/p$. Multiply the weights of the chosen goods by $1+\gamma$. This is the multiplicative weights method \citep{AHK12} with a knapsack oracle; \citet{EG26} combine the same ingredients to construct lotteries of this kind.

Take the uniform lottery over $T=100p^3\lceil\log(2m)\rceil$ iterations. Total weight increases by a factor at most $1+\gamma(1+\gamma)/p$ each time. Comparing any good's final weight to the total shows that its frequency is at most
\[
 \frac{\ln m/T+\gamma(1+\gamma)/p}{\ln(1+\gamma)}
 \le\frac{1+2\gamma}{p(1-\gamma/2)}\le\frac1{p-1},
\]
since $\ln m/T\le\gamma^2/p$ and $(5p/2-2)\gamma\le1$. Raise each marginal $f$ to $1/q$ by adding the good conditional on absence with probability $(1/q-f)/(1-f)$. This includes any dummy goods needed for the slots. Couple these additions by one uniform number for each outcome, and similarly implement the overlap choices in \Cref{sec:slots}. In both steps enumerate the intervals between successive breakpoints, with probabilities given by their lengths. This and all later uses of lotteries involve no sampling.

\paragraph{Keeping the size of the numbers independent of the valuations.}
The costs, probabilities and breakpoints above have polynomial bit length in $n,m$. We need only $q\le2n$ as explained below. To reduce the support in \Cref{sec:slots}, use an integer dependence on at most $h+2$ columns, obtained by elimination, with entries bounded by minors of the count matrix with a row of ones. The resource demands determine only the sign. If the current probabilities have common denominator $D_0$ and column $j$ is removed using a dependence $z$, the new probabilities admit common denominator $D_0|z_j|$. The bit length increases by at most a polynomial per deletion. Consequently the $w_c$ and all the count data have bit lengths bounded in terms of $n,m$ alone. The resource demands do not occur in any price computation.

\paragraph{Computing the prices.}
A tournament distribution is the solution of a rational linear program of polynomial size; the density comparisons determine only the wins and losses. Use a basic solution with polynomial bit length. All reserve weights have polynomial bit length independent of the current prices, which enter the rule only through the indices $r_k(p)$. In \Cref{lem:prices} the Euclidean projection is a rational convex quadratic program: introduce variables for the positive parts in $D(p)$ and use their weighted sum constraint. We can compute the projection exactly in polynomial time \citep{KTK80}. To bound the bit lengths over successive projections, note that the projection is orthogonal projection onto the affine hull of the smallest face containing the answer. In the original price space the inequalities for $D(p)\le K_0$ are obtained by summing $w_c(p(c)-1)$ over arbitrary subsets of options. Thus every face is described by equations of uniformly polynomial bit length, even though we never list all the inequalities. The affine projection has a rational matrix and translation of polynomial bit length by elimination on independent equations. A common denominator therefore gains at most polynomially many bits per iteration; prices are bounded by $n+K_0$. There are polynomially many iterations. The omission problem itself is a polynomial-size rational linear program.

The simplex of \Cref{sec:grid} has at most $(M+1)^J$ integer points. There are $O(L^7)$ choices per coordinate in the second grid, by its multiplicative spacing. Thus the number of products and corners considered is at most $\exp(O(J^2\log L))=n^{O(1)}$. Their coordinates are rational with polynomial bit lengths. For each product the test for a convex combination is a rational linear feasibility problem. All assignment probabilities, including the powers defining $\psi$, require polynomially many operations on numbers of polynomial bit length in $n,m$. Fractional powers used for integer parameters can be rounded by integer comparisons. For the endpoint after $J$ the exponent $J/4$ is integral whenever the endpoint is needed.

\paragraph{Finding cuts and orders.}
In \Cref{sec:order}, to test whether a cut contains $X$, misses $Y$ and satisfies condition~\ref{cond:coarser} on $X$, take the largest cut missing $Y$: stop just before its first position on its list and take all other lists in full. Enlarging a cut that contains $X$ only increases the weight unable to leave. The active tests are needed only for the proof, not the algorithm.

For $\mathcal F_u$ we can decide whether any cut with prescribed lower and upper bounds on each prefix belongs to the family, and find one if so. Minimize the expected outgoing capacity by a minimum cut. Use a vertex for each rank on each list, and directed edges of infinite capacity to predecessors. For each offer make a vertex with an incoming edge from its recorded position of capacity equal to the offer capacity times the option probability, and infinite edges to its destinations. Force required ranks to the source side and forbidden ones to the sink side by infinite edges, using any number greater than the sum of finite capacities for infinity. For any choice of prefixes, the best placement of the offer vertices charges precisely the expected escaping capacity, counting shared capacities only once. Compare the optimum to $10H_0$. For $\mathcal F$ try each reference family in turn, translating coordinate bounds to rank bounds in the final coordinates.

These tests suffice for the insertion order, the labels and the witnesses in \Cref{app:prefix}. For example, to test whether a cell can be full while another is outside the prefix before the first empty cell, try each cell at or before the latter as a required empty cell. There are polynomially many cells even with padding since $R^K\le2^{3L+d}$. All trees and orders are explicit; dyadic intervals containing only padding can be omitted.

\paragraph{Rounding and exchanges.}
The rounding construction in \Cref{app:round} uses only polynomially many listed intervals, vertices, equations and probability steps. The equations depend on the weights of the requests, the probabilities and the history of which coordinates have been fixed, not on the magnitudes of the valuations. The one statistic involving actual values is the resource demand. We use it only to compare options when rounding the starting probabilities and to choose between opposite signs after each step. We give the details of the numerical calculation below.

The networks in \Cref{sec:flow,app:mixed} have polynomial size. There are at most $3nh$ selected head requests, each list weight is at least $1/(256h)$, and the groups, ordered trees, blocks and matching instances have polynomial size. Tests against square roots in forming blocks can be made by squaring. Use integral flows after clearing denominators. Capacities within a round can use a common denominator, with only polynomially many additional bits for scalings in the next round. The final ceilings of multiples of a resource demand can be found by comparisons with integers from zero through the number of tail slots, since each selected demand is at most one. Valuations enter only through arithmetic on sums of goods' values, ratios of such sums, comparisons of densities and the resource statistic. Even for these operations, clearing the denominators of the input values for each agent gives a polynomial bound in the original input length on the bit lengths of all intermediates.

\paragraph{Computing a direction.}
We give the numerical details for \Cref{lem:sign}, using the notation of its proof in \Cref{app:sign}. At each move that proof needs approximate gradients and a direction of negative second derivative of the potential $\Psi$, subject to exact linear equations. We explain why this can be done with rational arithmetic. First we justify the variation bound used to take a move. We keep the live set and the rows fixed even when evaluating $\Psi$ outside the cube, using the same quadratic update formulas.

On the ball of radius $2\delta$ around zero in the move variables, each exponent has first and second derivatives along any unit direction bounded by $Q^3$: the ordinary vectors have norm at most one, $|z_i|\le1$, $C_{ri}\le1$, and $\alpha_r\le\sqrt Q$. Thus each exponent changes by less than $1/2$. Its exponential is at most one at the center. By the product rule, using $\|p_r\|^2\le N$, the first three directional derivatives of $M_*$ in operator norm and of $E$ in absolute value are bounded by $Q^{14}$, and $\Lambda\le2$ on the ball. For a locally smooth unit top eigenvector $v$, the gap of at least $\eta$ proved in \Cref{app:sign} gives
\[
 \begin{aligned}
 |\Lambda'|&\le Q^{14}, & \|v'\|&\le Q^{14}/\eta,\\
 |\Lambda''|&\le Q^{14}(1+2\|v'\|), & \|v''\|&\le\|v'\|^2+Q^{14}(1+4\|v'\|)/\eta.
 \end{aligned}
\]
Indeed differentiate $M_*v=\Lambda v$ twice, project onto $v^\perp$ and use $v^{\mathsf T}v''=-\|v'\|^2$. Differentiating $\Lambda'=v^{\mathsf T}M_*'v$ twice gives $|\Lambda'''|\le Q^{14}(1+4\|v'\|+2\|v''\|+2\|v'\|^2)$. Since $1/\eta=16N\le16Q$, the second derivative of $\Psi$ along each such line is Lipschitz with constant at most $Q^{70}$, including at $\Lambda=1$ since the second derivative of $(x-1)_+^3$ is $6(x-1)_+$.

Evaluate $\Psi$ to additive error $Q^{-1000}$ and take central first and second differences with spacing $\gamma=Q^{-300}$. For each mixed second derivative take half the difference between the second derivative along $e_i+e_j$ and the sum of those along the two coordinate directions. Taylor's formula and the preceding bound give entrywise errors at most $100Q^{70}\gamma+100Q^{-1000}/\gamma^2$. Even after rounding to multiples of $Q^{-200}$ this gives Euclidean gradient error at most $\varepsilon$ and operator Hessian error at most $\eta/8$, since there are at most $Q$ coordinates. The comparisons of $Y_{r,\pm}$ with $-1$ are exact rational comparisons; round their gradients to the same grid.

To evaluate $\Psi$, approximate every exponential to error $Q^{-1100}$. The absolute arguments are polynomially bounded, since the initial offsets and each increment are polynomially bounded and the number of moves is polynomial. Taylor expansion at zero takes polynomially many terms by the remainder bound $e^{|x|}|x|^{k+1}/(k+1)!$ and $(k+1)!\ge((k+1)/e)^{k+1}$. The operator error of the resulting rational matrix is at most $2Q^2 Q^{-1100}$, so its largest eigenvalue has at most the same error by the variational characterization. Bisect $[-4,4]$ to accuracy $Q^{-1050}$, testing positive semidefiniteness of the trial scalar times the identity minus this matrix. Since the cubic term has bounded derivative there, the total error in $\Psi$ is below $Q^{-1000}$.

For both this test and the negative direction on a rational basis of the search space, use symmetric elimination. A negative diagonal supplies a negative direction. A positive pivot permits taking a Schur complement and lifting a negative direction by completing the square. With all diagonal entries zero, a nonzero off-diagonal entry gives a negative direction on two coordinates; otherwise the matrix is zero. The basis, Schur complements and lifted direction have polynomial bit lengths by the minor bounds for linear systems after clearing denominators. In particular, the direction $h=H/G$ with integer entries in $H$ and common denominator $G$ has a bit bound independent of the current denominator of $z$: the exact rows have this property, and all approximations defining the search space and quadratic form are on the fixed grid. Scaling by a power of two uses squared norm comparisons. If $z$ has common denominator $D$, a full move needs at most denominator $DG/\delta$. For a move stopped at coordinate $i$, the increment in coordinate $j$ equals $(\pm1-z_i)H_j/H_i$, so denominator $D|H_i|$ suffices. Thus bit lengths grow additively by a polynomial per move. Accumulated quantities are sums of polynomially many products of these rationals and the row data. We reevaluate the potential from this exact state at each move, so errors in numerical evaluations never accumulate in the state.

\paragraph{Choosing the denominator.}
Fix the absolute constants in the order used above: the rounding thresholds, then $W$, then $F$, and finally a sufficiently large $C_0$. The polynomial bounds on the support and row counts in terms of $n$ have exponents independent of fixed $W,F$ for sufficiently large $n$. To avoid needing the value of $C_0$ to choose the denominator, try $q=n,\ldots,2n$ in order. Use the original number of agents here. Check each proposed allocation directly against the computed targets for that trial and take the first success. In a trial where a required feasibility test or construction fails, move to the next trial. The size bounds and the bounds on the number of iterations do not require that the final supply suffice. For the bounded initial range of $n$ we may go directly to $q=2n$, where the greedy procedure always succeeds.

For sufficiently large $n$, $q=n+\lceil C_0\lceil\log(n+2)\rceil\rceil$ suffices, even after removing agents with zero target. A successful trial gives every agent at least $\MMS_i(q+1)$. By monotonicity one absolute constant $C$ in \Cref{thm:upper} covers the additional bundle, rounding of the logarithm, and the bounded initial range. This completes the proof of \Cref{thm:upper}.

\section{Indivisible chores}\label{sec:chores}

For goods we asked how many extra bundles an agent must be allowed when computing her share. For chores we ask how many fewer bundles suffice. We first prove that logarithmically many fewer bundles are again necessary. We then show that this many suffice by reserving agents who can take more chores, just as we reserved goods to serve more agents in \Cref{sec:upper}.

\subsection{Logarithmically many fewer bundles are necessary}\label{sec:chores-lower}

\begin{proof}[Proof of \Cref{thm:chores-lower}]
The first part follows from \Cref{prop:explicit-chores} in \Cref{app:explicit}. We prove the second part using the inventory and partitions of \Cref{sec:population}. If each bundle consisted of three goods, we could simply replace each value $v$ by cost $2/3-v$: the cost of a triple would be at most one exactly when its value was at least one. Our bundles may also contain small goods. We need to give them positive costs, yet still enforce the rank comparisons in \Cref{lem:loss}. We do so by charging for each small chore and reducing the cost of each population marker by the charge for the small chores it is supposed to take.

\paragraph{The costs.}
Use the parameters $k,N,R,M,L,B,q$ of \Cref{sec:population}, with $L\ge M^4$. Write $\nu_e$ for the number of small chores prescribed by a population marker $e$, namely three or $M$, and put $\nu_e=0$ for every other chore. First combine the nine integer coordinates used to distinguish triples at the start of \Cref{sec:values} into a single integer $F(e)$, using decreasing powers of 16. Set $F(e)=0$ on small chores. Each coordinate has magnitude at most two on a chore and at most six on a triple. Thus the first nonzero coordinate sum determines the sign of the sum of $F$, and a zero sum requires all nine sums to vanish. Fix an absolute bound $C_F$ on $|F(e)|$.

Put $\epsilon=1/(100(C_F+1))$ and $\delta=\epsilon/10$. Implement the goods valuations $v_i$ of \Cref{sec:values} with base value $1/3$ on large goods, zero on small goods, and first correction $\epsilon F(e)$. Scale the remaining labels in their original order of priority so that the sum of their absolute contributions over all goods is less than $\delta/(2M)$ for each type. This is possible by finiteness. Define
\[
 c_i(e)=\tfrac23\mathbf 1_{\{e\text{ is large}\}}-v_i(e)
       +\frac{\delta}{M}\left(\mathbf 1_{\{e\text{ is small}\}}-\nu_e\right).
\]
Every large chore costs more than $1/4$, and every small chore costs at least $\delta/(2M)$. Each intended bundle has three large chores, the last correction sums to zero on it, and its goods value is at least one. Hence each type can partition the inventory into $q$ bundles of cost at most one.

\paragraph{Which bundles can occur?}
Suppose $q+c$ agents divide the entire inventory, each incurring cost at most one, where $1\le c\le k$. No bundle contains more than three large chores. Since there are $3q$ large chores, at most $3c$ bundles contain fewer than three. Discard them. We lose $O(c)$ large chores and $O(cM)$ small ones, since a bundle contains at most $2M/\delta$ small chores.

For any remaining bundle $S$ let $s(S)$ count its small chores, and write $\nu(S)=\sum_{e\in S}\nu_e$ and $F(S)=\sum_{e\in S}F(e)$. Its cost to its recipient $i$ is $2-v_i(S)+\delta(s(S)-\nu(S))/M$. If $F(S)<0$, the first correction increases cost above one by at least $\epsilon$, whereas the last correction saves at most $3\delta$ and all later valuation labels save less than $\delta/(2M)$. Thus $F(S)\ge0$. The sum of $F$ over the inventory is zero, and only $O(c)$ large chores are missing. Consequently only $O(c)$ bundles have $F(S)>0$. Discarding them still leaves just $O(c)$ large and $O(cM)$ small chores missing.

When $F(S)=0$, we must have $s(S)\le \nu(S)$, since even one extra small chore would cost more than the remaining labels could offset. Thus no small chore accompanies a nonpopulation triple. The total shortfall $\sum_S(\nu(S)-s(S))$ is $O(cM)$: the original prescriptions sum to the total number of small chores, of which only $O(cM)$ are missing. On every bundle with equality we have $v_i(S)\ge1$.

It matters when we discard population triples that have too few small chores. There may be $O(cM)$ of them, too many to discard before the doubling stages. But their large companions are already forced by the nine coordinates, so their sums in the doubling, rank agreement, order agreement and first exponential comparison are all zero, regardless of their small chores. Retain them through these tests. The argument in \Cref{sec:values} now applies through the first exponential comparison: $R+O(c)$ initial triples remain, the missing $U$ weight is $O(c)$, only $O(c)$ population markers are missing, and the required comparisons on the $V$ ranks hold.

Now discard the triples with too few small chores. There are $O(cM)$ missing population markers. If $D$ are missing before we check one category, at most $MD$ small chores of that category are available beyond the prescriptions of the remaining markers. Each remaining population bundle has nonnegative excess in the category being tested, since its goods value is at least one and all earlier label sums vanish. Discarding the positive excesses thus increases the missing count to at most $(M+1)D$. We need only \emph{two} category tests: the third count is then forced by $s(S)=\nu(S)$. Thus $O(cM^3)$ markers are missing and at most $O(cM^4)=O(cML)$ small chores lie outside the remaining population bundles. No $U$ chore was lost in these two tests. The last exponential comparison of \Cref{sec:values} applies to the remaining population bundles and to row 4, which contains no small chores. This gives all the conclusions of \Cref{lem:loss} for the remaining bundles.

\paragraph{Counting recipients.}
For sufficiently large $n$ take $k=\lfloor(\log_3 n)/12\rfloor$ and $c=\lfloor\alpha\log n\rfloor$, where $\alpha>0$ is sufficiently small. As in the proof of \Cref{thm:lower}, choose $N^2\le M<4N^2$ and $L\ge M^4$ so that $q\le n-c<q+B$. The same doubling of $L$ and unit increments of $M$ work with target $n-c$, since the starting value of $q$ is $O(n^{11/12})=o(n-c)$.

Divide the $n$ agents as evenly as possible among the $N$ types. Add $n-c-q$ chores of cost one to everyone. Each type's partition extends by singletons, so $C_i(n-c)\le1$ for every $i$. Since all original costs are positive, each added chore must be alone in any allocation meeting these bounds. This leaves $q+c$ agents covering the original inventory.

Each prefix of $j$ types in any order accounts for at most $nj/N+N\le qj/N+N+B+c$ of these agents. By the small-chore count in \Cref{sec:counting}, the number of $T_a$ chores in this prefix available for row 4 is at most
\[
 Bj-\frac{MBj-(qj/N+N+B+c)-O(cML)}{M}\le Bj/N+O(cL).
\]
In particular the additional $c$ in the population bound costs only $c/M$ here. Comparing the $U$ and $V$ weights in this prefix as in \Cref{sec:counting} bounds the number of remaining initial triples received by these types by $Rj/N+O(c)$. Since the total is $R+O(c)$, \Cref{lem:three} gives $k=O(c)$ with an absolute implied constant. This contradicts our choice of $k$ and $c$ for sufficiently small $\alpha$.
\end{proof}

\subsection{Logarithmically many fewer bundles suffice}\label{sec:chores-upper}

We prove the existence assertion of \Cref{thm:chores-upper}. Let $L=\lceil\log(n+2)\rceil$, $r=C_0L$ and $q=n-2-2r$, for a sufficiently large absolute integer $C_0$. For now take $n$ sufficiently large that $q\ge n/2$. Suppose each agent has a lottery over bundles of cost at most her target, with every chore appearing with probability $1/q$; such lotteries characterize the AnyPrice share for chores \citep{BEF24}. We will meet all targets in a single allocation. Taking the uniform lottery on a partition attaining $C_i(q)$ gives the desired existence result.

The roles of the bundles and the items are reversed from \Cref{sec:upper}. A chore in a selected bundle gives its recipient a \emph{place} where she could take this chore or a cheaper one. We need enough places to cover all chores, and we may leave places unused. In particular, an agent held in reserve can supply many places for chores she finds inexpensive. We first specify who can serve in this role on each list, then determine how much reserve the rounding requires.

\subsubsection{Places and reserve agents}\label{sec:chores-places}

If some agent has zero total cost, give her everything. Otherwise normalize each agent's costs by the maximum cost of a bundle in her lottery. This number is positive by the marginals. Each chore now costs at most one and the total cost is at most $q$ by taking expectations. Order the chores for each agent separately from most to least costly, breaking ties arbitrarily. As in the reduction of \citet{HL21} to identically ordered instances, it suffices to allocate ranks: process the assigned ranks from last to first, giving the recipient of rank $j$ her cheapest remaining chore. Since $j$ chores remain, her cost is at most that of her rank $j$. Below $c_i(j)$ denotes the normalized cost of rank $j$.

Call the first $h=\min\{m,n^2\}$ ranks the head and the rest the tail. Set aside one agent for the tail. For each head rank $j$, let $p_j$ be the $r$-th smallest cost of rank $j$ among the other $n-1$ agents. These numbers are nonincreasing in $j$. Put $a=\lceil2\log n\rceil$. At the first head rank with $p_j\le2^{-a}$, choose one agent other than the tail agent with cost at most $2^{-a}$ there. Give her this and all later head ranks, at total cost at most $n^2 2^{-a}\le1$. If there is no such rank, set aside an arbitrary second agent without giving her any chores.

For each unassigned head rank $j$, round $p_j$ up to the nearest power of two $P=2^{-k}$, where $0\le k<a$. Make one list per weight $P$, ordered from \emph{least} to \emph{most} costly, that is, by decreasing rank. On each nonempty list at least $r-1$ of the remaining $n-2$ agents can take any chore on the list at cost at most $P$: consider the $r$ agents witnessing the bound at its most costly position, at most one of whom we have since set aside. Fix $r-1$ such agents for each list. The same agent may qualify on several lists.

\paragraph{Which places to keep.}
For a bundle in agent $i$'s lottery define $\tau_i$ to be its cost in the tail divided by her total tail cost, using $1/q$ if the latter is zero. Its expectation is $1/q$. Reduce the lottery to at most $h+1$ bundles by preserving all head marginals and not decreasing the expectation of $\tau_i$. As in \Cref{sec:slots}, while there are more bundles, use a linear dependence among their head incidence vectors augmented by a final one, moving in the favorable direction until a probability vanishes.

Turn each bundle into an option by making one place at each of its unassigned head ranks $j$ except when $c_i(j)<P/2$ on the corresponding list $P$. Fewer than $r$ agents lose a place in this way at any given rank since $p_j>P/2$. Each place on list $P$ has weight $P$, so the total weight of an option is at most twice the cost of the bundle, hence at most two. Keep \emph{all} positions as legal exchange destinations. Density now means $-c_i(j)/P$. It is nonincreasing along a list, and replacing places by others of the same total weight and weakly higher density cannot increase cost. At each retained place the density is at most $-1/2$. Thus if an agent strictly prefers a retained place to some other position in density, the latter position was also retained whenever it occurred in her lottery. This fact will let us compare cuts.

\paragraph{Choosing the reserve agents.}
Use the three ranges of \Cref{sec:prices} on the $a$ lists, beginning with the first $J=\min\{a,8\lceil\log\lceil\log L\rceil\rceil+32\}$ lists and splitting the others at index $\lfloor2^{J/4}\rfloor$. As there, split each option into two equiprobable copies for the first range and independently into two copies for the other two ranges together. We call the resulting lotteries the \emph{original lotteries} in this proof.

We will determine a reserve weight $b_P$ for each nonempty list from the original lotteries alone, with $\sum_P b_P=O(L)$. The implied constant is independent of $C_0$, so take $C_0$ large enough that the sum is at most $(r-1)/2$. For each list $P$, give each of its $r-1$ designated agents a new option of probability $b_P/(r-1)$: she serves only this list, supplying $1/P$ places at its last position and setting $\tau_i=0$. Such an agent can afford these places since all positions cost her at most $P$. Multiply the probabilities of agent $i$'s original options by the remaining probability $f_i$. Thus $f_i\ge1/2$ and $\sum_i(1-f_i)=\sum_P b_P$. An agent can be selected for at most one list.

Call the places from the original options ordinary places. The expected number of ordinary places at each rank in the lists is now between one and two, since
\[
 \frac{n-2-(r-1)-\sum_P b_P}{q}\ge1,\qquad \frac{n-2}{q}\le2.
\]
Also $\sum_i\E\tau_i\ge\sum_i f_i/q\ge1$. We apply \Cref{lem:round} once to the modified lotteries, with all requirements below imposed simultaneously. Use its additional statistic for $-\sum_i\tau_i$, so $\sum_i\tau_i\ge1$ after selection. Give each list an isolated leaf with unit weight on each option reserving an agent for that list, and zero otherwise. Thus the selected number of reserve agents on list $P$ is $b_P+O(1)$. The remaining requirements concern only ordinary places and their offers; we rescale families by absolute constants as in \Cref{sec:round}. All discrepancies below are relative to the modified lotteries.

\paragraph{What a cut must certify.}
In a range let $A$ consist of a prefix of each list, let $B$ be the union of the complementary suffixes and let $S$ be the set of lists meeting $B$. With the orders just defined, expensive chores need places in the same or a more expensive position. Thus we must control a \emph{shortage in $B$}, rather than an excess in $A$. Write $\Delta(B)$ for the discrepancy in ordinary weight there. As in \Cref{def:cuts}, let $c(A)$ be the selected capacity of offers recorded in $A$ that can move to $B$, counting each offer only once. We will ensure
\begin{equation}\label{eq:chores-cut}
 -\Delta(B)\le c(A)+\tfrac14\sum_{P\in S} b_P.
\end{equation}
The expected ordinary weight already covers the required weight at each rank. Thus the exchanges and a quarter of the planned reserves suffice to cover any shortage in $B$ fractionally. We use the remaining reserves to implement the exchanges with whole chores.

\subsubsection{The last two ranges}\label{sec:chores-later}

Work in either of these ranges and let $s$ be its largest weight. Use the offers of \Cref{sec:switches} with each ordinary place treated as a request. In the first copy, each place can move to finer lists. In the second, each complete group of weight $s$ on one list can move to coarser lists. As before, record a group at its last position, use the last destination of density at least the highest in the group, and share its capacity among destinations.

\paragraph{Comparing pieces.}
For an interval $I$ of list $P=2^{-k}$ use $m(I)=P|I|$ and $M(I)=2^{8k}m(I)$. Keep $W,R,t_j,K,\lambda_j(I)$ and the two conditions of \Cref{sec:switches,sec:reserves}, with the omission term set to zero. Use the \emph{original} lotteries for both conditions and for $\mu(I)$, the sum over agents of the expected weight in $I$ in excess of $2s$ per option. Use the same marking rule. Cut each list into pieces as in \Cref{sec:order}. A full piece now has $\mu(I)\in[W,W+2]$, since the expected weight of a single position is at most two. We still have $M(I)\ge W$ since $\mu(I)\le2m(I)$ and $k\ge1$. Also $2^k\le 2n^2$ and $\sum_I m(I)\le n^2$ for disjoint pieces, so the same $K=O(L)$ suffices.

We check the comparison in \Cref{lem:cross}, because the deletions make the agents' contributions unequal. Suppose $X$ on a finer list and $Y$ on a coarser list are included in opposite cuts and entirely missed by the other cut, and $X$ satisfies condition~\ref{cond:coarser} for its cut. Let $D$ consist of agents contributing unmarked weight in a complete group in $X$ unable to leave via the list of $Y$. If $d$ is the difference of indices, then $|D|m(X)/q\ge\epsilon W/d^2$, since an agent contributes at most $m(X)/q$. For each such agent a place in that group has strictly greater density than every position in $Y$. Consequently every position in $Y$ was retained for her, and all her first-copy places there can leave the opposite cut via the list of $X$. Their total expected weight is at least
\[
 \frac{|D|m(Y)}{2q}\ge\frac{\epsilon W m(Y)}{2d^2m(X)}
 \ge\frac{\epsilon W2^{8d}}{2d^2\sqrt R}\frac{M(Y)}{t_j}
 >\beta W2^{4d}\frac{M(Y)}{t_j}.
\]
This is the required failure of condition~\ref{cond:finer} for $Y$.

\paragraph{Ordering the entries and reserving agents.}
Use the pieces, stages and grouping rule of \Cref{sec:order}. As there, compare two entries by drawing a piece from each proportionally to $\lambda_j$, using the comparison just verified and breaking ties arbitrarily. Call this the original tournament. To obtain $O_j$, apply \Cref{lem:tournament} with \emph{all edges reversed}, keeping the inherited order of old entries, since the prefixes of $O_j$ should now describe pieces that are \emph{not} wholly in $A$. Group the entries into consecutive groups of $R$ starting at the beginning, with the final remainder set aside as before.

At each nonempty stage choose a distribution on entries so that every fixed entry beats a draw in the original tournament with probability at least $1/2$, counting a tie with itself as half. This is the minimax distribution for the reversed tournament. Draw a constituent piece of the sampled entry proportionally to $\lambda_j$, and let $\pi_j(P)$ be the probability of drawing from list $P$. Use zero masses at empty stages. For each nonempty list in this range put
\[
 b_P=F\left(1+\lceil L\sqrt{s}\rceil+\sum_{j=0}^{K-1}\pi_j(P)\right).
\]
Here $F$ is a sufficiently large absolute integer. The total over both ranges is $O_F(L)$ because $K=O(L)$ and the sum of $\sqrt s$ over the lists is bounded as in \Cref{sec:prices}. We will show that whenever we need to pay for a prefix of $O_j$, either many exchanges are possible or the distribution puts substantial mass on the lists meeting $B$.

\paragraph{Failures of the two conditions.}
Fix a cut $A$. Use the forest of \Cref{sec:round}, with the orders $O_{K-1},\ldots,O_0$ on successive levels. As before, each full piece has constant discrepancy as a leaf, and on any interval within a piece, including a short end, the discrepancy is $O(L\sqrt s+\log(2+W))$ by tracking the marked and unmarked weights separately. The marked weight is at most $2s$ per option and the expected unmarked weight is at most $W+2$.

For each entry $v$ use $U_v,V_v,V'_v$ as in \Cref{sec:cut-discrepancy}. Thus $U_v$ counts partial pieces and included pieces failing condition~\ref{cond:coarser}, weighted by $\lambda_j$. The maximum weight of included pieces failing condition~\ref{cond:finer} for any one destination is $V_v$, and $V'_v$ sets this quantity to zero if it is below $1/64$. Put $E_j=\sum_{v\in O_j}(U_v+V'_v)$. We claim that
\begin{equation}\label{eq:chores-failures}
 \sum_j E_j=O\big(|S|+c(A)/W\big).
\end{equation}
The conditions are evaluated before the original probabilities are multiplied by $f_i$, whereas we round after this multiplication. This requires one change in each of the estimates for $U_v$ and $V_v$ from \Cref{sec:cut-discrepancy}.

For each full piece and each coarser list take the largest nested set of unmarked second-copy weight unable to leave via that list with original expectation below $\epsilon W/d^2$, or the empty set. The union over all such lists has original expectation less than $2\epsilon W$. Track the remaining unmarked second-copy weight in that piece as a single position as in \Cref{sec:round}. Its modified expectation is between $(W/2-2\epsilon W)/2$ and $(W+2)/2$, since $f_i\ge1/2$. Hence the selected weight is at least $W/6$ for large $W$. If the piece is included and fails condition~\ref{cond:coarser}, all this weight can leave. There are at most $6c(A)/W$ such pieces, and at most one partial piece per list in $S$. Each piece has weight below $R$ at introduction and its weight decreases geometrically. This proves the required bound for the $U_v$.

For a fixed entry, destination $Q$, age $\ell$ since introduction and index difference $d$, let $H$ be the union of the included pieces of this class as in \Cref{sec:round}. Write $e_{A,Q}(H)$ for the expected first-copy weight able to leave via $Q$ in the original lotteries. Use exactly the dyadic blocks and ordered lists giving \eqref{eq:finer}. Their discrepancy estimate bounds the \emph{modified} expectation by $2c_A(H)+O((\ell+1)^4d^2)$. Thus
\[
 e_{A,Q}(H)\le4c_A(H)+O((\ell+1)^4d^2).
\]
For each failing piece $I$ we still have $\lambda_j(I)\le\sqrt R\,R^{-\ell/2}e_{A,Q}(I)/(\beta W2^{4d})$. Summing over $\ell,d$ as in \Cref{sec:cut-discrepancy} gives, uniformly over $Q$,
\[
 V_v\le\frac{C_1}{W}\left(1+\sum_{\substack{I\in v\\I\subseteq A}}R^{-\ell(I)/2}c_A(I)\right),
\]
where $\ell(I)$ is the age of $I$ and $C_1$ is absolute. For $W\ge128C_1$ we may absorb the additive term whenever $V'_v>0$. Summing the geometric series for each piece proves \eqref{eq:chores-failures}.

\paragraph{When do we need a nonempty prefix?}
As in \Cref{sec:cut-discrepancy}, call an entry included if at least half its weight is on pieces wholly in $A$. Let $z_v$ be the weight disagreeing with this classification, put $D_j=\sum_{v\in O_j}z_v$, and call $v$ exceptional if $z_v+U_v+V'_v\ge w_v/8$. Outside the exceptions every included entry beats every entry not included in the original tournament, by the proof of \Cref{lem:order}. In particular a nonexceptional entry that is not included has more than $7/8$ of its weight on entirely missed pieces, because partial pieces count toward $U_v$.

Let $\mathcal T$ consist of stages having a nonexceptional entry that is not included. We claim
\begin{equation}\label{eq:chores-stages}
 \mathbf1_{\{j\in\mathcal T\}}\le64E_j+8\sum_{P\in S}\pi_j(P).
\end{equation}
Indeed, suppose $j\in\mathcal T$, witnessed by $v$, and $E_j<1/64$. Consider any entry $u$ with less than a quarter of its weight on lists in $S$. Then more than $3/4$ of its weight is wholly in $A$, and $U_u+V_u<1/32$. Against any entirely missed piece, the fraction of $u$ that wins is greater than $3/4-1/32$: an included piece can lose only by failing the coarser condition or the finer condition for the missed piece's list, and $w_u\ge1$. Hence $u$ beats $v$ in the original tournament since $(3/4-1/32)(7/8)>1/2$. It follows that every entry beaten by $v$, as well as $v$ itself, has at least a quarter of its weight on lists in $S$. The minimax distribution draws such an entry with probability at least $1/2$, proving \eqref{eq:chores-stages}. Importantly, this bound does not charge any part of $D_j$ for using a stage.

\paragraph{Approximating the suffixes.}
Let $P_j$ be a prefix of $O_j$ of length $p_j$ containing $g_j$ old entries. Let $H_j$ be the total weight of pieces for which membership of their entry in $P_j$ disagrees with \emph{not} being wholly in $A$. Set $H_{-1}=p_{-1}=0$. As in \Cref{lem:order}, taking the first $\lfloor p_{j-1}/R\rfloor$ old entries gives disagreement on old pieces at most $\zeta_j=H_{j-1}/R+R\mathbf1_{\{p_{j-1}>0\}}$, since at most one complete group is split. Thus $D_j\le\zeta_j$ and the symmetric difference between this old prefix and the old entries not included has weight at most $2\zeta_j$.

For $j\in\mathcal T$, apply \Cref{lem:tournament} to the reversed tournament with target the entries not included. Since the exceptions have weight at most $8(D_j+E_j)$, the resulting prefix satisfies $H_j\le D_j+40(D_j+E_j)+2R+4\zeta_j$. For $j\notin\mathcal T$, take the empty prefix. Every entry not included is then exceptional, so $H_j\le D_j+8(D_j+E_j)$. Summing gives
\[
 \sum_j H_j\le\frac{45}{R}\sum_j H_j+47R|\mathcal T|+40\sum_j E_j.
\]
Since $45<R$, \eqref{eq:chores-failures} and~\eqref{eq:chores-stages} bound $\sum_j H_j$, $\sum_j\zeta_j$ and $|\mathcal T|$ by $O(|S|+c(A)/W+\sum_j\sum_{P\in S}\pi_j(P))$.

Each incorrectly classified new entry costs at least one in $H_j$. The two old prefixes are nested, so $|g_j-\lfloor p_{j-1}/R\rfloor|\le H_j+\zeta_j$. Just as for goods, the number of changes of membership in the forest is $p_{K-1}+\sum_{j\ge1}|p_{j-1}-Rg_j|$, where $p_{K-1}<R$ and vanishes if $K-1\notin\mathcal T$. Thus the same bound applies to this number. Apply \Cref{lem:round} to the forest, correcting each error on a new entry at constant cost. To pass from full pieces not wholly in $A$ to $B$, we need further corrections only on at most one partial piece and one short end per list in $S$. Hence
\[
 |\Delta(B)|\le C_2\left((\log(2+W)+L\sqrt s)|S|+\sum_j\sum_{P\in S}\pi_j(P)+c(A)/W\right)
\]
for an absolute $C_2$ independent of $F$ and all sufficiently large $W$. Choosing $W$ sufficiently large and then $F$ sufficiently large gives \eqref{eq:chores-cut}.

\subsubsection{The first lists}\label{sec:chores-first}

Use the offers of \Cref{sec:first}: individual places can move to finer lists in the first copy, and we make the offers of \Cref{lem:mixed} in the second. Use the same $N=4n^3$, $\kappa$, $T$, $D$ and $\rho_t$ as there. In particular, $\rho_0^{-1}=L^{o(1)}$ and $J^2T(1+D)=o(L)$. These offers and the weight bound in \eqref{eq:mixed} depend only on comparisons of densities, so apply without change. We treat the integral exchanges in \Cref{sec:chores-flow}.

Let $\mathcal F$ consist of cuts $A$ with expected outgoing capacity at most $H_0=L^8$ under the original lotteries. We will apply \Cref{lem:prefix} to the \emph{complements} of these cuts. This time the family is known before we choose any reserves. In particular, we will not need the fixed point argument of \Cref{sec:grid}.

\paragraph{Comparing two cuts.}
Give each rank on list $P$ length $P$ and distribute the weight of a place uniformly over its interval. Pad each line to length $n^2$ with zero measure at the cheap end, including the padding in every cut $A$. Divide the measures by two. Each option has mass at most one, and the total expected density in the modified lotteries is at most one, with each agent contributing at most $1/(2q)$.

Take $A,A'\in\mathcal F$ such that $A'$ extends $\delta\ge1$ farther than $A$ on line $j$. Let $Y$ be the difference there and take any measurable $U\subseteq A\setminus A'$ on strictly finer lists. Fix a position $x$ in $U$. Among agents with a retained place at $x$ in some option, consider those who strictly prefer $x$ in density to every position of $Y$. They retained all positions in $Y$. Thus each contributes $\delta/(2q)$ under the original lotteries to first-copy capacity leaving $A'$ via the list of $x$. There are at most $2qH_0/\delta$ such agents for this $x$. Integrating their expected density over $U$ bounds these contributions by $O(H_0|U|/\delta)$.

Every other contributing place has a witness in $Y$ of at least its density. This witness is outside $A$ on a list of weight $2^{-j}$. By \eqref{eq:mixed} the weight of all such places in one option in excess of $C2^{-j/4}$ is at most $\rho_0^{-1}$ times the capacity leaving $A$ in its second copy. The places are the same in both copies, so the sum of the expected excesses is $O(\rho_0^{-1}H_0)$, allowing for the half probability of the second copy. Both estimates remain valid after multiplying the original probabilities by $f_i$. Together they give \eqref{eq:comparison} for a sufficiently large absolute constant.

\paragraph{Paying for the discrepancy.}
Reverse each line, so each $B$ is now a union of prefixes. If $B'$ extends farther than $B$ on a line, then $A$ extends farther than $A'$ there and $B\setminus B'=A'\setminus A$. Thus the comparison we just proved, with the cuts interchanged, is exactly the hypothesis of \Cref{lem:prefix} for these complements. This reversal is only for the rounding argument; the offers still use the original order.

Use $d=\lceil L^{9/10}\rceil$, $R=2^d$ and $K=\lceil3L/d\rceil$ as in \Cref{sec:prefix}. Form the cell orders for the family of complements. For each length $t=1,R,\ldots,R^{K-1}$ and each suffix of lines starting at index $u$, charge $\lceil Fd\,2^{-\lfloor u/64\rfloor}\rceil$ to the line of the first cell of the restricted order. On each nonempty list take $b_P$ to be its total charges plus
\[
 F\left(\lceil L^{19/20}\rceil+JT(1+D)+1\right).
\]
Ignore charges on empty lines, which no $B$ meets. The total reserve here is $O_F(L)$ since $dK=O(L)$, $JK=o(L)$ and $J^2T(1+D)=o(L)$.

For $A\in\mathcal F$ apply \Cref{lem:prefix} to $B$. Each nonzero summand in \eqref{eq:prefix-bound} requires that the prefix before the first empty cell meet a line in at least three cells. In particular $B$ meets the line of the first cell of the order, so this summand is covered by the charge to a list in $S$. If $B$ is nonempty, the first term in the bound is covered by any list in $S$. Thus for sufficiently large $F$, even undoing the factor two, \eqref{eq:chores-cut} follows. If $B$ is empty it is automatic.

For $A\notin\mathcal F$ the modified expected outgoing capacity exceeds $H_0/2$. Some ordered pair of lists and copy therefore contributes more than $H_0/(4J^2)$. Impose the additional rounding requirements for cuts with many exchanges from \Cref{sec:compare}. Bisecting the recorded origins and tracking offers in order of last destination on each resulting block gives error $O(JL^3)$ for that pair, without counting any capacity twice. Tracking each list separately in order also gives $|\Delta(B)|=O(JL)$. Thus $c(A)$ alone suffices in \eqref{eq:chores-cut} for sufficiently large $n$.

This completes the specification of the reserves and all rounding requirements. We choose $W$, then $F$, then $C_0$ sufficiently large in that order. The original lotteries, comparisons and orders determine the reserves without using the selected options, and all bounds hold for the same choice of one option per agent.

\subsubsection{Allocating all the chores}\label{sec:chores-flow}

\paragraph{Fractional exchanges.}
In the network of \Cref{sec:flow} give each position an edge from the source of capacity equal to its ordinary selected weight, adding $b_P/4$ to this capacity at the last position of each nonempty list $P$. Give each position an edge to the sink of capacity $P$, the required weight of its chore. Keep the infinite edges to predecessors and the offer vertices, each reached from its recorded position by an edge of its shared capacity, with infinite edges to its destinations.

This time we saturate the edges \emph{into the sink}. The positions on the source side of any finite cut form a union of prefixes $A$. For fixed $A$, optimizing the sides of the offer vertices adds exactly $c(A)$ to the cut capacity. The sink edges in $A$ contribute the required weight in $A$. By \eqref{eq:chores-cut}, the source capacities in $B$ together with $c(A)$ cover the required weight there, since the modified expected ordinary weight is at least the requirement at each position. Max-flow min-cut now gives the desired flow.

Subtract each exchange flow at its recorded origin and add it at its destination. By flow conservation the resulting weight, including the credited reserve, covers the requirement in every union of suffixes $B$: predecessor edges can only leave $B$ and unused source capacities can only help. As in \Cref{app:mixed}, recorded removals need not be available at that exact position. We next implement the exchanges using disjoint sets of actual places.

\paragraph{Integral exchanges on the last two ranges.}
Use the integral circulation of \Cref{sec:flow} separately by copy and capacity. In units of an offer's capacity, round the total sent by each offer and all incoming and outgoing prefix totals to their floors or ceilings. Thus a used offer goes to a single destination. The errors on a given prefix sum to at most $4s$ in weight as before. By subtracting a prefix from the whole list, the error on any suffix is at most $8s$. Removing the actual places rather than charging the group at its last position can only increase the weight remaining in a suffix. An additional $8s$ in reserve at the last position of each list therefore suffices.

\paragraph{Integral exchanges on the first lists.}
Use the rounds of \Cref{app:mixed}. At the start of each round require, for every $A$, that the weight needed in $B$ be at most the current weight there, including the reserve credited so far, plus the current capacity leaving $A$. This is the condition for the fractional exchanges above. The reserves never participate in exchanges.

Once the fractional movements have been chosen, the circulation and matching arguments in \Cref{app:mixed} use only the amounts moved, the offer capacities and the permitted destinations. In particular they do not depend on which terminal edges were saturated. Round the ordinary offers by weight and the moves to coarser lists by the same families of source subtrees and destination blocks. The Hall inequalities there assign these moves disjoint portions of the preceding blocks, and the matching converts the portions to whole places of exactly the required weight. The destination density is at least that of every removed place, so no agent's cost increases.

To check the next round's inequality, let $H'$ denote the ordinary weight after the fractional movements recorded at their specified positions, and $H''$ the ordinary weight after the actual integral exchanges. The estimate in the last step of \Cref{app:mixed} is
\[
 H''(A)-H'(A)\le O(J(1+D))+c_{\mathrm{next}}(A),
\]
where $c_{\mathrm{next}}(A)$ is the capacity leaving $A$ in the next round, or zero after the final round. Indeed, ordinary rounding, incoming movements and partially included source subtrees cost $O(1+D)$ per prefix. For a retained set of movements whose actual removals extend outside $A$, the next round has offers leaving $A$ of capacity at least 16 against at most three in rounded weight. The sets charged are disjoint, exactly as in \Cref{app:mixed}.

Both kinds of movements preserve total weight in the range. Hence $H'(B)-H''(B)=H''(A)-H'(A)$. For every nonempty $B$, adding $O(J(1+D))$ at the last position of \emph{each} nonempty list therefore restores the required inequality. The empty $B$ requires nothing. After the final round we have spent an additional $O(JT(1+D))$ per list. This accounts for the extra factor $J$ in our reserve compared with \Cref{sec:first}.

\paragraph{Filling the places.}
For sufficiently large $F$, the $b_P+O(1)$ selected reserve agents on each list cover both $b_P/4$ and the additional weight needed for integral exchanges. Use their full capacity. Dividing by $P$, we have at least as many places as chores in each suffix of list $P$. Process the chores on that list from most to least costly, using any free place at or after the current position. Such a place is always available by the suffix bound, and the assigned chore costs its recipient no more than the place it fills. Drop unused places. Each reserve agent incurs cost at most one, and each ordinary agent incurs at most the head cost of her chosen bundle.

If the tail is nonempty, each of its chores costs every agent at most $q/(n^2+1)\le1/n$ by the bound on total cost. Order the tail from most to least costly. For each ordinary agent $i$ create $\lfloor j\tau_i\rfloor-\lfloor(j-1)\tau_i\rfloor$ places at tail position $j$. The number through $j$ is at most $j\tau_i$, so summation by parts bounds her cost for all these places by $\tau_i$ times her total tail cost, exactly the tail cost of her chosen bundle. This also holds if her total tail cost is zero. Since $\sum_i\tau_i\ge1$, every prefix of length $j$ has at least $j-n$ places. Give the tail reserve agent $n$ places at the first position and match from most to least costly, using free places at or before each position. The reserve agent incurs cost at most one. This allocates every rank within the normalized cost bounds and proves the existence assertion for large $n$.

\subsection{Computing the allocation in strongly polynomial time}\label{sec:chores-algorithm}

We complete the proof of \Cref{thm:chores-upper}. As for goods, we need not find a partition attaining anyone's maximin share. To construct a lottery with each marginal $1/q$, we now aim for cost at most $C_i(p)$ where $p=q-1$. This costs one further bundle in the denominator. We may assume $m\ge1$, $p\ge1$ and all agents have positive total cost, since the empty instance and an agent of zero total cost are immediate, and for $d=1$ any allocation suffices.

\paragraph{Finding the lotteries.}
Fix an agent $i$. We reverse the multiplicative weights argument of \Cref{sec:computation}: we want each chore to appear \emph{often enough} in low-cost bundles. Start every chore with weight one. Take $\gamma=1/(10p)$ and repeat the following for $T=100p^3\lceil\log(2m)\rceil$ iterations. Normalize the current weights to sum to one and round them down in units of $\gamma/(mp)$. Find a minimum-cost set of rounded weight at least $(1-\gamma)/p$, that is, at least $(10p-1)m$ units. Use the $0$--$1$ knapsack dynamic program with weight capped at this threshold, so only polynomially many states and additions and comparisons of costs are needed. Some part of a partition attaining $C_i(p)$ has normalized weight at least $1/p$ before rounding, and rounding loses at most $\gamma/p$. Thus this part qualifies and the chosen set costs at most $C_i(p)$. Multiply the unnormalized weights of its chores by $1-\gamma$.

Each iteration multiplies the total weight by at most $1-\gamma(1-\gamma)/p$. For a chore selected with frequency $f$, its final weight $(1-\gamma)^{Tf}$ is at most the final total weight. Taking logarithms gives
\[
 f\ge\frac{\gamma(1-\gamma)/p-\ln(m)/T}{-\ln(1-\gamma)}
 \ge\frac{(1-2\gamma)(1-\gamma)}p\ge\frac1{p+1}.
\]
Here $\ln(m)/T\le\gamma^2/p$, $-\ln(1-\gamma)\le\gamma/(1-\gamma)$ and $3\gamma(p+1)\le1$. Use a uniform iteration and retain each selected chore of frequency $f$ with probability $1/(qf)$. This gives the desired marginal by deletion. A common uniform threshold for the retentions within an iteration gives polynomial support by enumerating the intervals between breakpoints. This construction uses no sampling. Take the maximum cost in the resulting lottery as the agent's target.

\paragraph{Computing the reserves and rounding.}
The initial weights, rounded units, probabilities and breakpoints have bit lengths polynomial in $n,m$ alone. For support reduction use the integer dependences and common denominator bound of \Cref{sec:computation}, now with head incidence vectors instead of counts of requests. Tail costs determine only the orientation of the dependence. Computing the $r$-th smallest costs, deletions and allowed destinations uses comparisons of normalized costs or densities. After these comparisons the piece weights, tests and orders use rational numbers whose bit lengths are independent of the precision of the input costs. For comparisons between pieces use the largest cut missing the specified piece as in \Cref{sec:computation}. Each minimax distribution on entries is given by a polynomial-size linear program with entries in $\{0,1/2,1\}$ in the payoff matrix. Use a basic solution of polynomial bit length.

On the first lists we need access to the complements of cuts in $\mathcal F$. A bound on a prefix of a reversed line translates into the opposite bound on the original prefix. Minimize original expected outgoing capacity subject to these bounds by the minimum cut procedure of \Cref{sec:computation}, comparing the answer with $H_0$. This suffices to construct the cell orders, labels and witnesses in \Cref{app:prefix}; the padded length per line is at most $2^{3L+d}$, polynomial in $n$. No price computation or search over mixtures is required.

All the lists, forests and tests for \Cref{lem:round,lem:prefix} have polynomial size. Use the deterministic rational implementation of \Cref{sec:computation}. The only statistic depending on the original costs, $-\sum_i\tau_i$, is used for comparisons and the choice between opposite signs, not in the systems defining a direction. Its coefficients have absolute value at most one. Thus the numerical bounds in that implementation apply unchanged.

\paragraph{Implementing the allocation.}
The flows, integral circulations and matchings have polynomial size: there are at most $nh$ selected ordinary places initially, each list weight has reciprocal at most $2n^2$, and the mixed exchanges use the same groups as in \Cref{app:mixed}. For the first lists, initially credit $b_P/4$ on each nonempty list. Credit the remaining selected reserve on each list in equal increments after rounds $0,\ldots,T$, the last increment being used for the final matching. For sufficiently large $F$ this covers the bound in \Cref{sec:chores-flow} without knowing its implied constant. As in \Cref{sec:computation}, after clearing denominators we may use integral flows, with polynomially many bits added to a common denominator per round. The tail floors are found by comparisons with integers from zero to $m$.

It follows that we use $\operatorname{poly}(n,m)$ arithmetic operations and comparisons, independently of the bit lengths of the costs. In particular, all linear programs and numerical rounding problems have input bit lengths bounded in terms of $n,m$ alone. The remaining operations on costs use sums, ratios of sums and comparisons of linear combinations of such ratios; clearing input denominators separately per agent bounds the bit lengths of the intermediate numbers by a polynomial in the original input length.

\paragraph{Choosing the denominator.}
Try increasing integers $r\ge2$ for which $q=n-2-2r\ge\max\{2,n/2\}$. Skip a trial if its budgets do not fit, a required construction fails, or the resulting allocation fails to meet the computed targets. One can also try all positive integers $W,F\le n$ for each $r$, since the sufficient choices are absolute constants. For large enough $n$ the trial $r=C_0L$ succeeds, and every earlier success gives at least its guarantee by monotonicity. If no trial succeeds, use $d=1$. Enlarging the absolute constant $C$ in \Cref{thm:chores-upper} covers the loss of one bundle in constructing the lotteries, the rounding of the parameters and the bounded initial range of $n$. This completes the proof.

\section{Open questions}\label{sec:open}

\begin{openquestion}[label={oq:log}]
Do $(d(n)-n)/\log n$ and $(n-d_{\mathrm{ch}}(n))/\log n$ converge? If so, what are their limits?
\end{openquestion}

Our lower bound uses three orders to impose simultaneous constraints on one group of recipients. Adding orders would give more constraints, but it would also increase the number of goods in the initial bundles, making it harder to control how many of these bundles are lost. In the upper bound, we pay separately for the discrepancies on different ranges of prices and for turning fractional exchanges into integral ones. How much of this loss is necessary?

\begin{openquestion}[label={oq:small}]
What is the smallest $n$ for which $d(n)>n+1$?
\end{openquestion}

By \Cref{thm:lower}, this number is finite, and \Cref{prop:explicit} bounds it explicitly. It is at least five, since $d(n)\le n+1$ for $n\le4$: the case of three agents follows from \citet{AS22}, and the case of four agents is due to \citet{Sch26}. Even a counterexample with substantially fewer agents would be of interest.

\bibliography{ordinal-mms}

\clearpage
\appendix

\section{Counterexamples with two agent types}\label{app:explicit}

The following propositions establish the first parts of \Cref{thm:lower,thm:chores-lower}, respectively. Their construction differs from that of the logarithmic lower bounds in \Cref{sec:lower,sec:chores-lower}.

\begin{proposition}\label{prop:explicit}
There exists an instance with $n<10^{354}$ agents, two distinct additive valuations and $3(n+1)$ indivisible goods that admits no 1-out-of-$(n+1)$ maximin share allocation.
\end{proposition}

\begin{proposition}\label{prop:explicit-chores}
There exists an instance with $n<10^{214}$ agents, two distinct additive cost functions and $3(n-1)$ indivisible chores that admits no 1-out-of-$(n-1)$ maximin share allocation.
\end{proposition}

We prove \Cref{prop:explicit,prop:explicit-chores} together. We construct $3q$ items and give each of the two types a partition into $q$ triples. The same test will determine whether a triple of the prescribed form is worth at least one as a bundle of goods or costs at most one as a bundle of chores. With $q-1$ agents receiving goods or $q+1$ agents receiving chores, we cannot insist that every bundle have this form. We bound the exceptions separately for goods and chores and then derive a common contradiction.

\subsection{The common construction}\label{app:explicit-common}

We adapt the slot tree of \citet{Rip26}. Following \citet{Dor26}, a job consists of a start $s$, a duration $p$ and a deadline $e$ with $s+p\le e$. We draw the job as the entire interval $[s,e]$. The starts and deadlines will be common to two schedules. The first schedule uses long jobs at even depths of a tree and short jobs at odd depths; the second does the reverse. Each schedule will extend to a partition witnessing the maximin share bound for one type. We add items to ensure that a mixed population must use many long jobs at \emph{every} depth, even if it reassigns starts and deadlines arbitrarily. We will find a leaf covered by one job from every depth. The schedules, however, give an upper bound on the number of jobs covering any leaf that is strictly smaller, even after accounting for the exceptions. Our combination of conserved integer labels, exponentially weighted comparisons of indices and bounds on exceptional bundles follows \citet{OpenAI26} and \citet{Dor26}.

\paragraph{The tree.}
Take a tree of even height $2u$, with all leaves at depth $2u$ and $b_r$ children per node at depth $r$ for $0\le r<2u$. We choose $u$ and the $b_r$ separately for goods and chores. There is a slot for each edge to a child, so the number of slots is $b=\sum_{i=1}^{2u}\prod_{r=0}^{i-1}b_r$. Set $q=15b$. In each instance we divide the agents as evenly as possible between types $+$ and $-$.

Each node has a window, which is a point for a leaf. Visit the internal nodes in postorder, from left to right, so each node follows all its descendants. At a node $v$ with $d$ children whose windows have widths $w_1,\ldots,w_d$, let $\ell_v$ be one plus the largest width of a window constructed so far, where leaf windows have width zero. Put $L_v=\ell_v+\sum_iw_i+2d+1$. The window of $v$ consists of $d$ slots of length $L_v$ separated by gaps of length one, from the first start to the last end. In coordinates relative to its left endpoint, slot $i$ starts at $s_i=(i-1)(L_v+1)$. Place child $i$'s window $[A_i,B_i]$ with $A_i=s_i+o_i$, $B_i=A_i+w_i$, where $o_d=\ell_v+1$ and $o_i=o_{i+1}+w_{i+1}+2$ for $i<d$. Thus $s_i+\ell_v<A_i\le B_i<s_i+L_v$. Set the root's left endpoint to zero and use the resulting absolute coordinates for all jobs.

Two properties will be important. Both durations $\ell_v,L_v$ exceed every earlier window width in postorder. Also, every interval of length at least $L_v$ contained in the window of $v$ contains a whole child window \citep{Rip26}. Indeed, its left endpoint $s$ is at most $s_d$ in local coordinates. Choose the first $i$ with $s\le A_i$. For $i=1$, $s+L_v\ge L_v>B_1$. Otherwise $s>A_{i-1}$ and $B_i-A_{i-1}=L_v-1$.

\paragraph{Two schedules.}
Make one start item per slot, and two duration items per slot, one in each of the lists $P_+,P_-$. In the schedule of sign $\sigma$, use the duration from $P_\sigma$ in each slot. At even depths use $L_v$ for $+$ and $\ell_v$ for $-$; at odd depths switch the signs. Write $p_\sigma(i)$ for entry $i$ of the corresponding list of durations in nondecreasing order. To make $b$ deadline items, sort the $b$ completion times (start plus duration) in each schedule separately and take the larger time at each position. Each schedule can meet all deadlines by matching in sorted order.

At any nonintegral point, the number of starts to its left minus the number of deadlines to its left equals the larger of the two numbers of jobs covering the point in the schedules with their \emph{original} completion times. Indeed, the number of deadlines to the left is the smaller of the two completion counts. In each schedule at most one job per depth can cover the point. A short job ends before its child window, so only the deepest covering job can be short. Thus the difference is at most $u+1$ everywhere and at most $u$ at a leaf, where no short job reaches. At an integral leaf point take the cut immediately to its right: the leaf is strictly inside all its ancestral slots and is not a start, completion time or deadline.

\paragraph{The items and their costs.}
The $b$ starts and $14b$ additional items will be called \emph{anchors}. The other $2q$ items, including the durations and deadlines, will be called \emph{companions}. We define additive costs $c_\sigma$ for both types, which we will also use to define their valuations for goods. We call a bundle with one anchor and two companions a \emph{triple} and say it passes the test for type $\sigma$ if its cost to this type is at most one. In the two partitions, each start takes a deadline and a duration. Each additional anchor has two possible pairs of lists from which to take its companions. We first specify these pairs, then the restrictions on indices within the lists.

For each $\sigma\in\{+,-\}$ create the lists of anchors and companions in the following table, with subscript $\sigma$. Each list has $b$ items except $Y_\sigma$, which has $2b$. In addition, create nine lists $a_0,\ldots,a_8$ of $b$ companions each. Write $P$ for the union of the two duration lists. In all there are $2q$ companions, including the deadlines. The entries of the table are integer labels.
\[
\begin{array}{c|rrrrrrr@{\qquad}c|rrrrrrrr}
 & Z&T&Q&S&V&U&A &&Y&R&E&D&H&K&F&O\\ \midrule
 +&376&606&455&602&310&517&481&+&188&125&251&481&333&273&122&329\\
 -&126&232&385&220&359&140&229&-&63&3&123&229&89&143&296&77
\end{array}
\]
The label of $P$ is zero, and the labels of $a_0,\ldots,a_8$ in order are $266,189,196,163,57,83,227,2,479$. These labels are not used for starts or deadlines.

A start costs $0.515$, a deadline $0.275$, any other anchor of label $j$ costs $0.58-10^{-6}j$, and any other companion of label $j$ costs $0.21+10^{-6}j$, before two further perturbations. The bound on a bundle's cost is one. The first perturbation will specify which type can receive a triple, and the second will compare indices. Only the final time comparison affects starts and deadlines.

For any additional anchor, equality of its label with the sum of its two companions' labels allows exactly the following triples. In each column suppress the common subscript $\sigma$ and write the anchor first. The heading is the \emph{sign of the triple}.
\[
\begin{array}{c@{\qquad}c}
 \sigma&-\sigma\\ \midrule
 ZYY & ZER\\
 TRD & THK\\
 QHF & VFY\\
 SKO & UOY\\
     & ADP
\end{array}
\]
There are also ten triples formed by taking consecutive pairs along the first line below and matching them, in order, to the anchors on the second line. Their signs alternate, starting with $+$.
\[
\begin{array}{l}
 E_+,a_0,a_1,a_2,a_3,a_4,a_5,a_6,a_7,a_8,E_-\\
 U_+,Q_+,Q_-,V_-,S_-,U_-,V_+,A_-,A_+,S_+
\end{array}
\]
We call these ten triples the path. The list is exhaustive by direct subtraction: for each of the fourteen anchor labels $j$, take each companion label $i\le j/2$ from the table, the nine additional labels and zero, and keep it if $j-i$ is also a companion label. This gives precisely the two displayed pairs per anchor, allowing repeated labels.

\paragraph{Enforcing the signs.}
Consider the graph on these 28 triples of list names. For every list other than $P,Y_+,Y_-$, join the two triples containing it. Each such list occurs once per sign. The graph is connected: the ten triples on the path are connected by the $a_i$ lists; each of $QHF,SKO,VFY,UOY,ADP$ is joined to the path by its anchor. The $H,D,E,Z$ lists then connect $THK,TRD,ZER,ZYY$, respectively.

For each type, assign an additive label summing to zero on all fourteen triples of its sign and to one on all fourteen of the opposite sign except for the first path triple of that opposite sign, on which the sum is $-13$. Set the labels on $P,Y_+,Y_-$, starts and deadlines to zero. To assign the other labels, use a spanning tree of the graph, setting labels on unused edges to zero. Repeatedly remove a leaf, assigning its remaining required sum to the incident tree edge and subtracting this sum at the neighbor. The last requirement is zero because the totals on the two sides agree. Thus among the fourteen patterns of each sign, only one can pass the test for the other type.

\paragraph{Enforcing the indices.}
Within each list use indices starting at one. For each type, give the triples of its own sign the following final label sums, with lowercase letters denoting indices and $p$ denoting the actual duration of the item used from $P$. In the table, $\sigma$ denotes the subscript, not necessarily the recipient's type.
\[
\begin{array}{ll@{\qquad}ll}
 ZYY & 4^{y_1}+4^{y_2}-2\cdot4^{2z} & ZER & r-z\\
 TRD & 4^{-t}+4^{-d}-2\cdot4^{-r} & THK & 4^h+4^k-2\cdot4^t\\
 QHF & h-f & VFY & y-f\\
 SKO & k-o & UOY & y-o-b\\
 && ADP & p-p_\sigma(d)
\end{array}
\]
Set the sums on the type's own path triples to zero. These prescriptions are additive: for each type every list occurs in just one of its triples except for $Y_\sigma$, whose repeated terms agree. Use zero for unspecified terms and put the constant $-b$ on $U$ in $UOY$. The final labels on a start, duration and deadline are $s,p,-e$, respectively, consistent with $ADP$.

Add the sign and index labels to the base costs, multiplied by $\epsilon$ and $\epsilon^2$, respectively. To be explicit, take $C$ to be one plus the sum of absolute values of all these labels over both types and all items and set $\epsilon=10^{-9}/C$. All labels in the first perturbation are integral and base costs are multiples of $10^{-6}$. Thus every strict comparison with one is preserved when adding the next label, every cost is positive, and a triple tied through the sign test passes the test precisely when its final sum is nonpositive.

\paragraph{The two partitions.}
For type $\sigma$ use all $b$ jobs in schedule $\sigma$ with the deadlines assigned as above. Use $b$ copies of each additional triple of sign $\sigma$. These use all remaining items: $ADP$ has subscript $-\sigma$ and takes exactly the durations in $P_{-\sigma}$, in sorted order of $d$. In $ZYY$ pair $z$ with $2z-1,2z$. In $VFY,UOY$ use $y=f,b+o$, respectively. Use equal indices in all other comparisons. Thus all $q$ triples pass the test for this type.

\paragraph{Triples in an allocation.}
In either instance, we will assume that an allocation meeting all the shares exists and show that every triple in it passes the test for its recipient. Any such triple containing a deadline must be a job: the base costs exclude a second deadline and all additional anchors, and only a companion of label zero fits with a start and a deadline. The final comparison then gives $s+p\le e$. Let $e_0$ count the deadlines outside jobs and let $a$ count the additional anchors outside triples. We next bound both counts.

\subsection{Goods}\label{app:explicit-goods}

Take $u=9$, $b_r=130000\cdot50^r$ and $n=q-1$. Direct substitution gives $10^{353}<n<2\cdot10^{353}$. Give type $\sigma$ the following additive valuation:
\[
 v_\sigma(g)=
 \begin{cases}
  1+(0.42-c_\sigma(g))/q & \text{if $g$ is an anchor},\\
  (0.29-c_\sigma(g))/q & \text{if $g$ is a companion}.
 \end{cases}
\]
All values are positive. For a triple $S$ we have $v_\sigma(S)=1+(1-c_\sigma(S))/q$, so each type's partition witnesses a 1-out-of-$q$ maximin share of at least one. This conversion of a packing instance into a covering instance follows the complement constructions of \citet{Win26} and \citet{Rip26}, adapted here by giving anchors and companions different offsets. In an allocation meeting these shares every triple must therefore pass the test for its recipient.

Each companion is worth less than $0.081/q$, so even all $2q$ companions together are worth less than one. Each anchor is worth less than $1-0.094/q$, so an anchor and one companion do not suffice either. Hence every bundle contains an anchor. As there are $q$ anchors and $q-1$ bundles, exactly one bundle has two anchors, and each of the other $q-2$ bundles has one anchor and at least two companions. After allowing two companions per such bundle, only $2q-2(q-2)=4$ companions remain. Thus $a\le 2+4=6$.

A bundle with one anchor and $2+t$ companions, where $t\ge1$, contains at most $2t$ deadlines. This is immediate for $t\ge2$. For $t=1$, an anchor together with three deadlines is worth less than one, since each deadline is worth less than $0.016/q$. The bundle with two anchors contains at most as many deadlines as it has companions. Charging all these deadlines to the four extra companions gives $e_0\le8$.

\subsection{Chores}\label{app:explicit-chores}

Take $u=7$, $b_r=83000\cdot38^r$ and $n=q+1$. Direct substitution gives $6\cdot10^{213}<n<7\cdot10^{213}$. Use the costs $c_\sigma$ directly. The two partitions witness 1-out-of-$q$ maximin shares of at most one. In an allocation meeting these shares, every triple must pass the test for its recipient. Each anchor costs more than $1/2$ and each companion more than $1/5$, so the $q$ anchors lie in separate bundles with at most two companions each. The remaining bundle contains $d_0\le4$ companions. Hence the bundles with anchors have a total of $d_0$ fewer companions than two each, giving $a\le4$.

At most $d_0$ deadlines can occur in the bundles with an anchor and fewer than two companions. If $d_0\le3$, this gives $e_0\le2d_0\le6$. If $d_0=4$, at most two of the four companions in the bundle without an anchor are deadlines, since $3\cdot0.275+0.21>1$ by more than the perturbations can offset. Thus $e_0\le6$ in either case.

\subsection{Completing the proofs}

\paragraph{Counting missing items.}
We have $b-e_0$ jobs and $14b-a$ triples with an additional anchor. These use one and two companions other than deadlines, respectively, out of $2q-b$ such companions. Thus the number of these companions outside the two collections is exactly
\[
 (2q-b)-(b-e_0)-2(14b-a)=e_0+2a.
\]
In every triple with an additional anchor the sum of the companion labels is at most the anchor label. Over the entire inventory the sum of the additional anchor labels equals the sum of all companion labels other than deadlines, as witnessed by either partition since durations have label zero. Thus the sum of the differences between anchor and companion labels in these triples is at most $481(e_0+2a)$, as all labels are nonnegative and companion labels are at most $481$.

Retain the jobs and the triples with an additional anchor for which the labels agree. Since the labels are integers, the number $s_0$ of missing additional anchors is at most $a+481(e_0+2a)$. This is at most $9626$ for goods and $6738$ for chores. Write $\mu_J$ for the number of items from list $J$ outside the retained triples. Exactly $2s_0+e_0$ companions other than deadlines are missing, by the same count as above with $s_0$ in place of $a$. Together with the missing additional anchors this gives $3s_0+e_0<30000$ missing items on these lists.

\paragraph{How often each sign occurs.}
Put $a_\sigma=\alpha_\sigma b$ equal to the number of retained $Z_\sigma Y_\sigma Y_\sigma$ triples. For each edge $J$ in the graph the counts of the two incident triples sum to $b-\mu_J$. Following a simple path from $Z_\sigma Y_\sigma Y_\sigma$, every triple of sign $-\sigma$ therefore occurs at least $b-a_\sigma-30000$ times, since the errors along the path sum in absolute value to at most the total missing. Thirteen of these fourteen triples can go only to agents of type $-\sigma$. Hence $13(b-a_\sigma-30000)\le\lceil n/2\rceil$, so $\alpha_\sigma\ge0.41$ for both signs, using $b>10^8$.

\paragraph{Which durations can be used in jobs?}
The important point is to control the use of durations in every prefix, not just their total number. Fix a subscript $\sigma$ and suppress it. For a list $J$ in the table write $X_J(i)$ for the number of its first $i$ entries used in retained triples of sign $\sigma$. Its first $i$ entries contribute between $i-X_J(i)-\mu_J$ and $i-X_J(i)$ entries to retained triples of the opposite sign. All comparisons below are on triples outside the path, so they have the prescribed recipient type.

For $0\le i\le b$, $ZER$ requires $r\le z$, whence $X_R(i)\le X_Z(i)+\mu_Z$ by taking complements. In $TRD$ we have $r\le t,d$: either smaller index would contribute at least $4\cdot4^{-r}$. Thus $X_T(i),X_D(i)\le X_R(i)$. Likewise $THK$ forces $h,k\le t$, giving $X_H(i),X_K(i)\le X_T(i)+\mu_T$. Since $QHF,SKO$ require $h\le f,k\le o$, respectively, we have
\[
 X_F(i),X_O(i)\le X_Z(i)+\mu_Z+\mu_T.
\]

Each $ZYY$ uses two indices at most $2z$, while $VFY,UOY$ require $y\le f$ and $y\le b+o$, respectively. Counting the latter two uses in the complementary sign gives
\[
 2X_Z(i)\le X_Y(2i),\qquad X_Y(i)\le X_F(i)+\mu_F,\qquad
 X_Y(b+i)\le X_F(b)+\mu_F+X_O(i)+\mu_O.
\]
Put $D_*=\max_{0\le i\le b}(X_Z(i)-\alpha_\sigma i)$. Substituting the bounds for $F,O$ at $2i$ if $2i\le b$, and at $b,2i-b$ otherwise, and using $X_Z(b)=\alpha_\sigma b$, gives $2D_*\le D_*+2\mu_Z+2\mu_T+\mu_F+\mu_O$. Taking complements on $D$, at least
\[
 (1-\alpha_\sigma)i-\delta_\sigma,\qquad
 \delta_\sigma=3\mu_Z+2\mu_T+\mu_F+\mu_O+\mu_D
\]
of its first $i$ entries occur in $ADP$. Each consumes a duration no greater than $p_\sigma(i)$ for $i>0$.

We also need the total number of these uses. Counting $Z$, then $R$, then $D$, the number of $ADP$ triples with subscript $\sigma$ is $b-a_\sigma-\mu_Z+\mu_R-\mu_D$. Together the two subscripts use $2b-\mu_P-(b-e_0)$ durations in these triples. Consequently
\[
 a_++a_--b=\mu_P-e_0+\sum_{\sigma\in\{+,-\}}(\mu_{R_\sigma}-\mu_{Z_\sigma}-\mu_{D_\sigma}).
\]

\paragraph{A long job inside every window.}
Let $E=48146$ for goods and $E=33702$ for chores. Fix a node $v$ at depth $r<2u$. Write $T$ for the total number of slots of nodes later in postorder and $\sigma$ for the sign using long jobs at $v$. The numbers of durations strictly below $L_v$ in the two lists are $i_\sigma=b-T-b_r$ and $i_{-\sigma}=b-T$. By the prefix bounds, at least $(1-\alpha_\tau)i_\tau-\delta_\tau$ such durations are consumed by $ADP$ with subscript $\tau$, for each $\tau\in\{+,-\}$. Subtract these uses from the supply of short durations. Among the $b-e_0$ jobs, the number with duration at least $L_v$ is therefore at least
\begin{align*}
 b-e_0-\sum_\tau(\alpha_\tau i_\tau+\delta_\tau)
 &= T+\alpha_\sigma b_r-e_0-(\alpha_++\alpha_--1)(b-T)-\sum_\tau\delta_\tau\\
 &\ge T+0.41b_r-E.
\end{align*}
Indeed, by the identity for $a_++a_--b$, the error is at most $e_0+\mu_P+\sum_\tau(\mu_{R_\tau}+\delta_\tau)$. Each missing additional anchor contributes at most three to the sum, and each missing companion other than a deadline contributes at most one to the sum or to $\mu_P$. Hence the error is at most $e_0+3s_0+(2s_0+e_0)=5s_0+2e_0\le E$.

At most $T$ deadlines are to the right of the window of $v$. In either original schedule a completion time there must come from a later node, and taking the larger time at each sorted position preserves this bound. It remains to bound how many of these long jobs start to the left of the window.

At a cut avoiding endpoints, the number of retained jobs covering the cut equals the number of used starts to the left minus the number of used deadlines to the left. By the two schedules this is at most $u+1+e_0\le 2u$, and at a leaf it is at most $u+e_0\le 2u-1$.

Put $U_r=\sum_{j<r}b_j$. As in \citet{Rip26}, at most $U_r$ starts belong to proper ancestors of $v$. All other earlier starts lie in the windows of at most $U_r$ subtrees, one for each child strictly to the left of the path to $v$ at some ancestor. Each such window is shorter than $L_v$. All jobs of duration at least $L_v$ starting in that window cross the cut half a unit beyond its right endpoint, since the endpoints are integers. There are at most $2u$ per window. Thus the number of jobs of duration at least $L_v$ wholly inside the window of $v$ is at least $0.41b_r-E-(2u+1)U_r$. This is positive in both cases, since $b_r=b_0+(b_1/b_0-1)U_r$ and
\[
\begin{aligned}
 0.41b_r-E-(2u+1)U_r
 &=\begin{cases}
  5154+1.09U_r & \text{for goods},\\
  328+0.17U_r & \text{for chores}.
 \end{cases}
\end{aligned}
\]

Starting at the root, choose such a job and descend to a child whose whole window it contains. Continue until reaching a leaf. These $2u$ jobs are distinct, since each has duration greater than the width of the chosen child window and all later jobs lie inside that window. All $2u$ cover the leaf, contradicting the bound of $2u-1$. This proves \Cref{prop:explicit,prop:explicit-chores}.

\section{Exchanges among the first lists}\label{app:mixed}

We prove \Cref{lem:mixed}. A request can be replaced by several requests on a finer list. The difficulty is in the opposite direction: to make one request on a coarser list, we may need to combine requests of the same agent from several finer lists. We will record an offer at one group of requests but allow the exchange to use requests from earlier groups in an order by density. This lets us implement the exchange without reducing the agent's value. However, a cut containing the recorded group need not contain the requests we remove. We will arrange that whenever this happens, there are enough offers leaving that cut in the next round. Each round uses a separate set of requests.

\subsection{The offers}

We first work with a single agent. We identify each list with its weight and use its prescribed set of legal destinations, which includes every origin on that list. When we specify a minimum density for a destination, use the last legal position on the indicated list with at least that density, and make no offer to that list if there is none.

On each list $P=2^{-k}$, form consecutive groups of requests in rank order, each of weight $2^{4+\lceil\log(k+1)\rceil}P$. Leave the last group alone if it is incomplete. Write $P_x$ and $v_x$ for the list and weight of a complete group $x$. Record $x$ at its last rank. For every $t=0,\ldots,\lceil\log(k+1)\rceil$, set aside three portions of $x$ of weight $\lambda_t v_x$ each, where $\lambda_t=2^{-t-3}$. These are disjoint sets of whole requests, since $\lambda_t v_x$ is a multiple of $P$ and $\sum_{t\ge0}3\lambda_t=3/4$. Place all first and second portions before all third portions, in the order of the requests. Let $h_x$ be the smallest density in any of the first and second portions over all rounds. Thus every request in a third portion, or in a later group on the same list, has density at most $h_x$. Order all of this agent's complete groups together by nonincreasing $h_x$, preserving their order within lists in case of ties.

In round $t=0,\ldots,T$, make offers only from groups for which we set aside portions for $t$. Give $x$ capacity $\rho_t v_x$, shared among all its destinations. The following two kinds of offers use different portions.
\begin{itemize}
\item On a list $r\le P_x$, offer to replace the third portion by $\lambda_t v_x/r$ requests at a position of density at least $h_x$. Call this an \emph{ordinary offer}. The weight of the actual exchange is $\lambda_t v_x\ge\rho_t v_x$.
\item On a coarser list $q=2^{-j}>P_x$, allow an offer only if $j\ge64\cdot 2^t$. Such an exchange adds one request of weight $q$ and removes weight $q$ from first and second portions of groups preceding $x$. We specify the destination and the groups from which we may remove requests next. There are no such offers in round $T$.
\end{itemize}

\paragraph{Offers to coarser lists.}
Fix $q=2^{-j}$ with $j\ge64$. Form one sequence of all groups with $P_x<q^2$, and a separate sequence for each list $P$ with $q^2\le P<q$, using the common order in each sequence. There are at most $j+1$ sequences. Divide each into consecutive blocks, ending a block as soon as its weight reaches $b_q=\sqrt q$. Each full block weighs between $b_q$ and $1.01b_q$, and the last block may be incomplete. Indeed, even taking one group from each finer list gives total weight at most
\begin{equation}\label{eq:mixed-group}
 \sum_{k>j} 2^{4+\lceil\log(k+1)\rceil}2^{-k}\le 32(j+3)2^{-j}<b_q/100.
\end{equation}
For $x$ outside the first block of its sequence, let $z_q(x)$ be the first group of the immediately preceding block. To offer an exchange to $q$ we require density at least $h_{z_q(x)}$. Thus the destination is the same throughout a block. An exchange will remove requests from the preceding block, which is always full.

\paragraph{Which offers to allow.}
We impose two further restrictions to make the next round possible. Mark groups for $q$ by the following rules.
\begin{enumerate}
\item Mark every group in the first block of each sequence.
\item In the sequence of groups with $P_x<q^2$, consider a group $x$ outside the first block. Let $y$ be the last group of its preceding block. Mark $x$ if for some list $r$ with $P_x<r<q^2$, the group $z_r(x)$ is undefined or occurs no later than $y$ in the common order.
\end{enumerate}
Allow the offer from $x$ to $q$ only if $x$ is unmarked for \emph{every} list $u$ with $P_x<u\le q$. In particular, if the restrictions allow $q$, they also allow any such $u$.

For one boundary after a full block in the second rule and one $r=2^{-\ell}<q^2$, at most two blocks per sequence for $r$ can contribute marked groups. Among groups following the boundary, only the remainder of a block straddling the boundary and the next block can lack a preceding block entirely after it. If no block straddles it, only the first block following it can contribute. As there are at most $2/b_q$ full blocks in the sequence of the second rule, the total weight marked for $q$ is at most
\begin{equation}\label{eq:mixed-marked}
 1.01(j+1)b_q+\frac{4.04}{b_q}\sum_{\ell>2j}(\ell+1)2^{-\ell/2}=O((j+1)2^{-j/2}).
\end{equation}

The orders, blocks, marks and density thresholds do not use the sets of legal destinations. Shrinking these sets can therefore only move an offered destination earlier on its list or eliminate it. In particular the capacity leaving any fixed cut cannot increase.

\paragraph{Why the restrictions suffice.}
Suppose $x$ is recorded in a cut $A$ and offers a move to $q$ in round $t$. Suppose also that a request in a first or second portion of a group $y$ in the preceding block is outside $A$. We claim that $x$ has an offer leaving $A$ in round $t+1$. Indeed, its list index exceeds $j\ge64\cdot2^t$, so its portions for that round exist. The outside request is a legal destination with density at least $h_y\ge h_x$. If $P_y\le P_x$, the ordinary offer to $P_y$ suffices. Otherwise the two groups are in the sequence for $P<q^2$. With $r=P_y$, the second rule implies that $z_r(x)$ comes strictly after the preceding block, so $h_{z_r(x)}\le h_y$. The restrictions allow this offer to $r$, and $r<q^2$ implies that its index exceeds $2j\ge64\cdot2^{t+1}$. Thus this offer leaves $A$ in the next round.

\paragraph{The bound on the weight of requests.}
We prove \eqref{eq:mixed} using only round zero. Take $Q\le2^{-64}$, since for larger $Q$ the bound follows from the total weight of two by increasing $C$. If there is no legal position outside $A$ on a list of weight at most $Q$, the claim is immediate. Otherwise choose one attaining $d_i(A,Q)$, on list $q=2^{-j}\le Q$.

On each list $P\le Q$ we may lose an incomplete group, a group straddling the cut, and at most one group $x$ with $h_x>d_i(A,Q)$ containing a request of density at most $d_i(A,Q)$. Indeed all requests after such a request on that list have density at most $d_i(A,Q)$. The total weight lost is $O(Q(1+\log(1/Q)))$ by the sum in \eqref{eq:mixed-group}. Every remaining group contributing to the left side of \eqref{eq:mixed} is recorded in $A$ and satisfies $h_x\le d_i(A,Q)$. If $q\le P_x$, its ordinary offer to $q$ leaves $A$. Otherwise, in each sequence for $q$, the groups satisfying this density inequality are a suffix. Except for the first block meeting the suffix and the next one, every such group has its entire preceding block in the suffix. Thus its offer to $q$ leaves $A$ unless prohibited by a mark. The two exceptional blocks per sequence and all groups marked for any $u\le q$ have total weight $O((j+1)2^{-j/2})=O(Q^{1/4})$ by \eqref{eq:mixed-marked} and summation over indices at least $j$. Each other contributing group adds $\rho_0 v_x$ to $c_i(A)$, proving the bound.

\subsection{Turning offers into integral exchanges}

We now consider all agents together. At the start of each round, require that on every cut, the current demand minus the available supply be at most the total capacity of offers leaving the cut in this round. In round zero include the separate ordinary offers in the lemma, which are disjoint from the groups above. Thus the hypothesis gives this inequality initially. We will restore it for the next round by increasing supply by $O(1+D)$ at the beginning of each nonempty list. In round $T$ only ordinary offers remain, and we will meet all prefix bounds with a further constant increase per list.

Use the flow in \Cref{sec:flow}, with one vertex per offering group sharing its capacity among all destinations. The cut inequality gives fractional movements for which every prefix meets its supply bound, counting removals at the recorded ranks. These ranks are for accounting only; we do not require that the demand at a single rank suffice for the removal recorded there.

For ordinary offers, group the movements by the weight $p$ of an actual exchange, not by the smaller capacity. A group sends at most $p$ by ordinary offers. Round its ordinary choices together with all others of the same weight by the circulation in \Cref{sec:flow}, in units of $p$. Each group then performs at most one ordinary exchange. Across all dyadic $p\le1$, the incoming and outgoing errors together cost at most $2\sum_p p\le4$ per prefix. The actual removals occur no later than their recorded ranks, so they only improve this bound. The new requests have at least the value of those removed. For $t=T$ this finishes the argument. In what follows $t<T$.

\paragraph{Rounding the movements to coarser lists.}
The difficulty with a move from $x$ to $q>P_x$ is that the preceding block can include groups on several lists. We will bound the weight of moves we record in a prefix but implement with requests outside a given cut. To do so, we group the recorded ranks in a tree before rounding the movements. We give priority to groups that can move farthest along each list in the next round.

For each source list build an ordered tree of arity at most $\kappa$ and depth at most $D$, with a leaf for each complete group on the list in order of recorded ranks. For example, take an initial segment of the leaves of the full tree of depth $D$ and discard empty subtrees. Start at the root with all groups. At a vertex $v$, consider the remaining groups in its subtree. For each of the $J$ possible destination lists, order them by \emph{decreasing} rank of the destination offered in round $t+1$, using both kinds of offers and putting groups with no such offer last. Select the shortest prefix of weight at least $W_t=16/\rho_{t+1}$, or the entire order if its weight is smaller, counting each $x$ with weight $v_x$. Use the same remaining groups for every order. Let $S_v$ be the union of these prefixes. Remove $S_v$ and recurse in each child. These sets partition all groups, and each weighs at most $J(W_t+2)$ since $v_x\le2$.

For every vertex $v$, let $U_v$ be the union of $S_w$ over all strict descendants $w$ of $v$. For its ordered children $u_1,\ldots,u_a$, partition $U_v$ into
\[
 C_v=S_{u_1}\cup\cdots\cup S_{u_a},\qquad U_{u_1},\ldots,U_{u_a}.
\]
We round totals on $S_{\rm root}$, every $U_v$, every $C_v$ and every union $U_{u_1}\cup\cdots\cup U_{u_j}$ for $1\le j\le a$. These sets form a laminar family: the prefix unions exclude $C_v$ and contain each $U_{u_i}$ either entirely or not at all. Include the entire list of groups and all singletons, omitting empty sets and identifying duplicates.

For each fixed $q$ round the fractional movements to $q$ in units of $q$ by a circulation. From a common start send flow down the inclusion trees of these families, one per source list, to the individual groups. Connect each group offering such a move to the vertex of its block for $q$, separately for each agent and sequence. From that block send flow to the common destination, then along the destination list in order to a terminal and back to the start. Use the fractional movements divided by $q$ as path flows and bound every edge between the floor and ceiling of its total flow. Integrality gives a rounding to within $q$ in weight for every set of the family, every block, and every incoming prefix on $q$. A unit of integral flow records one move of weight $q$ at its group. We do not require that a group's rounded movements satisfy its fractional capacity. We enforce disjointness of the actual removals below.

Summing the errors over $q$ costs at most two per set of the family. The fractional movement recorded in $S_{\rm root}$ or any $C_v$ is at most
\[
 \rho_t\kappa J(W_t+2)\le18/128<1,
\]
so each such set records at most three in rounded weight. In a source prefix we can retain a collection of whole sets $C_v$, each with its entire subtree at $v$ in the prefix, whose rounded movements total at least the prefix's fractional outgoing weight to coarser lists minus $O(1+D)$. To see this, ignore $S_{\rm root}$. For a full list use $U_{\rm root}$, which is the disjoint union of all $C_v$. Otherwise, at each partially included vertex $v$ ignore $C_v$, retain the union of $U_u$ over fully included children $u$, and descend only to a partially included child, if any. Each retained union costs at most two in rounding error and consists of whole $C_w$ with $w$ wholly included. Each ignored set costs less than one in fractional weight. There is at most one partial vertex at each depth.

\paragraph{Finding disjoint requests to remove.}
Fix an agent. Each rounded move to $q$ needs requests of total weight $q$ from the first and second portions for round $t$ in its preceding block. Exclude from this block the first group on each source list represented there. By \eqref{eq:mixed-group} we exclude less than $b_q/100$ in group weight. Every request in any remaining group has density at most $h_{z_q(x)}$: an earlier group on its list in this block has minimum density on its first and second portions at most $h_{z_q(x)}$, and that minimum bounds the densities of all later requests on the same list. Thus these requests can be used without loss of value.

First assign each move to $q$ twice the weight it needs, allowing fractions of requests and using only the remaining groups in its preceding block. By the fractional form of Hall's theorem, or max-flow min-cut, it suffices to show that for every subcollection of moves, the available weight in the union of their allowed portions is at least twice the sum of their weights.

Consider the preceding blocks of this subcollection \emph{before} exclusions, identifying repeated uses of the same block for the same destination list. Keep a block of largest remaining destination weight $q$, assign to it all remaining blocks meeting it, including itself, and remove them from consideration. Repeat. The kept blocks are disjoint as sets of groups. We bound the total weight of moves whose preceding blocks are assigned to one kept block $I$ for $q=2^{-j}$.

Fix $r=2^{-\ell}\le q$. In every sequence for $r$ meeting $I$, its intersection with $I$ is consecutive. Indeed, if $I$ lies in a sequence on a single list $P\ge q^2$, then $P\ge r^2$, so the intersecting sequence is on that same list. Otherwise $I$ is in the sequence with $P<q^2$. An intersecting sequence for $r$ either uses only $P<r^2$ or uses one list $P<q^2$. In either case it is a subsequence of the sequence containing $I$.

Each assigned preceding block for $r$ weighs at least $b_r$ and meets $I$. At most $1.01b_q/b_r$ are contained in $I$, and at most two per sequence extend outside $I$. Each has a unique following block, whose total movement to $r$ was rounded up by at most $r$. Consequently the total possible increase from rounding, over all assigned blocks, is at most
\[
 \sum_{\ell\ge j}\left(1.01 b_q/b_r+2(\ell+1)\right)r
 \le 4b_q^2+4(j+2)q=4(j+3)q,\qquad r=2^{-\ell}.
\]
The fractional movements recorded in $I$ total at most $1.01\rho_t b_q$, since capacity was shared among destinations. For each $r$ and sequence, at most two following blocks in question can extend outside $I$: the last block meeting $I$ and its successor. Indeed, a following block starts after some group in $I$, so it cannot extend outside on the left, and its preceding block meets $I$. The fractional weight from outside $I$ is thus bounded by
\[
 \rho_t\sum_{\ell\ge j}2.02(\ell+1)2^{-\ell/2}\le32\rho_t(j+2)b_q.
\]
Both estimates are small compared to the portions available in round $t$. Specifically,
\[
 4(j+3)2^{-j/2}\le1/j\le\lambda_t/8,\qquad
 (1.01+32(j+2))\rho_t\le64J\rho_t\le\lambda_t/8.
\]
The first uses $j\ge64\cdot2^t$ and $4j(j+3)\le2^{j/2}$ for $j\ge64$. The second uses $j<J$, $t<T$ and $\rho_t\le 2^{-T-8}/(128\kappa J)$. The moves assigned to $I$ therefore weigh at most $\lambda_t b_q/4$. The allowed first and second portions of $I$ itself have weight at least $2\lambda_t(0.99 b_q)$, and all are neighbors of a move in the subcollection. Summing over disjoint kept blocks proves the desired Hall inequalities.

To make the assignment integral, order the requests assigned fractionally to each move by nonincreasing individual weight and divide their fractional \emph{counts} into successive slots of size one, splitting fractions as needed. Discard the last slot if incomplete. The fractions give a fractional matching between full slots and requests, so a bipartite matching fills all full slots with distinct requests from their respective supports. A request chosen in any full slot weighs at least the fractional weight in the following slot, including a discarded last slot. As the first slot weighs at most $q$, each move receives at least $2q-q=q$. Take requests in nonincreasing weight order until reaching $q$ exactly: every next weight divides both $q$ and every earlier weight, so one cannot overshoot. Replace those requests by the specified request on $q$. These exchanges preserve total weight and do not decrease any agent's value. They use only first and second portions for round $t$, disjoint from ordinary exchanges and from all other rounds.

\paragraph{Restoring the inequality on cuts.}
Fix a cut $A$. For each nonempty prefix, we paid at most four in ordinary rounding error, at most one for incoming movements from finer lists, and $O(1+D)$ in retaining only the indicated sets $C_v$ of outgoing movements to coarser lists. Ignoring any other removals can only increase the shortage we estimate. It remains to cover the retained moves for which some request actually removed lies outside $A$.

For any $C_v$ containing such a move recorded at $x$, the next round has an offer from $x$ leaving $A$, as proved above. The whole subtree at $v$ is included in the prefix. Since $x$ belongs to a child's set, it was not selected in $S_v$. Thus, for the destination list of this next offer, the prefix selected at $v$ has weight at least $W_t$ and every group in it has a next-round offer going at least as far along that list. All these offers leave $A$, with total capacity at least $\rho_{t+1}W_t=16$. This covers even the entire rounded weight of $C_v$, which is at most three. We charge each such $C_v$ just once, and distinct sets charge disjoint $S_v$. Hence after adding $O(1+D)$ supply at the start of each list the cut inequality holds for round $t+1$. This argument works for every cut with the same exchanges and supply. After the final round the total additional supply needed per list is $O(T(1+D))$.

All trees may omit empty subtrees, and all sequences and flows use only the explicitly given groups, ranks and lists. Comparisons to $b_q$ can use squares. Each rounded move consumes at least one whole original request, and slots in the matching number at most the available requests. Even if a destination receives many identical requests in an ordinary exchange, their multiplicity can be stored as a single integer. Thus sorting, network flows, integral circulations and bipartite matching implement the construction deterministically in polynomially many operations. This completes the proof of \Cref{lem:mixed}.

\section{Rounding prefixes on the first lists}\label{app:prefix}

We prove \Cref{lem:prefix}. The difficulty is to avoid adding the discrepancy bounds for the $J$ lines. We will group the cells of each length so that, for each cut, at most one group for each suffix of lines requires a bound on the discrepancy of a long prefix. We then use \eqref{eq:comparison} to make the costs of these prefixes summable over the suffixes. The crucial point is that one pair of cuts suffices to apply that inequality to almost the entire group, even though it may consist of cells from several lines.

\subsection{The rounding bounds we need}

We use $L,J,d,R,K$ and $C$ from \Cref{lem:prefix}. For a rooted forest with weights on its leaves, identify each vertex with the set of leaves below it. An interval of children refers to the union of the corresponding sets, in the specified order of the children of a single vertex. The following lemma gives a smaller error on a subsequence if, in expectation, little of its weight comes from contributions above a given threshold. We prove it in \Cref{app:local}.

\begin{lemma}\label{lem:local}
In addition to the requirements of \Cref{lem:round}, consider a constant number of rooted forests with polynomially many vertices, height $O(K)$, and at most $4JR+4$ ordered children per vertex. Each option assigns nonnegative weights of total at most one to the leaves of each forest. The same choice of options can achieve absolute discrepancy $O(1+\log L)$ on every vertex and $O(d)$ on every interval of children.

At each vertex we may also specify a subsequence of its children and an index $1\le s<J$ for that subsequence. Write $U$ for its union and let $b_s=C2^{-(s-1)/4}$. Suppose $E_{b_s}(U)\le W$ for each such subsequence, where $E_b$ is defined as in \Cref{lem:prefix} using the leaf weights, $W\ge1$ and $\log(2+W)=O(K\log(2J)+\log L)$. We can simultaneously bound the absolute discrepancy on every prefix of each specified subsequence by
\begin{equation}\label{eq:local}
 O\left(2^{-s/64}d+(s+1)^2\left(\log(2+W)+(1+\log L)^9\right)\right).
\end{equation}
\end{lemma}

\subsection{Comparing the orders at different scales}

Recall that on the lines with indices at least $s$, the prefix $P^s_t(A)$ stops just before the first cell of length $t$ missed by $A$, or takes the whole order if there is no such cell. A cell is \emph{full} if the cut contains it, \emph{empty} if the cut misses it, and \emph{partial} otherwise, disregarding endpoints. Restricting the order to a suffix of lines gives exactly the order constructed on that suffix, since inserting another line preserves the order of the earlier insertions.

A full cell may come after an empty cell in this order. The next lemma shows that such a reversal persists, with a small change to the full cell, when we subdivide the cells. It also explains why we can use the first cell of an order computed from a smaller family of cuts.

\begin{lemma}\label{lem:chain}
Fix a scale and a suffix of lines. If some cut in the family contains $y$ and misses $x$ on a line of strictly larger index, then $y$ precedes $x$. Now let $y$ be the first empty cell for a cut $A$ in the family and let $x$ be a full cell for $A$ after $y$. There is a sequence of cells from $y$ to $x$ on lines of strictly increasing indices. For every consecutive pair there is a cut in the family containing the first cell of the pair and missing the second, except that in the last pair it need only fail to contain the second cell fully. If $y$ starts the order, every intermediate cell is the first on its line.

Consequently, after any aligned subdivision into cells of a common length, even if we enlarge the family before constructing the new order, every subcell of $y$ precedes every subcell of every cell strictly after $x$ on the line of $x$.
\end{lemma}

\begin{proof}
The first assertion follows because the insertion of $y$ must stop before $x$. For the sequence, induct on the number of lines, the one-line case being vacuous. Consider the last line inserted, that of smallest index. Call its cells new and the others old. If $y$ is old, $x$ must be old too, since every full new cell precedes $y$ by the first assertion. Apply induction to the old order.

Otherwise $y$ is new and $x$ is old, since the order on a single line is preserved. Let $z$ be the first old cell after $y$. By the insertion rule, some cut containing $y$ misses $z$, and this cut meets every old cell before $z$. If it does not fully contain $x$, we can go directly from $y$ to $x$. Otherwise $z$ is its first empty cell in the old order and $x$ is a full cell after $z$. Apply induction to this cut in the old order and prepend $y$. If $y$ starts the order, $z$ starts the old order, giving the assertion about intermediate cells.

For the last claim, the cut for the final pair misses every cell strictly after $x$ on its line. All the other cuts contain the entire source and miss the entire target of their respective pairs. Thus the first assertion gives the desired comparisons on the subcells by transitivity.
\end{proof}

For example, suppose $P^s_t(A)$ contains three cells on one line. In the order formed from any subfamily containing $A$, the first cell must meet $A$. Otherwise apply \Cref{lem:chain} in that order with $x$ the first of the three cells, which is full. Even in the original family the empty cell would precede the third of the three, a contradiction.

\paragraph{Which suffix to use for a cell.}
Give each cell $v$ of length $t$ on line $k$ the smallest label $s\in\{0,\ldots,k\}$ with the following property: for every cut $A$ in the family containing $v$, the cell two places before $v$ on its line belongs to $P^s_t(A)$. If that cell does not exist, the property is vacuous. It becomes weaker as $s$ increases, since we only restrict the order. It always holds for $s=k$: a full cell on line $k$ precedes all empty cells on lines of larger index by \Cref{lem:chain}, and all empty cells on its own line.

Call the $R$ subcells of length $t$ of a cell of length $Rt$ its \emph{original children}. No original child has a smaller label than its parent. Indeed, suppose the parent fails the property at $s$, witnessed by $A$. The cell two places before the parent is full but follows the first empty cell on this suffix. By \Cref{lem:chain}, every subcell of the parent and of the cell immediately before it follows an empty subcell at the finer scale. The second predecessor of every child lies in one of these two cells since $R\ge2$. Thus each child fails the property at $s$ as well.

For a fixed $A$, give each cell status one if full and zero otherwise. On the cells of length $t$ and label $s$, the status-one cells differ from the restriction of $P^s_t(A)$ by at most three cells per line. Indeed, the prefix can include at most one partial cell per line and no empty ones. Applying the defining property to the last full cell of label $s$ on the line shows that at most the last two full cells of this label can be missing from the prefix.

\subsection{Reassigning the children of the cells}

The usual forest of cells has $J$ separate trees, with a possible cost of $O(d)$ on each line at each scale. We change the forest so that many lines can share a single such cost. Its vertices will still include all the original cells, but the leaves below a cell may now be on several lines. The status of a cell always refers to its original interval, independent of where its children are placed.

\paragraph{Forming the new forest.}
Fix a transition from length $Rt$ to length $t$, and a label $s$. For each parent $v$ of label $s$, use as \emph{representatives} all its original children of label $s$ except the last two children of that label. If there are at most two children of label $s$, $v$ has no representatives and keeps its original children. Otherwise, divide its children into consecutive groups, one per representative. End each group at its representative except that the last group also takes all remaining children. Make each group a new vertex having the cells of that group as its children in their original order. Call the last representative of $v$ its \emph{completion}.

List all these representatives in the order for length $t$ on the suffix starting at $s$. Cut this sequence just after each completion. Each segment ends in a completion, since within any line the last representative is a completion. There are as many segments as parents with representatives. List these parents in the order for length $Rt$ on the same suffix. Give the $j$th parent, as its children, the new vertices corresponding to the representatives of the $j$th segment, in order. In particular the parent receiving a segment need not be the one whose completion ends it.

Do this for all transitions and labels. Each nonroot original cell is still assigned exactly once, either directly or through one new vertex. The roots are the cells of length $R^K$ and the leaves are the unit cells. From one original cell down to the next, labels never decrease: reassignment only moves groups between parents of the same label. At most one original parent from each line contributes to a segment, since otherwise the first parent's completion would end the segment before the second could contribute. Thus from each parent we reach at most $JR$ cells at the next scale. In particular the total length of the descendant unit cells of a cell of length $Rt$ is at most $J^K Rt$, by multiplying the bound $JR$ over the remaining transitions. The forest has height at most $2K$ and polynomial size since $R^K\le 2^{3L+d}$.

\paragraph{Counting discrepancies.}
For a cut $A$ give each new vertex the status of its representative. Write $f(v)$ for the status of any vertex $v$ and $\Delta_v$ for the discrepancy on its descendant leaves in the new forest, with each leaf carrying the measure of its unit cell. By additivity, for any choice of options the discrepancy on the full unit cells is
\[
 \sum_{v\text{ internal}}\left(\sum_{u\text{ child of }v} f(u)\Delta_u-f(v)\Delta_v\right).
\]
Indeed the internal terms cancel, and the roots have status zero since $R^K>n^2$. To handle the partial unit cells, also impose \Cref{lem:round} on the original lines with unit cells as positions. The expected weight of any unit cell is at most one, so its selected weight is $O(1)$. By nonnegativity, passing from the full unit cells to $A$ therefore costs only $O(J)$.

We identify the terms that remain in the sum. This accounting also bounds, for any cut, the number of vertices with at least one child of different status. This latter fact concerns only the forest and the cut, before any options are chosen.

\paragraph{Parents with representatives.}
Fix $t,s$ as above. Temporarily replace the statuses of the representatives by membership in $P^s_t(A)$, changing $O(J)$ terms in the sums over children. These are single-vertex errors. The representatives now taken form a prefix, consisting of some number $a$ of complete segments and at most one proper nonempty prefix of the next segment. The number $a$ equals the number of completions in the prefix. Before the replacement, the status of each completion agreed with that of its original parent unless the parent was partial, which happens at most once per line. Thus $a$ differs from the number of status-one parents with representatives by $O(J)$. These parents themselves differ from a prefix of the parent order by $O(J)$ entries, by the status estimate at length $Rt$. It follows that they differ from the first $a$ parents in $O(J)$ entries: the two prefixes are nested and their lengths differ by $O(J)$.

The complete segments therefore cancel the parent terms up to $O(J)$ single-vertex errors. Only one prefix of a segment can remain. If $P^s_t(A)$ has at most two cells per line this prefix costs at most $2J$ more single-vertex errors. Otherwise we will bound it separately. Also, in the original statuses only $O(J)$ parents in this calculation can have a child with different status: besides the exceptional parents and the one possible partially taken segment, each changed representative affects at most one parent.

\paragraph{Other vertices.}
Consider the new vertices and the original parents without representatives at this transition. Their child lists partition each line into consecutive groups of cells. For a new vertex, a disagreement requires the group to straddle the end of the full cells since its representative is in the group. For an original parent without representatives a disagreement requires a partial parent with some full child. Thus at most one such vertex per line has any disagreement. Over all transitions, including the preceding calculation for all labels, we have shown that
\begin{equation}\label{eq:prefix-mismatches}
 \#\{v:\text{some child of }v\text{ has a different status}\}=O(KJ^2).
\end{equation}

For a group with a disagreement, let $s$ denote the label of the original parent. The children consist of runs of labels strictly larger than $s$, separated by at most three individual children of label $s$ in total: at most one representative and the two children excluded at the end. We can charge a whole run as a single vertex by using, in addition, a copy of the forest in which a vertex is inserted for each such run. This increases the height by at most a constant factor and does not increase the maximum allowed degree. By \Cref{lem:local}, all whole runs and individual vertex terms cost $O(1+\log L)$ each. At most one run in the group can be taken partly, and its prefix costs $O(d)$ by the interval bound in the same lemma.

A partly taken run requires the first nonfull cell on the line to have strictly larger label than its original parent. On each line, the first nonfull cells at all scales form a path in the original tree: if a prefix ends at a cell boundary, take the cell immediately to its right. Since labels do not decrease on this path, there are at most $J$ such increases per line. Thus all partly taken runs together cost $O(J^2d)$, rather than $O(KJd)$.

\subsection{Two cuts suffice for a segment}

It remains to bound a prefix of one segment for each transition and label. The interval estimate in \Cref{lem:local} suffices for label zero. For $s\ge1$ we will specify a subsequence of each segment, omitting few vertices, to which we can apply \eqref{eq:local}. This subsequence will work for every cut $A$.

Fix the segment at lengths $Rt,t$ and label $s$. For each original parent $v$ contributing a representative, there is a cut $D_v$ containing $v$ for which the cell two places before $v$ on its line is outside $P^{s-1}_{Rt}(D_v)$: otherwise $v$ would have label at most $s-1$. This preceding cell is full and belongs to $P^s_{Rt}(D_v)$. Hence the first empty cell $y_v$ in the order for the suffix starting at $s-1$ is on line $s-1$, since removing just this line puts the preceding cell in the prefix. Take $v_*$ for which $y_v$ is earliest on that line and put $y=y_{v_*}$ and $D=D_{v_*}$.

The prefix $P^s_t(D)$ contains the completion of $v_*$. Indeed, the last original child of $v_*$ of label $s$ is full, and the completion is at least two places before that child on its line. The completion of $v_*$ is at or after the end of our segment, since $v_*$ contributes a representative and no completion occurs in the interior of the segment. Thus $P^s_t(D)$ contains every representative in the segment.

Conversely, at length $t$ on the suffix starting at $s-1$, the last subcell of $y$ precedes every representative in our segment. To see this, apply \Cref{lem:chain} at length $Rt$ with cut $D_v$, first empty cell $y_v$, and full cell two places before $v$. All subcells of $y_v$ precede every original child of $v$ in the finer order, and $y$ is no later than $y_v$ on their common line. Consequently, when the last subcell of $y$ was inserted into the order on the suffix starting at $s$, it was placed before some old cells. By the insertion rule, a cut $B$ contains this subcell and misses the first old cell after it. In particular $P^s_t(B)$ contains none of the representatives in our segment. Moreover $B$ contains all of $y$, whereas $D$ misses $y$, so $B$ extends at least $Rt$ farther than $D$ on line $s-1$.

Omit from the segment every new vertex whose representative does not have status one for $D$ and zero for $B$. The status estimate removes $O(J)$ vertices. Also omit any new vertex whose subtree contains a vertex counted by \eqref{eq:prefix-mismatches} for either cut or a partial unit cell of either cut. The subtrees are disjoint, so we omit $O(KJ^2)$ vertices in all. Below every remaining vertex, both statuses are inherited all the way to the leaves. Thus the union $U$ of their unit cells lies in $D\setminus B$ and, by nondecreasing labels, on lines of index at least $s$. The bound on descendant length gives $|U|\le J^K Rt$. By \eqref{eq:comparison} for the cuts $D,B$ and line $s-1$,
\[
 E_{b_s}(U)\le L^C(1+J^K)\le W,\qquad W=L^C(1+(2J)^K).
\]
Here and throughout we ignore sets of length zero, which have zero measure for every option in the support. The bound applies to the entire subsequence, with no sum over contributing lines.

\paragraph{Summing the errors.}
Make these choices for all segments before rounding. For any cut $A$, the prefix left in a segment restricts to a prefix of the specified subsequence. Apply \eqref{eq:local} and restore the omitted vertices at a cost of $O(KJ^2(1+\log L))$ for this segment. For each $t,s$, the term $O(2^{-s/64}d)$, including the ordinary bound for $s=0$, is needed only if $P^s_t(A)$ contains at least three cells on one line. The other terms, summed over the at most $KJ$ segment prefixes and including the single-vertex errors, cost
\[
 O\left(K^2(J+1)^4(1+\log L)^9\right),
\]
since $\log(2+W)=O(K\log(2J)+\log L)$. This and $O(J^2d)$ for the split runs are $o(L^{19/20})$ by $K=O(L^{1/10})$, $d=O(L^{9/10})$, and $J=O(\log\log L)$. This proves \eqref{eq:prefix-bound}. In particular the total error is $O(L)$, since $Kd=O(L)$ and $\sum_{s\ge0}2^{-s/64}$ converges. All choices of options are simultaneous by \Cref{lem:local}, completing the proof of \Cref{lem:prefix}.

\section{Rounding several ordered lists}\label{app:round}

We prove \Cref{lem:round,lem:local} simultaneously. We first round probabilities with a common power-of-two denominator. At each step we choose signs to double the smallest unit of probability. In addition to the estimates on ordered lists, we need to control the discrepancy on the leaves selected by a sequence of prefixes in a forest. Along a path of the forest the changes of membership telescope. The key observation is that among disjoint paths spanning the same levels, those on which the two endpoint memberships differ form an interval. We will impose rounding constraints on these intervals.

\subsection{Choosing signs}\label{app:sign}

We need one choice of signs for several families of constraints. Some linear forms must be preserved exactly, and for others an error of $O(L)$ will suffice. For intervals of children in a tree we will need a smaller error when each option contributes little. We adapt the spectral argument of \citet{GFL26} to this last family of rows, allowing the coefficients to change as we fix signs. We track the other errors by a sum of exponentials.

Start at $z=0$ in $[-1,1]^N$ and freeze a coordinate permanently when it reaches an endpoint. A phase starts with $M$ unfrozen, or \emph{live}, coordinates and lasts until at least one freezes. At $M\le256$ we finish in one phase. All rows below are fixed for a phase, but may depend on the history of live sets. On a move $w$ supported on the live coordinates we replace $z$ by $z+w$. For a row with current vector $b$ its accumulated change, initially zero, increases by $b^{\mathsf T}w$. In particular, changing a row between phases does not change its accumulated value.

\begin{lemma}\label{lem:sign}
Suppose $1\le N\le n^{O(1)}$. We may impose at most $M/8$ homogeneous linear equations on each move when $M>256$, and none otherwise. In addition, we have $n^{O(1)}$ rows of the following two kinds.
\begin{enumerate}
\item An ordinary row $j$ has current vector $a_j$ of Euclidean norm at most one.
\item An adaptive row $r$ has current coefficients $b_{ri}$ and fixed parameters $s_r\in(0,1]$, $T_r\ge2$, $p_{ri}\in[0,1]$ with $1/s_r,T_r\le n^{O(1)}$. We require
\[
 |b_{ri}|\le\min\{s_r,p_{ri}\},\qquad
 \sum_r p_{ri}/T_r\le1,\qquad
 \sum_i\max_{\text{phases}}|b_{ri}|\le D_r,
\]
taking coefficients on frozen coordinates to be zero. Set $a=10^6$ and $q_r=\sum_{i\text{ live}}p_{ri}$. Once $q_r<a$, assume that the absolute net change of this row from then until completion is at most $B_r$.
\end{enumerate}
We can reach a sign vector satisfying all the equations on every move, with final accumulated changes bounded by
\[
 |X_j|=O(L),\qquad |X_r|=O\big(B_r+\sqrt{s_r}(D_r+\log T_r)\big).
\]
If the rows and parameters can be supplied in $\operatorname{poly}(n,m)$ operations as rationals of $\operatorname{poly}(n,m)$ bits, the procedure is deterministic and uses $\operatorname{poly}(n,m)$ operations on numbers of $\operatorname{poly}(n,m)$ bits.
\end{lemma}

\begin{proof}
For existence over the reals, use exact derivatives and any of the negative directions we prove exist. We also describe how to find a direction for rational data using approximate derivatives while preserving all exact equations. Round $s_r$ up to a power of four and $T_r$ up to a power of two; this preserves the hypotheses and changes the bounds by at most a constant factor. We describe a potential, show that it has a direction of negative second derivative consistent with our equations, and then bound the cumulative errors when moving in such directions.

\paragraph{The potential.}
When $q_r>aT_r$, impose $b_r^{\mathsf T}w=0$ as an additional equation. This costs at most $M/a$ equations since $\sum_r q_r/T_r\le M$. Call the row active when $a\le q_r\le aT_r$ and retire it when $q_r<a$. It is active for at most one consecutive run of phases. During this run, let $C_{ri}$ be the largest $|b_{ri}|$ so far in the run, including the present phase. Starting with $P_r=0$, add $\sum_i C_{ri}^2((z_i+w_i)^2-z_i^2)$ to $P_r$ on each move. Since $C_{ri}$ is nondecreasing and $0\le z_i^2\le1$, summation by parts yields $P_r\le\sum_i C_{ri}^2\le s_r D_r$. With $\beta=10^5$ and $\alpha_r=1/(4\beta\sqrt{s_r})$, we will keep both quantities
\[
 Y_{r,\pm}=\pm\alpha_r X_r-\beta\alpha_r^2 P_r-100\log(2T_r)
\]
nonpositive. This will bound $|X_r|$ until retirement.

Write $p_r$ for the vector of the $p_{ri}$ on live coordinates, $\mathbf{1}$ for the vector of ones there, and $\eta=1/(16N)$. Set
\[
 W_*=\sum_{r\text{ active},\pm} e^{Y_{r,\pm}}p_rp_r^{\mathsf T},\qquad
 M_*=W_*+\sum_{q_r>aT_r}\frac{\operatorname{diag}(p_r)}{aT_r}+\eta\mathbf{1}\mathbf{1}^{\mathsf T}.
\]
Write $\Lambda=\lambda_{\max}(M_*)$. At activation $X_r=P_r=0$. By Cauchy--Schwarz, $p_rp_r^{\mathsf T}\preceq q_r\operatorname{diag}(p_r)$ in the positive semidefinite order. As $2(2T_r)^{-100}(aT_r)^2\le1$, the two terms added to $W_*$ together are dominated by the removed diagonal term. The same comparison for initially active rows and the column bounds imply $\Lambda\le1/a+1/16<1$ at the outset. Taking a principal submatrix when coordinates freeze, retiring rows and updating the maxima $C_{ri}$ between phases cannot increase $\Lambda$.

Let $m_0$ count the ordinary rows, $x_0=\lceil\log(128(m_0+1))\rceil$, and let $T$ be the running sum of $\|w\|^2/M$ over moves. Define
\[
 E=\sum_{j,\pm}\exp(\pm X_j-64T-x_0),\qquad
 \Psi=(\Lambda-1)_+^3+E-\eta\|z\|^2.
\]
The last norm includes frozen coordinates. Initially $\Psi\le1/64$ and changes of phase cannot increase it. We maintain $\Psi\le1/16$ and $Y_{r,\pm}\le0$ while constructing the signs, up to but not including the final arbitrary completion. In particular $E\le1/8$ and $\Lambda\le3/2$.

\paragraph{Finding a direction.}
Consider a move with $M>256$. Derivatives below are with respect to a prospective move at zero, holding the live set and rows fixed. In particular, we evaluate the potential just after a move before freezing coordinates. The largest eigenvalue of $M_*$ is simple, with gap at least $\eta$: the matrix before adding $\eta\mathbf{1}\mathbf{1}^{\mathsf T}$ has nonnegative entries and hence a nonnegative maximizing unit vector, by taking absolute values. The addition increases the Rayleigh quotient on this vector by at least $\eta$, while the new second eigenvalue is at most the old largest eigenvalue by interlacing. This argument works also for nearby prospective moves.

Take $Q$ to be the smallest power of two at least $10^6+N+\#\{\text{rows}\}+\max_r(1/s_r)$, using zero for an empty maximum. Put $\delta=Q^{-100}$ and $\varepsilon=\delta/(1000N)$. In addition to the exact equations, require orthogonality to the gradient of $\Psi$ and to the gradients of all active $Y_{r,\pm}\ge-1$, using approximations of these gradients with Euclidean error at most $\varepsilon$. The latter quantities number at most $2eM/a^2$: each contributes at least $a^2/e$ to $\mathbf{1}^{\mathsf T}W_*\mathbf{1}\le2M$. These linear constraints define our search space. We now show that the Hessian of $\Psi$ has quadratic form at most $-2\eta$ on some unit vector in this space. Additional subspaces in the argument are used only to prove this fact.

The Hessian of $E$ is a positive semidefinite matrix of trace at most $E$ minus $(128E/M)I$, since $\|a_j\|\le1$. Thus it is nonpositive on a subspace of codimension at most $M/128$, including when $E=0$. The cubic term has zero Hessian if $\Lambda\le1$. Otherwise take a unit top eigenvector $v$ of $M_*$ and let $\Pi$ project onto the eigenspaces of eigenvalues at least $\Lambda/2$. Restrict temporarily to directions $h$ with $\Pi W_*'[h]v=0$. Since $\|p_r\|^2\le q_r\le q_r^2/a$ for active rows, the trace of $W_*$ is at most $\mathbf{1}^{\mathsf T}W_*\mathbf{1}/a\le2M/a$. The diagonal sum in $M_*$ has trace at most $M/a$, and the last term has trace at most $1/16$. Hence this restriction costs at most $6M/a+1$ dimensions.

Write $g_{r,\pm}=\nabla Y_{r,\pm}$ and, summing over active rows and signs, put
\[
 S_*=\sum e^{Y_{r,\pm}}(p_r^{\mathsf T}v)^2 g_{r,\pm}g_{r,\pm}^{\mathsf T},\qquad
 D_*=\sum e^{Y_{r,\pm}}(p_r^{\mathsf T}v)^2\,2\beta\alpha_r^2\operatorname{diag}_i(C_{ri}^2).
\]
In a restricted direction, $\Lambda'=v^{\mathsf T}W_*'v=0$. Differentiating the eigenvector equation gives $(\Lambda I-M_*)v'=W_*'v$ with $v'\perp v$. The right side lies on eigenspaces separated from $\Lambda$ by at least $\Lambda/2$. Therefore
\[
 \Lambda''=v^{\mathsf T}W_*''v+2(v')^{\mathsf T}W_*'v
 \le h^{\mathsf T}(S_*-D_*)h+4\|W_*'v\|^2/\Lambda
 \le h^{\mathsf T}(5S_*-D_*)h.
\]
For the last inequality, the matrix with columns $e^{Y_{r,\pm}/2}p_r$ has squared operator norm $\|W_*\|\le\Lambda$, and multiplying it by the vector with entries $e^{Y_{r,\pm}/2}(p_r^{\mathsf T}v)(g_{r,\pm}^{\mathsf T}h)$ gives $W_*'v$.

Each gradient entry has magnitude at most $2\alpha_r C_{ri}$ since $2\beta\alpha_r C_{ri}\le1/2$. Hence $5(S_*)_{ii}\le(10/\beta)(D_*)_{ii}$. On the positive diagonal support of $D_*$ the matrix $5D_*^{-1/2}S_*D_*^{-1/2}$ has trace at most $10M/\beta$; other rows and columns of $S_*$ vanish. Requiring $D_*^{1/2}h$ to be orthogonal to its eigenspaces of eigenvalue greater than one loses at most $10M/\beta$ dimensions and gives $\Lambda''\le0$. With $\Lambda'=0$ the cubic term also has nonpositive second derivative there. The codimensions used, including the original equations and gradient constraints, sum to less than $M$ for $M>256$. The contribution of $-\eta\|z\|^2$ proves our claim.

Compute a rational symmetric approximation $\widehat H$ to the Hessian of $\Psi$ with operator error at most $\eta/8$. On the search space $\widehat H+(3\eta/2)I$ has a strictly negative direction. Find one by symmetric elimination, scale it by a power of two to get $1/2\le\|h\|\le1$, and orient it so that $z^{\mathsf T}h\ge0$. Its true second derivative is at most $-\eta/4$. The gradient errors give first derivatives of absolute value at most $\varepsilon$ for $\Psi$ and every $Y_{r,\pm}\ge-1$.

\paragraph{Taking the move.}
Set $w=\sigma h$ with $\sigma=\delta$ or the first positive parameter at which a coordinate hits the boundary, whichever is smaller. As shown in \Cref{sec:computation}, within distance $2\delta$ of zero the second derivative of $\Psi$ along every unit direction is Lipschitz along that line with constant $Q^{70}$, and each exponent varies by less than $1/2$. Since $Q^{70}\delta<\eta/4$, the second derivative along $h$ stays negative up to $\sigma$. Thus $\Psi$ increases by at most $\varepsilon\sigma$. The same holds for $Y_{r,\pm}\ge-1$ by concavity; any $Y_{r,\pm}<-1$ stays below $-1/2$ during this move.

By orientation, $\|z+w\|^2-\|z\|^2\ge\|w\|^2$. Hence at most $4N/\delta^2$ moves have full length and at most $N$ are shortened, since each shortened move freezes a coordinate. On every initial segment $\sum\sigma\le5N/\delta$, so the total allowed increase is at most $1/200$. This proves the invariants by induction: $\Psi$ starts at most $1/64$, and whenever $Y_{r,\pm}$ first reaches $-1$ or above from below, it is still below $-1/2$. The number of moves is polynomial. Also $T=O(\log(2+N))$: while $u/2<M\le u$ for a power of two $u$, the sum of squared move lengths is at most $u$, by considering only the coordinates live at the start of that range.

At $M\le256$ complete any remaining signs arbitrarily. No exact equations remain, every row of the second kind has retired, and the last ordinary increments are at most $2\sqrt{256}$ by Cauchy--Schwarz. Thus $E\le1/8$ before completion gives $|X_j|\le64T+x_0+O(1)=O(L)$ at the end. At the last active move of row $r$, the two bounds on $Y_{r,\pm}$ imply $|X_r|\le100\log(2T_r)/\alpha_r+\beta\alpha_r s_r D_r$ just before retirement. A row never active has zero prior change. Adding $B_r$ gives the stated bound. The numerical implementation in \Cref{sec:computation} proves the running time claim.
\end{proof}

\subsection{Rounding intervals on lists}

\paragraph{Pairing options.}
Let $N_0$ be the total number of options. For $k=\lceil\log(100(N_0+1)^2)\rceil$, round each probability down to a multiple of $2^{-k}$ and within each lottery give the remaining mass to an option minimizing the extra statistic in \Cref{lem:round} among those that originally had positive probability. The statistic does not increase, and the sum of absolute changes of probabilities is at most $2N_0\,2^{-k}<1/10$. This costs at most $b/10$ for a list of weight at most $b$ per option, and at most a constant on any other bounded weight or excess. Thus we may use the rounded probabilities in both lemmas, increasing $W$ to $2W$ if necessary.

For $t=2^{-k},2^{-k+1},\ldots,1/2$, pair the options with odd numerators in units of $t$ within each agent. Their number is even since the numerators sum to $1/t$. In each pair $(a,b)$ change its two probabilities by $+tz_j,-tz_j$, respectively. The variable $z_j$ starts at zero and ends at $+1$ or $-1$. Every choice of coordinates in $[-1,1]$ is feasible since both probabilities start at least $t$ and their sum is unchanged. After this step all probabilities are multiples of $2t$. This pairing of odd dyadic coefficients, which removes one binary digit at a time, follows \citet{AB24}.

Apply \Cref{lem:sign} to the $N$ pairs in a step, skipping empty steps. In a phase with $M$ live pairs call the options of those pairs active. For weights in a region, use as row coefficient the first option's weight there minus the second option's weight. Until we sum over steps, all changes are in sign units, before multiplying by $t$. We describe the exact equations and the rows to be controlled together. None of the exact equations will be necessary for $M\le256$, since we choose the thresholds for imposing them above the total active weight in that case.

\paragraph{A prefix in a binary tree.}
Identify every vertex of a binary tree with its leaves. Its active mass is the total weight on these leaves of the active options, counting both options of every live pair without probability factors. Active mass never increases. Over any consecutive run of phases the absolute signed change in a fixed region is at most twice its active mass at the start of the run: frozen coordinates do not move, and each live coordinate changes by at most two.

Call a vertex large if its active mass at the start of the phase is at least $A=1024$. Whenever both children of a vertex are large, preserve the signed weight on each child by an exact equation. In a forest of total active mass at most $2M$, these equations cost at most $4M/A$ since the large vertices form a forest with at most $2M/A$ leaves and fewer branching vertices than leaves.

We record a consequence for prefixes. Follow a path $C_0,\ldots,C_f$ down a binary tree. Write $S_i$ for the sibling of $C_i$ in $C_{i-1}$. Suppose the net change on $C_0$ has magnitude at most $B_0$ over every consecutive run of phases. Then the sum over the siblings of the absolute values of their net changes is at most $4Af+B_0$. This also holds for a subinterval of the phases.

Each sibling after ceasing to be large costs at most $2A$ in net change. A large sibling is preserved whenever any deeper sibling is large, since its partner contains that deeper sibling. Thus only the deepest large sibling can change while large.

Consider a maximal run with the same deepest large sibling $S_d$. It is preserved until $C_d$ is no longer large. Consider the remaining suffix of this run, if nonempty. At its last phase let $p<d$ be the largest index of another large sibling, or zero if none exists. If $p>0$, then $C_p$ is preserved throughout the suffix since it contains $S_d$ and its sibling $S_p$ is still large at the end. In the decomposition
\[
 C_p=S_{p+1}\cup\cdots\cup S_d\cup C_d,
\]
each intermediate sibling is preserved while large and costs at most $2A$ thereafter, and $C_d$ also costs at most $2A$. Thus $S_d$ costs at most $2A(d-p)$ during this run, with an additional $B_0$ if $p=0$. The next run has deepest index at most $p$. Therefore the differences $d-p$ sum to at most $f$ and we pay $B_0$ at most once. This proves the bound.

\paragraph{Intervals of small expected weight.}
Combine the constant number of list families by dividing all their weights by that number, changing only absolute constants. Concatenate the lists and within them all occurrences of paired options in position order, breaking ties arbitrarily. Represent each occurrence by a segment of length equal to its weight. The arrangement stays fixed during the sign step as pairs freeze. Pad to a power of two at least one and bisect down to unit cells, splitting segments as needed. Impose the binary tree equations above.

A cell of height $j$ has net change of magnitude at most $2+2Aj$ over any consecutive run of phases. The bound holds by length at height zero. Otherwise both children are preserved until one ceases to be large. Over the remaining phases that child costs at most $2A$ and we use induction for the other. For any prefix or suffix of the cell, follow its boundary down to a unit cell. It consists of some siblings on this path and part of the unit cell. The sibling bound with $B_0=2+2Aj$ gives a total error of $O(A(1+j))$. An interval of segment length $U>1$ meets at most two cells at height $\lceil\log U\rceil$, ignoring endpoints. Use two prefixes if it lies in one cell and a suffix and a prefix otherwise. This yields error $O(\log(2+U))$ in sign units, using the length bound directly if $U\le1$.

\paragraph{Lists on which each option has small weight.}
In each phase concatenate the active occurrences in order. Cut consecutive blocks of weight $\omega=1024$, splitting occurrences if necessary. Preserve each complete block exactly, using at most $2M/\omega$ equations. For each interval on a list with per-option bound $b>0$, remove the complete blocks contained in the interval. Its increment equals that on the remaining end fragments, of combined weight at most $2\omega$. Their signed row has $\ell_1$ norm at most $2\omega$ and maximum absolute coefficient at most $b$, hence norm at most $\sqrt{2\omega b}$. Divide by a fixed power of two in $[\sqrt{2\omega b},2\sqrt{2\omega b}]$ and use an ordinary row of \Cref{lem:sign}. Its coefficients may change at each phase, but the normalization is fixed. This gives the required $O(L\sqrt b)$ bound for the whole sign step. Zero lists need no row. There are only polynomially many intervals with endpoints at the specified positions.

\subsection{Rounding the prefixes in a forest}\label{app:forest}

Fix one sign step. We describe the equations for one forest. Write $M_0$ for its total active mass in the current phase. Our extra equations will cost $O(M_0/a)$ for a sufficiently large absolute constant $a$. Thus we may impose them on all forests simultaneously, since the sum of $M_0$ over the forests is at most $2M$. For each vertex $v$ write $\Delta_v$ for the signed change on its descendant leaves in the current phase, before multiplying by $t$. A leaf counts as its own descendant.

Call a vertex heavy if its active mass at the start of the phase is at least $a$. The heavy vertices form a forest. Preserve the signed weight on every root, branching vertex and terminal vertex of this forest, where a terminal vertex has no heavy child. These equations cost $O(M_0/a)$, since the terminals are disjoint and each has active mass at least $a$. In particular each original leaf has zero change while heavy, and net change of magnitude at most $2a$ thereafter.

\paragraph{Changes along a path.}
In one phase put $F_1(v)=\Delta_v$ on heavy vertices and zero elsewhere. Recall the indicators $f$ and the parent notation $\rho$ from \Cref{sec:round}. Since
\[
 \sum_{v\text{ leaf}}f(v)\Delta_v=\sum_v(f(v)-f(\rho(v)))\Delta_v,
\]
replacing $\Delta_v$ on the right by $F_1(v)$ costs at most $2a\Phi$ over the whole sign step. Indeed the omitted phases for each vertex form a suffix starting with active mass below $a$.

We use two grids, each consisting of nested families of dyadic intervals on the integer levels, including levels outside the forest. Their boundaries are separated by about a third of the interval length, a discrete form of the two shifted dyadic systems of \citet{Mei03}. In the first grid the left endpoints at length $h=2^k$ are multiples of $h$. In the second they are all integers $p$ satisfying $3p\equiv1\bmod h$. Each interval consists of $h$ consecutive levels. The second grid is nested because the congruences are consistent under halving. Impose all the equations below for both grids. It suffices to use lengths through the smallest power of two exceeding $16(d+1)$.

For one of the grids and a given phase, consider a length-$h$ interval $[p,p+h-1]$. A path through this interval is valid if its vertices are heavy, one on each level of the interval, and at every step its next vertex is the only heavy child of the preceding vertex. No restriction is put on children of the last vertex. For a vertex $v$ in such a path starting at $u$, set $F_h(v)=\Delta_u$. Otherwise put $F_h(v)=0$. This agrees with $F_1$ above. Valid paths in a given interval are disjoint. For a fixed starting vertex $u$, there is at most one path that is ever valid: once a child is the only heavy child, no different child can subsequently be heavy. Its phases of validity form an interval. Indeed, given any valid phase, in all earlier phases all of that path's vertices were heavy and side branches could only disappear, and in later phases a lost vertex cannot return.

For a dyadic interval of length $h$, call its containing interval of length $2h$ its parent interval. A valid path through a parent interval restricts to valid paths through both halves. Thus $F_h-F_{2h}$ is constant on each valid path through the given interval and zero off them. Denote the constant by $g_u$, where $u$ is the starting vertex, taking $g_u=0$ if no such path is currently valid. If the path extends to a valid path on the parent interval starting at $y$, then $g_u=\Delta_u-\Delta_y$; otherwise $g_u=\Delta_u$. In particular $g_u$ is a linear form in the change of the live signs, with the form fixed at the start of the phase.

\paragraph{Changes near a branch or the end of a path.}

We first ensure that for a fixed $u$ the net sum of $g_u$ over any consecutive run of phases is $O(a(1+k)^5)$ for $h=2^k$. The following auxiliary equations also handle paths which become valid at a later phase. Put $b=a(1+k)^4$. For each length $\ell=1,2,4,\ldots,2h$ take the levels divisible by $\ell$ and the vertices there of active mass at least $b$. Connect each such vertex to its ancestor $\ell$ levels earlier, if that ancestor exists. Preserve every terminal vertex of this forest. For every edge $x,z$ with $x$ above $z$, preserve the difference $x\setminus z$ if its active mass is at least $b$. Here set differences denote differences of sets of descendant leaves.

For fixed $k,\ell$ there are $O(M_0/b)$ equations. There are at most $M_0/b$ terminal vertices. The edges out of branching vertices number at most twice the number of terminal vertices. The differences on edges out of vertices with only one child in the compressed forest are disjoint, since all kept descendants must be under that child. Summed over $k$ and $\ell$ these equations cost $O(M_0/a)$ since $\sum_{k\ge0}(k+2)/(k+1)^4$ converges.

Here are two consequences over any consecutive run of phases. An interval of at most $2h$ edges of an ancestor path can be partitioned into at most $2(k+2)$ aligned dyadic intervals of edges of lengths at most $2h$. For each such interval let $x,z$ be its endpoints with $x$ above $z$.

\begin{itemize}
\item If the bottom of the whole path has weight at least $b$ throughout, the net change on $x\setminus z$ costs at most $2b$: it is preserved until its weight falls below $b$. The net changes on the two ends of the whole path therefore differ by $O((k+1)b)$.
\item The same conclusion holds if at the first phase the path is heavy and each step uses the unique heavy child. In fact the preceding estimate applies until $z$ falls below $b$. From then on $z$ changes by at most $2b$. No other descendant of $x$ at that depth can have weight at least $b$, by uniqueness at the first phase. Thus $x$ is preserved as a compressed terminal as long as it has weight at least $b$, and then changes by at most $2b$. Summing over intervals proves the claim.
\end{itemize}

Apply these facts first on the phases when the length-$h$ path extends through its parent. These phases form an interval, and the second fact applies to the path from $y$ to $u$. On the remaining phases of validity of the length-$h$ path, at most two runs, we must bound the net change of $u$. After its weight drops below $b$ the cost is at most $2b$, so restrict to a run in which its weight is at least $b$.

If the length-$h$ interval is the lower half of the parent interval, then in every phase some ancestor of $u$ within $2h$ edges (possibly $u$ itself) is a heavy branch or a root: otherwise the valid path would extend upwards. A witness in the last phase is a branch or root throughout the run, is preserved and has weight at least $b$. Apply the first fact.

If the interval is the upper half, in each phase the path starting at $u$ and following unique heavy children hits a heavy branch or terminal within $2h$ edges, since the extension fails. Consider the last phase, if any, with a descendant heavy branch of weight at least $b$ within this distance (allowing $u$ itself). Throughout the run up to this phase that fixed branch is preserved and has weight at least $b$, so the first fact applies. In the remaining suffix, at its first phase follow vertices of weight at least $b$ downward from $u$. Until stopping this uses the unique heavy child: a branch of weight at least $b$ within $2h$ edges is now impossible. It stops at a vertex $z$ within $2h$ edges, because the heavy path already encounters a branch or terminal there. This $z$ has no child of weight at least $b$ and is preserved by the equations for $\ell=1$ while its weight is at least $b$, with later change at most $2b$. Apply the second fact to the initial path from $u$ to $z$. This proves the stated $O(a(1+k)^5)$ bound on each net coefficient.

\paragraph{Summing over paths in their order.}
For each interval $[p,p+h-1]$ make the fixed list of vertices $u$ at level $p$ with at least one descendant at level $p+h-1$, in level order, counting $u$ itself when $h=1$. This does not require a heavy descendant. For every interval $I$ of $s\ge1$ entries of this list we will have
\begin{equation}\label{eq:paths}
 \left|\sum_{\text{phases}}\sum_{u\in I}g_u\right|\le C_3 a(1+k)^7\log^3(2+s).
\end{equation}

We describe how to budget the linear equations needed for this claim. At the beginning of each phase assign each entry $u$ one of three cases:
\begin{enumerate}
\item If $u$ has no heavy descendant at the last level of its interval, counting itself for $h=1$, it can never contribute from now on. Give it charge zero.
\item If there is a valid path on the parent interval whose restriction to this interval starts at $u$, let $y,z$ denote the first and last vertices of the full path. Give $u$ charge equal to the present active mass of $y\setminus z$.
\item In every other case give it charge $a$.
\end{enumerate}

For each $h$ the sum of the charges over \emph{all} intervals and entries is $O(M_0)$. In case 2, each full path is counted at most twice. The side subtrees lost along the unique heavy edges of all these paths have disjoint sets of leaves, because none contains any heavy vertex, and the parent intervals partition the levels. For case 3, if $u$ begins no valid path at length $h$ despite its heavy descendant, there is a heavy branch in the levels of its interval under $u$. For a valid path in the upper half which cannot extend, there is a heavy branch or heavy terminal under $u$ in that parent interval. In each of these counts the witnesses for distinct entries of the same half are disjoint as vertices. For a valid path in the lower half which cannot extend, follow the ancestors up to the first branch, or to a root if it occurs before reaching the top of the parent interval. A root can be charged only once in that interval. A branch can be charged at most once per heavy child, since below that child the path up to $u$ is unique until another branch intervenes. Summing the numbers of roots, terminal vertices and children of branching vertices in the heavy forest gives $O(M_0/a)$, as required.

The important property is that \emph{from the present phase through the end of the step}, the absolute net contribution of an entry is at most $C(1+k)^5$ times its present charge. This is already proved in cases 1 and 3. For case 2 consider the present path $y$ through $z$. Its heavy vertices in later phases form a possibly empty initial part, with no new heavy branches along the path. While the full path survives, $g_u$ is zero in the upper half, and in the lower half its net change is bounded by twice the present weight of $y\setminus z$. Once the full path fails, the lower half can no longer be valid, since its endpoint $z$ is no longer heavy. In the upper half $g_u$ can still be $\Delta_y$. Whenever this happens, the last surviving vertex of the full path is a heavy terminal and is preserved. Thus $\Delta_y$ is the sum of the changes in the side subtrees above this last vertex. For each edge its side subtrees are used over one consecutive run, since the last surviving vertex only moves up and validity of the upper half ends permanently. Their total net contribution costs at most twice the present weight of $y\setminus z$. This proves the property without assuming that the numerical charges decrease.

On each fixed list of starting vertices use the aligned dyadic intervals of $2^j$ entries for $j\ge0$, starting at multiples of their length in zero-based indexing. Preserve $\sum_{u\in I}g_u=0$ in the current phase on every such interval whose current total charge is at least $a(1+k)^2(1+j)^2$. Use only intervals contained in the list. For each $k,j$ these rows cost $O(M_0/(a(1+k)^2(1+j)^2))$, since intervals of a fixed length on one list are disjoint. The sum is $O(M_0/a)$, including both grids. On a given dyadic interval apply the net contribution property at the \emph{first} phase where the equation is not imposed. All earlier changes cancel exactly. Thus its error is $O(a(1+k)^7(1+j)^2)$. Decomposing any $s$ consecutive entries into at most two aligned intervals per length through $2^{\lfloor\log s\rfloor}$ proves \eqref{eq:paths}.

All the equations for the forest together cost $O(M_0/a)$. Choose $a$ large enough that the cost over all forests is at most $M/64$. This leaves room for the other families of equations in \Cref{lem:sign}.

\paragraph{Counting the changes of membership.}
For the moment fix a grid, $h$, and an interval $[p,p+h-1]$ in that grid. For each entry $u$ in its fixed list choose a path through these levels which was valid at some phase, if one exists, and any such path in the original forest otherwise. There is no ambiguity for an entry ever used: its valid path is unique across phases. Write $z_u$ for the last vertex on the path. The contribution of $F_h-F_{2h}$ on these levels to the signed step is
\[
 \sum_u \big(f(z_u)-f(\rho(u))\big)\sum_{\text{phases}} g_u.
\]
Indeed along a valid path the membership differences telescope, and all other vertices have zero coefficient. Both $f(z_u)$ and $f(\rho(u))$ are prefix indicators on the list of starting vertices, by the order property including the convention for roots. Hence their difference is a constant sign on one interval, zero elsewhere. Every entry of this interval has a change of membership somewhere on its path, counting also the edge into $u$. The paths are vertex-disjoint. Consequently the interval has length at most
\[
 \Phi_p=\sum_{v:\,p\le\operatorname{level}(v)<p+h}|f(v)-f(\rho(v))|.
\]
By \eqref{eq:paths} the cost at these levels is at most $C_3a(1+k)^7\log^3(2+\Phi_p)$ when $\Phi_p>0$, and zero otherwise.

To get a bound depending only on nonempty levels, split the prefixes into their maximal runs of consecutive nonempty levels. Apply the following argument to each run separately, setting all other indicators to zero. The parameters $\theta$ and $\Phi$ add over the runs: the two ends of any vertex-parent edge cannot belong to different runs. All phase equations were imposed independently of the indicators.

For a run of length $\theta'>0$, take the smallest dyadic length $H>6(\theta'+1)$. The right endpoints of length-$H$ intervals in the two grids are separated by at least $(H-1)/3$ from one another: the two sets differ modulo $H$ by the inverse of three, either $(H+1)/3$ or $(2H+1)/3$. Thus one of the grids has no such right endpoint on any nonempty level of this run. For this grid the contribution of $F_H$ is zero: on any valid path $f$ vanishes both at its last vertex and at the parent of its first vertex, the latter being on the preceding right endpoint if present. This also holds for grid intervals extending beyond the levels of the forest, since they have no valid paths.

Telescope $F_1$ to $F_H$ on this grid. At length $h=2^k<H$, the number of intervals with $\Phi_p>0$ is $O(1+\theta'/h)$, since changes occur only within the run and at the subsequent level. Write $\Phi'$ for the total membership changes of this run. Using $\log^3(2+x)\le C\sqrt{x}$ for $x\ge1$ and Cauchy-Schwarz, the total cost at this length is
\[
 O\!\left(a(1+k)^7\sqrt{(1+\theta'/h)\Phi'}\right).
\]
As $h<H=O(\theta')$, summation costs $O(a\sqrt{\theta' \Phi'})=O(a(\theta'+\Phi'))$ by the convergence of $\sum_{k\ge0}(1+k)^7 2^{-k/2}$. Summing over runs and adding the initial $2a\Phi$ replacement cost gives the required $O(\theta+\Phi)$ bound in sign units.

\subsection{Rounding intervals of children}\label{app:local}

We prove \Cref{lem:local}, using the same choices as in \Cref{lem:round}. The first step is to control the change on the leaves below a vertex in terms of the height of the forest. This will also give the bound for an interval of children. For the stronger estimate on a designated subsequence, we will use the small weight placed by individual options on these children. To exploit this fact, we modify the argument of \Cref{app:forest} so that the changes we have to estimate come from leaves \emph{inside} the interval.

\paragraph{A whole vertex.}
Fix a sign step. Identify each vertex with its descendant leaves as before. Suppose the forest has height $H_0$ and current active mass $M_0$. Fix a sufficiently large absolute constant $A_0$. Initially each vertex forms a class and represents itself. Before every phase retire each class whose representative has active mass less than $A_0$. Whenever two remaining representatives $u,v$ are such that $u$ is an ancestor of $v$ and $u\setminus v$ has active mass less than $A_0$, merge their classes, keeping the representative of the class with more vertices and breaking ties arbitrarily. Repeat until no such pair remains. Mergers and retirements are permanent within the step. Preserve the signed weight of each remaining representative.

The representatives form a forest under the ancestor relation, with at most $M_0/A_0$ terminals and hence at most this many branching vertices. The differences between vertices with a single child in this forest and their children are pairwise disjoint, each of active mass at least $A_0$. Thus the number of equations is at most $3M_0/A_0$.

At each merger draw the path from $u$ to $v$. At each edge of this path the child has active mass at least $A_0$, whereas each of its siblings has active mass less than $A_0$. As active mass never increases, no later path can take a different child there. The paths therefore form disjoint chains. The vertices of each class are connected by drawn paths, so its size is at most $H_0+1$. Each time the representative of a given vertex changes, its class at least doubles in size. At each replacement the change on the old representative differs from the change on the new one by at most $2A_0$ over any subsequent run of phases. While current, a representative is preserved, and after retirement its remaining change costs at most $2A_0$. Substituting successive representatives therefore bounds the absolute net change on the original vertex over \emph{any} consecutive run of phases by $2A_0(1+\log(H_0+1))$. This also accounts for replacements preceding the run, since the corresponding differences still have active mass below $A_0$.

Recall the parameters $d,R,K,J$ of \Cref{lem:local}. Replace each list of children by the leaves of a binary tree of depth $d'=\lceil\log(4JR+4)\rceil$, padding on the right with zero weights. The resulting height is $O(Kd')=O(L)$. Use the preceding equations on this forest and also preserve both children whenever both have active mass at least $A_0$. The sibling bound for a binary tree proved above, applied along a path of length $d'$ starting at the parent, now bounds the change on any prefix of its children by $O(1+\log L+d')=O(d)$: the prefix consists of siblings on the path and possibly its last vertex. Taking differences gives the same bound for intervals. These estimates in sign units give the first two bounds of \Cref{lem:local} upon summing with factors $t$.

\paragraph{The designated subsequences.}
For each label $s$ make a copy of the forest, putting the designated children first, in their given relative order, at every vertex with that label. Thus every required prefix is an interval in its own copy. For the bounded number of labels with $b_s\ge 1/16$, the preceding interval bound on the reordered copies suffices for \eqref{eq:local}. In each remaining copy divide all weights by $c(s+1)^2$ for a fixed $c$ large enough that the scaled weights sum to at most one per option over all copies. Let $\beta$ be $b_s$ rounded up to a power of four and round $W$ up to an integer. Hence $\beta\le1/4$ and $\log(1/\beta)=O(1+\log L)$. These roundings and the scaling cannot increase the expected excess above the cap. In particular, writing $x_e$ for the probability of option $e$ and $w_e$ for its scaled weights, each required prefix $X$ satisfies
\[
 \sum_e x_e(w_e(X)-\beta)_+\le W.
\]

Before pairing options, order leaves in depth-first order, so that $X$ is an interval. Divide this order into consecutive portions, ending a portion when its expected excess above $\beta$ reaches $2W$, splitting a leaf proportionally if necessary. The last portion may be shorter. In each portion keep the first $\beta$ weight of each option, or all of its weight if less, and put the rest aside. The prefix $X$ meets at most two portions in positive weight, since otherwise it contains a whole intervening portion of excess $2W$. Thus every option has kept weight at most $2\beta$ in $X$. The weight put aside in $X$ has expectation at most $4W$. Include the weights put aside in the ordinary list estimates in depth-first order, so that their discrepancy in $X$ is $O(\log(2+W))$. All these lists together have weight at most one per option. An initial dyadic approximation changing the probabilities by less than one in total absolute value changes this expectation by at most one, without any need to change the portions.

The division into portions has polynomial complexity. Each complete portion has expected weight at least $2W$, so there are at most $n/(2W)$ such portions. As the right endpoint moves within a leaf, the expected excess is continuous and piecewise linear, with at most one breakpoint per option. Use the first endpoint attaining the threshold. Once the relevant linear pieces and leaves are specified, each new endpoint is given by a linear equation in its coordinate and the preceding endpoint coordinate, with coefficients formed from the original weights and probabilities. This holds also for the start of a flat piece, which is a breakpoint or a leaf boundary. The resulting triangular system has polynomial size, so its solutions have polynomial bit length for rational inputs.

\paragraph{Using the last vertex on a path.}
For the rest of the argument in this copy use only the kept weights, with the same binary expansion of the reordered lists. Within a sign step write $\Delta_v$ for the current phase's signed change as in \Cref{app:forest}. Use the aligned dyadic grid on the levels, with largest length the least power of two exceeding the number of levels. Put $m_\beta=2+\log(1/\beta)$ and take the heaviness threshold $a_\beta=A_1m_\beta$ for a sufficiently large absolute constant $A_1$. Use the equations for heavy roots, branches and terminals and the auxiliary equations for compressed forests from \Cref{app:forest}, with $a_\beta$ in place of the heaviness threshold there. These cost $O(M_0/a_\beta)$ equations for current active mass $M_0$ in this copy.

On a valid path from $u$ to $z$ through a band of $h=2^k$ levels, now use $F_h(v)=\Delta_z$ for every vertex $v$ of the path, and zero off valid paths. In particular $F_1$ is unchanged. Again $F_h-F_{2h}$ is constant on each valid path, say $g_u$, and zero elsewhere. If the path extends to a valid path throughout the parent band, $g_u$ is zero in the lower half and equals $\Delta_z-\Delta_{z'}$ in the upper half, where $z'$ ends the extension. Without an extension $g_u=\Delta_z$.

For each fixed start the net sum of $g_u$ over any consecutive run is still $O(a_\beta(1+k)^5)$. Indeed, compare with the old rule using the first vertex. The difference consists of an endpoint difference on the interval of validity of the path and the opposite correction on the interval of validity of the extension, intersected with the run. Each follows unique heavy children at the start of its interval, so the second compressed-forest estimate in \Cref{app:forest} applies to each difference. This uses the bound there on an individual start, not the equations for sums over lists of starts.

For every short length $h\le\beta^{-1/4}$ also preserve $\Delta_z$ whenever a valid path does not extend to its parent band. These paths are among the entries in case 3 of the charge calculation in \Cref{app:forest}, which depends only on validity, not on the representative. Thus the number of additional equations per length is $O(M_0/a_\beta)$, and their total is $O(M_0/A_1)$. At short lengths the only remaining terms are therefore changes on $z\setminus z'$ in the upper half of a valid extension.

\paragraph{How many paths matter to one prefix?}
Fix a required nonempty prefix $X$ and write it as the union of the maximal binary subtrees contained in its interval of children, within the binary tree replacing that child list. Write $D$ for their roots. They are incomparable, lie on $d'+1$ consecutive levels, and there are at most two per level, since their parents must straddle an endpoint unless the whole binary tree was taken. The change on $X$ in a phase is $\sum_{v\in D}\Delta_v$. Replace each term by $F_1(v)$, keeping the correction for each light vertex. Telescope $F_1$ by successive differences $F_h-F_{2h}$; at the largest length no path is valid.

At most four starts in any band can ever have a valid path through a vertex of $D$. At the starting level within the binary tree, such a start is itself in $D$ or straddles one of the two boundaries of the interval. If the starting level is above the binary tree, only the ancestor of its root can qualify. For each start the path is unique across all phases when valid, and it contains at most one member of $D$. A length $h$ thus uses at most $4(2+d'/h)$ terms over the entire step. The net contribution of all long lengths is bounded by
\[
 O\left(\sum_{\beta^{-1/4}<2^k\le O(L)}a_\beta(1+k)^5(2+d'2^{-k})\right)
 =O\left((1+\log L)^7+\beta^{1/8}d\right).
\]
Indeed the part multiplying $d'$ is $O(\beta^{1/4}(1+\log(1/\beta))^6)=O(\beta^{1/8})$.

\paragraph{The remaining terms.}
For each such $X$ use one adaptive row of \Cref{lem:sign}. In each phase its increment is the sum of the light-vertex corrections and the short-length changes on $z\setminus z'$ described above, divided by $2m_\beta$. These sets all lie inside $X$: the last vertex $z$ of a contributing path is a descendant of the member of $D$ on that path. For a fixed short length the sets are disjoint even when taken over all phases, counting each distinct contribution once. Indeed a member of $D$ can lie on only one ever-valid path at that length, since its starting ancestor is fixed, and the extension is likewise unique. Different members of $D$ have disjoint subtrees. Each set is used on one consecutive run of phases, by validity of the extension. The same statements hold separately for the light-vertex corrections, each used on a suffix of phases.

Index the row by $X$. Let $p_{Xi}$ be half the sum of the two paired options' kept weights on $X$ for coordinate $i$. At most $m_\beta$ families of disjoint sets are used, counting the light corrections. Thus the normalized coefficient has magnitude at most $p_{Xi}\le 2\beta$, and we can use $s_X=4\beta\le1$. From any phase onward the absolute net increment is at most $2\sum_{i\text{ live}}p_{Xi}$, since each set in each family contributes over one run and each sign changes by at most two over that run. We may therefore take $B_X=2\cdot10^6$.

At its first contribution a light vertex has active mass below $a_\beta$, whereas $z\setminus z'$ has active mass at most $ha_\beta$: each edge from $z$ to $z'$ has at most one side subtree, which is light. Charging the absolute pair weights of each set at its first contribution bounds their magnitudes at every later use. Writing $b_{Xi}$ for the normalized coefficients, this gives
\[
 \sum_i\max_{\text{phases}}|b_{Xi}|
 \le O\left(\frac{a_\beta}{m_\beta}
 \left(d'+1+\sum_{h=2^k\le\beta^{-1/4}}h(2+d'/h)\right)\right)
 =O\left(a_\beta(d+\beta^{-1/4})\right).
\]
Use the last bound for $D_X$. In each copy every leaf has $O(L)$ ancestors, each with at most $2^{2d'}$ nonempty intervals of children. Since the scaled weights sum to at most one per option over all copies, $T_X=C_0 L\,2^{2d'}$ with a sufficiently large absolute constant $C_0$ ensures $\sum_X p_{Xi}/T_X\le1$ simultaneously. There are polynomially many rows, $T_X$ and $1/s_X$ are polynomially bounded, and all coefficients are determined by the phase's live coordinates and the fixed input data.

Undoing the normalization, \Cref{lem:sign} bounds the absolute net change from these terms by
\[
 O\left(m_\beta\left[1+\sqrt{\beta}\big(a_\beta(d+\beta^{-1/4})+d+\log L\big)\right]\right)
 =O\left(\beta^{1/8}d+(1+\log L)^3\right).
\]
Together with the long lengths this bounds the change in sign units. Summing with factors $t$ and adding the ordinary interval estimate for the weights put aside gives discrepancy $O(\beta^{1/8}d+\log(2+W)+(1+\log L)^7)$ in this copy. Undoing its scaling gives \eqref{eq:local}, since $(s+1)^2\beta^{1/8}=O((s+1)^2 2^{-s/32})=O(2^{-s/64})$.

Finally, the active masses over these scaled copies sum to at most $2M$, and the unscaled forests for the first bounds have total active mass $O(M)$. Hence the additional exact equations cost $O(M/A_0+M/A_1)$ in total. We choose the constants sufficiently large to keep all exact equations together within the $M/8$ allowance of \Cref{lem:sign}, with none required for $M\le256$. This proves the simultaneous assertion.

\subsection{Completing the rounding}

For clarity, the binary and block equations on the ordinary lists cost at most $4M/1024+2M/1024$ dimensions. The forest equations and those for the reordered copies in \Cref{app:local} each cost an arbitrarily small fixed multiple of $M$ by choosing their thresholds sufficiently large. We therefore meet the $M/8$ budget in \Cref{lem:sign}. All these equations can be formed by traversing the indicated forests and lists; they use only active sets and the fixed row data.

After constructing all signs in a step, choose between the sign vector and its negative so that the remaining linear statistic does not increase, as \citet{CKMS26} do for a linear objective. The changes are opposites. Reflection of the entire trajectory preserves the active sets and all absolute bounds.

\paragraph{Summing over probability steps.}
The forest bound, including the constant bound for each leaf, sums directly since $\sum_t t\le1$, and the small-weight bound sums to $O(L\sqrt b)$. For a fixed interval of initial expected weight $X$, let $V$ be its maximum expected weight at step boundaries, including both endpoints. At step $t$ its segment length is at most $V/t$, so its absolute changes sum to at most
\[
 C_1\sum_t t\log(2+V/t)\le C_2\log(2+V),
\]
since $\sum_t t\log(1/t)=O(1)$. Hence $V\le X+C_2\log(2+V)$, which implies $V\le2X+O(1)$. Substitution gives the claimed bound.

The bounds on whole vertices, children and specified subsequences in \Cref{app:local} sum in the same way, using the interval estimate just proved for any weight set aside there. The initial probability changes are absorbed by these bounds. This proves \Cref{lem:round,lem:local}.

\end{document}